\documentclass[11pt,reqno,letterpaper]{amsart}

\usepackage[letterpaper,margin=1.1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools,amscd}
\usepackage{mathrsfs}
\usepackage{booktabs,longtable,array}
\usepackage{microtype}
\usepackage{needspace}
\usepackage{xcolor}
\usepackage{tikz}
\usetikzlibrary{arrows.meta}
\usepackage{hyperref}
\hypersetup{colorlinks=true,
  linkcolor={red!50!black},
  citecolor={blue!50!black},
  urlcolor={blue!75!black}}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\theoremstyle{remark}

\numberwithin{equation}{section}
\allowdisplaybreaks
\theoremstyle{plain}
\newtheorem*{introFiniteness}{Theorem A}
\newtheorem*{introFactorization}{Theorem B}
\newtheorem*{introRealization}{Theorem C}

\newcommand{\wt}{\operatorname{wt}}
\hypersetup{pdftitle={Tau-amalgamation of quivers with potential},pdfauthor={JiaRui Fei},bookmarksdepth=2}

\definecolor{quiverLeft}{RGB}{178,46,51}
\definecolor{quiverSeam}{RGB}{122,55,156}
\definecolor{quiverRight}{RGB}{36,88,160}
\definecolor{quiverBoundary}{RGB}{0,111,66}
\tikzset{
  crystal quiver/.style={font=\small, line width=.5pt},
  q vertex/.style={circle, draw, fill=white, minimum size=5.7mm, inner sep=1.2pt},
  q frozen/.style={rectangle, draw, fill=white, minimum size=5.7mm, inner sep=1.2pt},
  q left/.style={q vertex, fill=red!28},
  q seam/.style={q vertex, fill=quiverSeam!32, double, double distance=.75pt},
  q right/.style={q vertex, fill=blue!22},
  q left frozen/.style={q frozen, fill=quiverLeft!31},
  q right frozen/.style={q frozen, fill=quiverRight!33},
  q arrows/.style={-{Stealth[length=1.7mm,width=1.15mm]}, shorten <=.55pt, shorten >=.65pt},
  q left edge/.style={q arrows, draw=quiverLeft},
  q joint edge/.style={q arrows, draw=quiverSeam},
  q right edge/.style={q arrows, draw=quiverRight},
  q boundary edge/.style={q arrows, draw=quiverBoundary}
}

\begin{document}

\title[Tau-amalgamation of quivers with potential]{\texorpdfstring{$\tau$}{Tau}-Amalgamation of Quivers with Potential}
\author{JiaRui Fei}
\address{School of Mathematical Sciences, Shanghai Jiao Tong University, China}
\email{jiarui@sjtu.edu.cn}
\thanks{The author was supported in part by the National Natural Science Foundation of China (No. 12571038).}
\subjclass[2020]{Primary 13F60; Secondary 17B37, 05E10.}
\date{}
\keywords{Quiver with potential, Jacobian algebra, $\tau$-amalgamation, tensor product of crystals, tensor factorization, orthogonal projection}

\begin{abstract}
We construct the \emph{$\tau$-amalgamation} of two Jacobi-finite quivers with potential along selected frozen vertices. We assume rigid boundary presentations, matching Cartan submatrices and $\tau$-exact partners on the right. The inverse Auslander--Reiten translates of the right boundary representations determine the attachment. In Dynkin type the initial potential is Jacobi-finite. In affine type a polynomial correction of arbitrarily high order ensures Jacobi-finiteness and preserves the boundary extensions. Two orthogonal projections induce a shear on presentation weights and, under reachability hypotheses, realize the crystal tensor product rule. For Dynkin gluing with rigid potentials and reachable $\tau$-exact pairs, the iterated potential is independent of parenthesization up to right equivalence. We construct nondegenerate Jacobi-finite realizations of glued skew-symmetric seeds over $\mathbb C$. Complementary characters satisfy the exchange relations of the right factor. In finite selected Cartan type they give the algebraic tensor factorization, with no reddening hypothesis for the rigid products.
\end{abstract}
\maketitle
\setcounter{tocdepth}{1}
\tableofcontents

\section*{Introduction}

Gluing two cluster seeds along a common set of colors realizes the tensor product of their crystals~\cite{TensorFiltered}. Each color selects a frozen vertex in each factor. The left vertex becomes mutable and the right vertex remains frozen. For skew-symmetric seeds the exchange matrix determines the arrows incident with mutable vertices. Which potential gives a finite-dimensional Jacobian algebra whose general presentations realize the tensor product rule?

We call our construction \emph{$\tau$-amalgamation}. The asymmetry of the gluing is reflected in the role of the right boundary representations. Minimal projective presentations of their inverse Auslander--Reiten translates determine how to attach the two quivers. The dimension vectors of the same translates determine the change of coordinates that separates a glued presentation weight into two factor weights.

\subsection*{The potential and its boundary representations}

We work over an algebraically closed field of characteristic zero. A quiver with potential (QP) is \emph{Jacobi-finite} if its completed Jacobian algebra is finite dimensional. We take cyclic derivatives at every arrow, including arrows incident with frozen vertices. Both factors are Jacobi-finite and have no arrows between frozen vertices.

At a frozen vertex $v$, delete all other frozen vertices. The indecomposable projective and injective at $v$ over the resulting Jacobian algebra, extended by zero, are the \emph{boundary representation} and the \emph{dual boundary representation}~\cite[Definition~4.1]{FeiI}. Cutting the potential at $v$ also gives a projective presentation $d_v$ over the mutable Jacobian algebra. We assume that each $d_v$ is rigid. This means that applying $\operatorname{Hom}(-,\operatorname{coker}d_v)$ to its differential gives a surjection.

Let $J$ be the selected set of colors and $i_a$ the vertex of color $i$ in factor $a$. The boundary Cartan matrices of the factors must agree on $J$. Write $C_J=(c_{ij})$ for their common submatrix and $E_{a,i_a}$ and $E_{a,i_a}^*$ for the boundary and dual boundary representations. We require
\[
 D_i=\tau_2^{-1}E_{2,i_2}\simeq E_{2,\sigma_2(i_2)}^*
 \qquad(i\in J),
\]
where $\tau_2$ is Auslander--Reiten translation on decorated representations of the right factor. The frozen vertices $\sigma_2(i_2)$, called the \emph{$\tau$-exact partners}, are distinct and may lie outside the selected set.

We attach $i_1$ to the right factor using a minimal projective presentation of $D_i$. For each pair of distinct colors $i,j$, consider paths between the corresponding left vertices, modulo relations and paths through intermediate boundary vertices. Counting both directions, the dimension of this space is $-c_{ij}$ both in the left factor and in the right attachment. Matching bases gives the interaction terms of the initial potential $W_0$ in~\eqref{geom:potential}.

Figure~\ref{fig:two-flag-qp} shows two copies of the base affine space $\mathrm{SL}_3/U$, where $U$ is the upper unitriangular subgroup. Both factor potentials are zero. The selected pairs are $(r_1,r_2)$ and $(c_1,c_2)$.

\begin{figure}[!ht]
  \centering
  \begin{tikzpicture}[crystal quiver, x=1.37cm, y=.88cm]
    \begin{scope}[shift={(-2.15,3.65)}]
      \node at (0,1.03) {Left factor};
      \node[q left frozen] (la) at (-1.2,.46) {$a_1$};
      \node[q left frozen] (lr) at (-1.2,-.46) {$r_1$};
      \node[q left]        (lb) at (0,0) {$b_1$};
      \node[q left frozen] (lp) at (1.2,.46) {$p_1$};
      \node[q left frozen] (lc) at (1.2,-.46) {$c_1$};
      \path[q left edge] (la) edge (lb) (lr) edge (lb) (lb) edge (lp) (lb) edge (lc);
    \end{scope}
    \begin{scope}[shift={(2.15,3.65)}]
      \node at (0,1.03) {Right factor};
      \node[q right frozen] (ra) at (-1.2,.46) {$a_2$};
      \node[q right frozen] (rr) at (-1.2,-.46) {$r_2$};
      \node[q right]        (rb) at (0,0) {$b_2$};
      \node[q right frozen] (rp) at (1.2,.46) {$p_2$};
      \node[q right frozen] (rc) at (1.2,-.46) {$c_2$};
      \path[q right edge] (ra) edge (rb) (rr) edge (rb) (rb) edge (rp) (rb) edge (rc);
    \end{scope}
    \node at (0,2.16) {After $\tau$-amalgamation};

    \node[q left frozen]  (a1) at (-3.7,0)    {$a_1$};
    \node[q left]         (b1) at (-2,0)      {$b_1$};
    \node[q left frozen]  (p1) at (-2,1.4)    {$p_1$};
    \node[q seam]         (r1) at (0,1.4)     {$r_1$};
    \node[q seam]         (c1) at (0,-1.4)    {$c_1$};
    \node[q right frozen] (a2) at (2,1.4)     {$a_2$};
    \node[q right]        (b2) at (2,0)       {$b_2$};
    \node[q right frozen] (c2) at (2,-1.4)    {$c_2$};
    \node[q right frozen] (r2) at (3.8,.76)   {$r_2$};
    \node[q right frozen] (p2) at (3.8,-.76)  {$p_2$};

    \draw[q left edge] (a1) -- (b1);
    \draw[q left edge] (r1) -- (b1);
    \draw[q left edge] (b1) -- (c1);
    \draw[q left edge] (b1) -- (p1);

    \draw[q right edge] (a2) -- (b2);
    \draw[q right edge] (r2) -- (b2);
    \draw[q right edge] (b2) -- (c2);
    \draw[q right edge] (b2) -- (p2);

    \draw[q joint edge] (r1) -- (a2);
    \draw[q joint edge] (b2) -- (r1);
    \draw[q joint edge] (c1) -- (b2);
    \draw[q joint edge] (c2) -- (c1);
    \draw[q joint edge] (p1) -- (r1);
    \node[text=black!66] at (-1.34,.91) {$+$};
    \node[text=black!66] at (1.34,.91)  {$+$};
    \node[text=black!66] at (1.34,-.91) {$+$};
    \node[text=black!66] at (0,0)       {$-$};
  \end{tikzpicture}
  \caption{The factor quivers and their $\tau$-amalgamation. Squares denote frozen vertices and double circles mark the vertices made mutable. Purple arrows are added in the construction. The signs give the cycle coefficients in $W_0$.}
  \label{fig:two-flag-qp}
\end{figure}

The two triangles on the right come from the presentations of $D_r$ and $D_c$ at the partners $a_2$ and $p_2$. Matching $r_1\to b_1\to c_1$ with $c_1\to b_2\to r_1$ gives the quadrilateral with coefficient $-1$. The arrow $p_1\to r_1$ closes the path from $r_1$ through $b_1$ to the unselected vertex $p_1$.

In general, write $T_i$ for the new boundary representation at $i_2$ and $\widehat D_i$ for the new dual boundary representation at $\sigma_2(i_2)$. We prescribe the nonsplit extensions
\[
\begin{aligned}
 0&\longrightarrow E_{1,i_1}\longrightarrow T_i
       \longrightarrow E_{2,i_2}\longrightarrow 0,\\
 0&\longrightarrow D_i\longrightarrow\widehat D_i
       \longrightarrow E_{1,i_1}^*\longrightarrow 0.
\end{aligned}
\]
Here each factor representation is extended by zero to the other factor.

\begin{introFiniteness}[See Theorem~\ref{geom:jacobi} and Proposition~\ref{geom:inventory}]
Suppose every component of $C_J$ is Dynkin or affine. There is a Jacobi-finite potential on the glued quiver with the prescribed boundary extensions. In Dynkin type $W_0$ suffices. For any $n\ge 0$, one can choose a polynomial correction to $W_0$ supported on the affine components with every term of length greater than $n$.
\end{introFiniteness}

The proof reduces Jacobi-finiteness to the corner at the selected left vertices. This corner is a quotient of the completed preprojective algebra of $C_J$. In Dynkin type the latter algebra is finite dimensional. In affine type it is finite over its center. An infinite-dimensional quotient would therefore have a nonzero fiber over the generic point of a curve in its central support. Differentiating with respect to the correction coefficients forces a nonzero scalar to have trace zero in the regular representation of that fiber, a contradiction in characteristic zero.

We choose the correction so that even after cutting a cycle at two consecutive arrows, some path between distinct selected left vertices remains intact. Such a path acts by zero on $T_i$ and $\widehat D_i$, whose supports meet the selected left vertices only at $i_1$. Thus the correction preserves both the relations and the local maps that determine the boundary presentations.

\subsection*{Projections and tensor factorization}

The \emph{weight} of a projective presentation records target multiplicities minus source multiplicities. A module is \emph{$\mu$-supported} if it vanishes at every frozen vertex. A presentation is $\mu$-supported if its cokernel is, and a weight is $\mu$-supported if a general presentation of that weight is. Here \emph{general} refers to a nonempty Zariski-open subset of the presentation space.

The construction has two \emph{orthogonal projections}, in the sense of~\cite{FeiProj}. The right projection is the quotient by the submodule generated at the left vertices. The left projection takes values in a perpendicular category equivalent to the module category of an explicitly presented algebra. On $\mu$-supported modules, it is the quotient by the submodule generated outside the original left mutable vertices.

Write a weight as a pair of row vectors $\delta=(\delta_1,\delta_2)$ in factor coordinates. Let $D$ be the matrix with column $(\dim D_i)^{\mathsf T}$ at $i_1$ for each $i\in J$ and zero columns elsewhere. The two projections induce the integral shear
\[ \Phi_{\mathrm{pres}}(\delta_1,\delta_2)=(\delta_1+\delta_2D,\delta_2). \]
For instance, in Figure~\ref{fig:two-flag-qp}, $D_r$ is the simple at $a_2$, and $D_c$ is one-dimensional at $b_2,p_2$ with the identity along $b_2\to p_2$. Thus only two coordinates change. Writing $(\eta_1,\eta_2)=\Phi_{\mathrm{pres}}(\delta)$, we get
\[
 \eta_1(r_1)=\delta_1(r_1)+\delta_2(a_2),\qquad
 \eta_1(c_1)=\delta_1(c_1)+\delta_2(b_2)+\delta_2(p_2).
\]

For a module $M$, let $\operatorname{hom}(\delta,M)$ be the dimension of $\operatorname{Hom}(\operatorname{coker}d,M)$ for a general presentation $d$ of weight $\delta$. Vanishing of these dimensions for all dual boundary representations characterizes $\mu$-support~\cite[Theorem~4.16]{FeiI}.

\Needspace{10\baselineskip}
\begin{introFactorization}[See Theorems~\ref{geom:rsk} and~\ref{geom:genericity}]
The shear $\Phi_{\mathrm{pres}}$ is a bijection from the $\mu$-supported weights of the glued Jacobian algebra to pairs of $\mu$-supported factor weights. For every integral weight $\delta$ and selected color $i$, if $(\eta_1,\eta_2)=\Phi_{\mathrm{pres}}(\delta)$, then
\[ \operatorname{hom}(\delta,\widehat D_i)=\max\{\operatorname{hom}(\eta_1,E_{1,i_1}^*),\operatorname{hom}(\eta_2,D_i)\}. \]
After cancellation of identity summands, the projections of a general $\mu$-supported presentation form a general pair over the left perpendicular algebra and the right factor algebra.
\end{introFactorization}

Joint generality means that any prescribed dense open condition on the pair, invariant under changes of bases, holds on a nonempty open set of original presentations. The distinction between the left perpendicular algebra and the left factor matters here. In Figure~\ref{fig:two-flag-qp} the former retains the arrow $p_1\to r_1$ and the corresponding triangle (Corollary~\ref{last:chain-left-recovery}). In general, the two algebras become isomorphic after killing paths between distinct original left frozen vertices. On $\mu$-supported weights they have the same generic Hom and $\mathsf E$ dimensions, canonical decompositions, and generic characters (Corollary~\ref{cor:generic-cokernels}).

The projections also determine two faces of the \emph{submodule Newton polytope}, the convex hull of the dimension vectors of submodules~\cite{FeiCombinatorics}. On either face the submodules have a least element $U^-$ and a greatest element $U^+$. The quotient $U^+/U^-$ belongs to the corresponding perpendicular category. For every dimension vector on that face, $U\mapsto U/U^-$ identifies the quiver Grassmannian with a quiver Grassmannian of this fixed subquotient, as schemes (Proposition~\ref{prop:perpendicular-faces}).

\subsection*{Realization of glued seeds}

We can also start with the two seeds alone. A \emph{reddening sequence} makes all $c$-vectors of the principal-coefficient seed nonpositive~\cite{KellerGreen}. A frozen vertex and its \emph{exact source partner} admit a sink chart and a source chart, respectively, with boundary monomials related by the degree identity of Section~\ref{sec:qp-realizations}. We call a potential \emph{nondegenerate} if every sequence of QP mutations yields reduced quivers without oriented two-cycles~\cite[\S7]{DWZPotentials}.

\begin{introRealization}[See Theorem~\ref{thm:qp-realization}]
Let two skew-symmetric seeds with polynomial frozen variables each admit a mutable reddening sequence and exact source partners at all frozen vertices. Suppose their boundary Cartan matrices agree on $J$. There are polynomial potentials on the two quivers and on their $\tau$-amalgamation giving Jacobi-finite QPs. The amalgamation realizes all mutable exchange rows of the glued seed, including the frozen columns. Over an uncountable algebraically closed field of characteristic zero, the three potentials can be chosen nondegenerate.
\end{introRealization}

Over $\mathbb C$, negating presentation weights identifies $\Phi_{\mathrm{pres}}$ with the tropical tensor factorization map of~\cite{TensorFiltered}. In particular, the $\mu$-supported weights correspond to the regular tropical points, even for full affine gluing. Here we use reddening for the glued seed~\cite[Theorem~6.2]{TensorFiltered}.

\subsection*{Crystals and iteration}

For given QPs we can prove the crystal tensor product rule with weaker assumptions on the left. A boundary representation is \emph{reachable} if mutable mutations take it to the simple representation at its frozen vertex, with each mutation defined on the reduced QP. Under the reachability hypotheses of Theorem~\ref{assoc:presentation-crystal}, $\Phi_{\mathrm{pres}}$ realizes the tensor product of an upper seminormal crystal on the left and a seminormal crystal on the right. Only the right factor requires $\tau$-exact pairs in the selected colors. On the left we choose a compatible adapted grading, which may take rational values.

For iteration, each factor has $\tau$-exact pairs in the selected colors. In Dynkin type, if the factor potentials are rigid in the sense of~\cite[Definition~6.10]{DWZPotentials} and the required boundary representations are reachable, every ordered parenthesization gives the ordered tensor product crystal. Theorem~\ref{tensor:Dynkin-closure} also shows that the resulting potentials on the common labeled quiver are \emph{right equivalent} in the sense of~\cite[Definition~4.2]{DWZPotentials}. Corollary~\ref{tensor:iterated-ranks} identifies the upper cluster algebra of each such product with the tensor product of the factor algebras. Neither assertion requires reddening or a rank condition.

Affine iteration uses rigid factors or factor potentials over independent parameter fields, with coefficient variations spanning their deformation spaces. Independent corrections give Jacobi-finite, nondegenerate QPs at each gluing (Theorem~\ref{new:coefficient-closure} and Corollary~\ref{new:affine-iteration}).

\subsection*{Complementary characters}

At a right vertex, take a minimal left approximation of its projective by sums of left projectives. This map is a \emph{complementary presentation}. Over $\mathbb C$, its generic character satisfies the right factor's exchange relations along the admissible mutation sequences defined in Section~\ref{sec:complementary-exchanges}. The character of a right frozen vertex occurs with the same exponent as its frozen variable. Mutations at original left mutable vertices leave these rational functions unchanged (Theorem~\ref{alg:complementary-exchange}).

In finite selected Cartan type these characters give the substitution on the right variables in the algebraic tensor factorization map (Theorem~\ref{prop:complementary-comparison}). We prove this both for the seed construction of~\cite[Theorem~3.3]{TensorFiltered} under the stated reachability hypotheses and for the rigid Dynkin products of Corollary~\ref{tensor:iterated-ranks}. The two substitutions intertwine the same raising derivations and have the same leading terms. We prove equality by studying their first possible difference in one source chart for each partner. In the seed setting the substitution also identifies the tensor product of the factor \emph{regular middle algebras}, spanned by regular theta functions, with the glued regular middle algebra.

Section~\ref{sec:examples} returns to the two flags of Figure~\ref{fig:two-flag-qp}, extends the construction to chains of flags and gives a mutation sequence reversing the order of two factors for matching potentials. In Appendix~\ref{sym:subsection-relative} we combine the projective and injective shears to construct a birational switch on presentation tori. For the nondegenerate realizations in Theorem~C over $\mathbb C$ with full gluing, both the switch and its inverse are subtraction-free.

\subsection*{Acknowledgments}
Most of the results in this paper were announced at the five-day BIRS workshop \href{https://www.birs.ca/events/2026/5-day-workshops/26w5558}{\emph{Cluster Algebras, Webs, and Canonical Bases}} (March~22--27, 2026). The author thanks the organizers for the opportunity to present this work.

\section{\texorpdfstring{$\tau$}{Tau}-amalgamation of quivers with potential}\label{geom:construction}

We work over an algebraically closed field $k$ of characteristic zero and concatenate paths from left to right. For a finite quiver $Q$, we complete its path algebra in the arrow ideal. A \emph{potential} $W$ is a possibly infinite linear combination of oriented cycles, considered modulo the closure of the span of differences of cyclic rotations. For an arrow $b$, the \emph{cyclic derivative} $\partial_b$ cuts a cycle at each occurrence of $b$ and sums the resulting paths. The \emph{Jacobian algebra} $\mathcal J=J(Q,W)$ is the quotient of the completed path algebra by the closed ideal generated by $\partial_bW$ for every arrow $b$, including arrows incident with frozen vertices~\cite{DWZPotentials}. We call $(Q,W)$ \emph{Jacobi-finite} if $\dim_k\mathcal J<\infty$.

An \emph{ice quiver with potential} has a specified set of frozen vertices. The other vertices are mutable. Our reference quivers have no loops, oriented two-cycles, or arrows between frozen vertices. Mutations can create arrows between frozen vertices, and we use these arrows in the Jacobian relations as in~\cite[Section~0.7]{FeiI}. A potential is \emph{reduced} if it has no quadratic terms~\cite{DWZPotentials}.

We use finite-dimensional right modules unless stated otherwise. Restriction of a QP to a vertex set deletes the other vertices, the arrows incident with them, and the terms of the potential that visit them. Deleting the corresponding idempotents takes the derivative at each surviving arrow to the derivative of the restricted potential. Thus the Jacobian algebra of the restriction is the quotient by the closed ideal generated by the omitted vertex idempotents. For a representation of the underlying quiver, restriction simply keeps the spaces and maps on the full subquiver. This operation need not preserve the Jacobian relations of the restriction. Its largest quotient vanishing at the omitted vertices is obtained by dividing by the submodule generated by the spaces at those vertices.

\subsection{Presentations at the frozen vertices}

For a vertex $v$, let $e_v$ be its idempotent, $P_v=e_v\mathcal J$ its right projective, $I_v$ its injective, and $\mathbf e_v$ its coordinate vector. A \emph{decorated representation} consists of a module and a family of vector spaces indexed by the vertices, called the \emph{negative decoration}. In the projective presentation, we add summands $P_v\to0$ to the minimal presentation of the module with multiplicity equal to the dimension of the decoration at $v$. In the injective presentation, we add summands $0\to I_v$ to the minimal injective presentation with the same multiplicity~\cite[Section~1.1]{FeiI}. In particular, the negative simple at $v$ is the decorated representation with zero module and one-dimensional decoration at $v$.

The \emph{projective weight} $\delta(d)$ of $d:P^-\to P^+$ records the multiplicities in $P^+$ minus those in $P^-$. The \emph{injective weight} $\check\delta(M)$ of a decorated representation $M$ records the multiplicities in the first term of its injective presentation minus those in the second. We write $\delta(M)$ for the weight of the associated projective presentation and $\dim M$ for the dimension vector of its ordinary module. We write both weights and dimension vectors as row vectors and use $\delta(\mathbf d)=\delta\cdot\mathbf d$ for the evaluation on a dimension vector $\mathbf d$.

For a module $X$, let $\mathsf E(d,X)$ be the cokernel of the map $\operatorname{Hom}(P^+,X)\to\operatorname{Hom}(P^-,X)$ induced by $d$. Write $\mathsf e(d,X)=\dim_k\mathsf E(d,X)$ and $\operatorname{hom}(d,X)=\dim_k\operatorname{Hom}(\operatorname{coker}d,X)$. For a module or decorated representation in the first argument, we use its associated projective presentation. In the second argument, we use the ordinary module, or the cokernel of a presentation. The \emph{presentation Euler identity} is $\operatorname{hom}(d,X)-\mathsf e(d,X)=\delta(d)\cdot\dim X$. We call $d$ \emph{rigid} if $\mathsf e(d,d)=0$. Let $\tau$ denote Auslander--Reiten translation on decorated representations. The duality formula is $\mathsf E(d,X)\simeq\operatorname{Hom}(X,\tau d)^*$, with $\tau d$ viewed as its ordinary module in this Hom space~\cite[Definition~1.3 and Lemma~1.4]{FeiI}.

Let $F$ be the frozen set, with no arrows between its vertices, and let $\mathcal J_\mu$ be the Jacobian algebra obtained by deleting $F$. For $v\in F$, we recall the \emph{projective presentation extracted at $v$}~\cite[(1.8)]{FeiI}. Over $\mathcal J_\mu$, take one summand $P_u$ of $P_v^-$ for every arrow $c:u\to v$ and one summand $P_w$ of $P_v^+$ for every arrow $b:v\to w$. We use the cycles of $W$ that visit $F$ exactly once, at $v$, and rotate each cycle to begin with its incoming and outgoing arrows. In the resulting sum $\sum_{c,b}cbD_{cb}$, the path series $D_{cb}$ give the matrix entries of $d_v:P_v^-\to P_v^+$. Denote the associated decorated representation by $V_v$.

\begin{proposition}\label{geom:primitive}
Suppose $\mathcal J_\mu$ is finite dimensional. Set $e=\sum_{v\in F}e_v$, and let $\mathfrak r$ be the closed ideal of positive-length paths in $e\mathcal J e$. For $v,q\in F$, the space of \emph{primitive paths} from $v$ to $q$ is $e_v(\mathfrak r/\overline{\mathfrak r^2})e_q$. It is naturally isomorphic to $\mathsf E(d_q,V_v)$.
\end{proposition}
\begin{proof}
A positive-length path from $v$ to $q$ with all intermediate vertices mutable has the form $buc$. The arrows $b,c$ leave $v$ and enter $q$, respectively, and $u$ is a path on mutable vertices. Removing $b,c$ identifies the space of such paths, modulo the mutable Jacobian relations on $u$, with $\operatorname{Hom}_{{\mathcal J}_\mu}(P_q^-,P_v^+)$. The subspace of remaining relations is
\[ d_v\operatorname{Hom}_{{\mathcal J}_\mu}(P_q^-,P_v^-)+\operatorname{Hom}_{{\mathcal J}_\mu}(P_q^+,P_v^+)d_q. \]
If a cycle visits $F$ just once, its derivatives at the incident arrows give the entries of $d_v$ or $d_q$, accounting for the two summands. A cycle with several frozen visits leaves an intermediate frozen vertex. For a derivative at a mutable arrow, every frozen visit becomes intermediate when we extend the path at both ends to $F$. Thus the remaining relations come from cycles entirely on mutable vertices, already imposed on $u$. These computations pass to the completion, since long mutable paths vanish in $\mathcal J_\mu$. Finally, composing with $P_v^+\to\operatorname{coker}d_v$ and using projectivity of both terms of $d_q$ identifies the quotient with $\mathsf E(d_q,V_v)$.
\end{proof}

For $a=1,2$, let $(Q_a,W_a)$ be a Jacobi-finite quiver with potential with Jacobian algebra $\mathcal J_a$. Its vertex set is $V_a=U_a\sqcup F_a$, with $U_a$ mutable and $F_a$ frozen. Suppose that there are no arrows between frozen vertices and that the projective presentations extracted at the frozen vertices are rigid. Write $V_{a,v}$ for the associated mutable decorated representation at $v\in F_a$. The \emph{boundary representation} $E_{a,v}$ and the \emph{dual boundary representation} $E^*_{a,v}$ are the indecomposable projective and injective at $v$ over the restriction to $U_a\cup\{v\}$, extended by zero at the remaining frozen vertices~\cite[Definition~4.1]{FeiI}.

For a rigid extracted presentation, the corner at $v$ of the restriction to $U_a\cup\{v\}$ is $ke_v$~\cite[Lemma~1.10(3) and Section~4.1]{FeiI}. Thus $E_{a,v}$ is generated by its one-dimensional space at $v$, and $E^*_{a,v}$ has a one-dimensional essential socle at $v$~\cite[Corollary~1.11(2)]{FeiI}. On $U_a$ the two restrictions are the ordinary parts of $V_{a,v}$ and $\tau_\mu V_{a,v}$, respectively. Indeed, removing the first arrow of a path out of $v$ gives the cokernel of $d_v$, and removing the last arrow of a path into $v$ gives the dual calculation.

Choose a finite set $J$ of colors and an injection $i\mapsto i_a$ into each $F_a$, with image $J_a$. With $\delta_{ij}$ the Kronecker delta, suppose the two factors have the same Cartan entries $c_{ij}=2\delta_{ij}-\mathsf e(V_{a,i_a},V_{a,j_a})-\mathsf e(V_{a,j_a},V_{a,i_a})$ for $i,j\in J$. Write $C_J=(c_{ij})_{i,j\in J}$ for this common submatrix~\cite[Lemma~4.19 and Definition~4.21]{FeiI}. A vertex $q\in F_a$ is a \emph{$\tau$-exact partner} of $v\in F_a$ if $\tau^{-1}E_{a,v}\simeq E^*_{a,q}$ over the full factor algebra~\cite[Definition~4.28]{FeiI}. Suppose that every $i_2$ has a partner $\sigma_2(i_2)$, and set $D_i=\tau^{-1}E_{2,i_2}\simeq E^*_{2,\sigma_2(i_2)}$. The partners are distinct because $\tau$ is invertible on decorated representations and the boundary representations have distinct frozen supports. By~\cite[Lemma~4.29]{FeiI}, the mutable translate $\widetilde V_i=\tau_\mu^{-1}V_{2,i_2}$ is isomorphic to $\tau_\mu V_{2,\sigma_2(i_2)}$. Its ordinary part is therefore the restriction of $D_i$ to $U_2$.

\begin{lemma}\label{geom:translations}
The projective weight $\delta(D_i)=-\check\delta(E_{2,i_2})$ restricts to $\delta(\widetilde V_i)$ on the mutable vertices. Its coordinate at a frozen vertex $v\in F_2$ is $\operatorname{hom}(V_{2,v},V_{2,i_2})-\delta_{v,i_2}$. Moreover $\operatorname{hom}(D_i,D_j)=\delta_{ij}$ and $\mathsf e(D_i,D_j)=\mathsf e(\widetilde V_i,\widetilde V_j)$.
\end{lemma}
\begin{proof}
The formulas for translation and boundary weights give the two restrictions of $\delta(D_i)$~\cite[Lemma~4.20]{FeiI}. A map to $D_j$ is determined by its component at the partner of $j_2$ because $D_j$ has essential simple socle there. The partners are distinct and each space at its own partner is one-dimensional, so $\operatorname{hom}(D_i,D_j)=\delta_{ij}$. Applying $\mathsf e(d,X)=\operatorname{hom}(d,X)-\delta(d)\cdot\dim X$ to $D_i,D_j$ gives
\[ \mathsf e(D_i,D_j)=\delta_{ij}-\delta(\widetilde V_i)\cdot\dim\widetilde V_j-\operatorname{hom}(V_{2,\sigma_2(j_2)},V_{2,i_2})+\delta_{i_2,\sigma_2(j_2)}. \]
Apply the numerical criterion for the $\tau$-exact pair at $i_2$ to $\sigma_2(j_2)$~\cite[Lemma~4.29, (4.7)]{FeiI}. It gives
\[ \operatorname{hom}(V_{2,\sigma_2(j_2)},V_{2,i_2})+\operatorname{hom}(\widetilde V_i,\widetilde V_j)=\delta_{i_2,\sigma_2(j_2)}+\delta_{ij}. \]
After substitution, the presentation Euler identity for $\widetilde V_i,\widetilde V_j$ gives the asserted equality of $\mathsf e$-dimensions.
\end{proof}

\subsection{Construction of the potential}

Let $s_i$ be the vertex $i_1$ after it becomes mutable, set $S=\{s_i:i\in J\}$, and write $R=F_1\setminus J_1$ for the remaining left frozen vertices. Attach the minimal projective presentation of $D_i$ at $s_i$ over the full right algebra. Draw $s_i\to w$ for each summand $P_w$ in its degree-zero term and $u\to s_i$ for each $P_u$ in degree $-1$. Choose path representatives for the entries of the presentation and form the cycles $cbD_{cb}$ as in the one-vertex extension of~\cite[Construction~1.9]{FeiI}. Let $W_{\rm att}$ be the sum of these terms for all $i$. Rigidity ensures that the two projective terms have no common indecomposable summand, so the attachment creates no oriented two-cycle~\cite{GeomDF}.

By Proposition~\ref{geom:primitive}, the left primitive path space from $v$ to $q$ is $\mathsf E(V_{1,q},V_{1,v})$. In the right attachment the space from $s_i$ to $s_j$ is $\mathsf E(D_j,D_i)$. The spaces of primitive return paths vanish by rigidity. For distinct selected colors $i,j$, the sum of the dimensions in both directions is $-c_{ij}$, for both the left factor and the right attachments. For the right attachment this follows from Lemma~\ref{geom:translations} and invariance of the symmetrized mutable pairing under simultaneous Auslander--Reiten translation~\cite[Lemma~1.4]{FeiI}.

Choose bases of the primitive path spaces. The left mutable algebra and the full right algebra are finite dimensional. The cutting description in Proposition~\ref{geom:primitive} therefore gives finite path representatives for the basis elements, with no intermediate boundary vertex. For each pair of selected colors, first match as many left and right basis elements in opposite directions as possible. A matched pair $p,q$ contributes $-pq$ to the potential. Equality of the total dimensions then pairs the remaining elements in the same direction. For each such pair, we add an arrow $a$ in the reverse direction and the term $a(p-q)$. For each pair of vertices, all the new arrows between them have the same direction.

Finally, for each basis element $\pi:s_i\to q$ with $q\in R$ in the left primitive path space, add the arrow $\alpha_\pi:q\to s_i$ and the term $\alpha_\pi\pi$. The resulting $\tau$-amalgamation has initial potential
\begin{equation}\label{geom:potential} W_0=W_1+W_2+W_{\rm att}-\sum_{\rm opposite}pq+\sum_{\rm parallel}a(p-q)+\sum_{\pi}\alpha_\pi\pi . \end{equation}
Denote the resulting quiver by $Q_{12}$. Its frozen set is $R\sqcup F_2$. The original mutable vertices are those in $U_1\sqcup U_2$. Figure~\ref{fig:two-flag-qp} gives an example.

Index the left primitive basis elements between selected vertices by $h$. Write $p_h$ for the left element and $r_h$ for the \emph{reverse representative}, either $-q$ from an opposite pair or the arrow $a$ from a pair in the same direction. Thus $p_h,r_h$ represent opposite orientations of an edge in the Cartan diagram. We allow a correction $F(p,r)$ to~\eqref{geom:potential} obtained by substituting these representatives into a series of cycles in the doubled graph, each containing at least three reverse arrows. Every such cycle visits at least two vertices of $S$. Write $\mathcal J$ for the Jacobian algebra of $W_0+F(p,r)$, $e_T=\sum_{i\in T}e_i$ for the idempotent of a vertex set $T$, and $\mathfrak m$ for the image of the arrow ideal.

\begin{lemma}\label{geom:cap}
We have $e_S\mathcal J e_R=0$. The corner $K=e_S\mathcal J e_S$ is a quotient of the \emph{completed preprojective algebra} of $C_J$, obtained from the completed path algebra of the doubled graph by imposing the preprojective relation at every vertex. The quotient of $K$ by the closed ideal generated by the reverse representatives $r_h$ is finite dimensional.

For the vanishing of $e_S\mathcal J e_R$ and the preprojective quotient, it suffices that the left mutable algebra and the full right algebra be finite dimensional, and that the selected left extracted presentations and the right attachment presentations be rigid.
\end{lemma}
\begin{proof}
\emph{Reduction to a corner.} Deleting $S\cup R$ gives a finite-dimensional quotient, the product of the left mutable algebra and the full right algebra. For any vertex set $T$ whose deletion gives a finite-dimensional quotient, $\mathfrak m^b\subseteq\overline{\mathcal J e_T\mathcal J}$ for some $b$. Divide a path of length $b(t+1)+t$ into $t+1$ segments of $b$ arrows separated by single arrows. By the inclusion, each segment belongs to the closure of the span of paths through $T$. The separating arrows ensure that the paths between successive visits to $T$ have positive length. Hence
\[ e_T\mathfrak m^{b(t+1)+t}e_T\ \subseteq\ \overline{(e_T\mathfrak m e_T)^t}\ \subseteq\ e_T\mathfrak m^t e_T. \]
We also need $e_T\mathcal J$ to be finitely generated over $K_T=e_T\mathcal J e_T$. Set $\mathfrak a=e_T\mathfrak m e_T$. Applying the same inclusion to the last $b$ arrows gives $e_T\mathfrak m^{b+1}\subseteq\overline{\mathfrak a e_T\mathcal J}$. Hence the paths of length at most $b$ starting in $T$ span $e_T\mathcal J$ modulo $\overline{\mathfrak a e_T\mathcal J}$. Iterating, they generate $e_T\mathcal J$ topologically over $K_T$. The span is closed because it is the continuous image of a finite direct sum of copies of the linearly compact space $K_T$ into the Hausdorff space $e_T\mathcal J$. The same argument with paths read from the other end gives finite generation of $\mathcal J e_T$ over $K_T$.

In particular, if $K_T$ is finite dimensional then $\mathcal J e_T\mathcal J$ is finite dimensional and closed. Together with finiteness after deletion, this gives the corner criterion of~\cite[Lemma~4.14]{FeiI}.

\emph{Generators.} The filtration inclusions imply that lifts of generators modulo the square of the positive-length ideal topologically generate the corner. For $T=S\cup R$, the original left and right primitive paths and the added arrows give such lifts. To check this, extend each modified original relation by paths to and from $T$. The extra terms still pass through an intermediate vertex of $T$, so cutting and concatenating as in Proposition~\ref{geom:primitive} give the stated generators modulo the square. Differentiation at $\alpha_\pi$ imposes $\pi=0$. This kills the generators from $S$ to $R$ and proves $e_S\mathcal J e_R=0$.

For a same-direction pair $p_h,q$, the derivative at the added arrow gives $q=p_h+(\partial_{r_h}F)(p,r)$. Hence the $p_h,r_h$ topologically generate $K$. In the completed path algebra of the doubled graph, replace the reverse arrow by $r'_h=r_h+(\partial_{p_h}F)(p,r)$, with the derivative taken with respect to the formal forward arrow. This change is the identity in degree one, so it is invertible in the path topology.

\emph{Relations.} At $s_i$, subtract the sum of $(\partial_b(W_0+F))b$ over original left arrows $b$ entering $s_i$ from the sum of $b\partial_b(W_0+F)$ over those leaving $s_i$. The terms from $W_1$ cancel in pairs. The matched terms and the cyclic chain rule give the relations
\[ \sum_{h:i\to j}p_h r'_h-\sum_{h:j\to i}r'_h p_h=0 \qquad(i\in J), \]
since each remaining term $\pi\alpha_\pi$ vanishes by the relation at $\alpha_\pi$. These are precisely the preprojective relations in the new generators. They give the surjection onto $K$.

In the quotient of $K$ by the closed ideal of reverse paths, the images of the $p_h$ topologically generate. Each original left Jacobian relation, extended on both ends by paths so that it starts and ends in $S$, vanishes in this quotient. Its correction terms contain a reverse representative or pass from $S$ to $R$. We obtain a homomorphism from $e_S\mathcal J_1e_S$ to the quotient. Its image contains the generators $p_h$ and is closed because it is finite dimensional, so the map is surjective.
\end{proof}

\begin{theorem}\label{geom:jacobi}
Suppose every connected component of $C_J$ is Dynkin or affine. There is a polynomial correction to $W_0$ in the matched paths on the affine components that makes the $\tau$-amalgamation Jacobi-finite. For any prescribed integer $n$, we can choose each added term to have path length greater than $n$ and to contain at least $\max\{3,n+1\}$ reverse paths.

On every representation whose support meets $S$ in at most one vertex, the correction evaluates to zero. Its cyclic derivatives at an arrow and its derivatives at a pair of consecutive arrows also evaluate to zero. If $C_J$ has finite type, $W_0$ suffices.
\end{theorem}
\begin{proof}
Deleting $S$ gives the product of $\mathcal J_2$ and the quotient of $\mathcal J_1$ by the selected idempotents. This product is finite dimensional, so Lemma~\ref{geom:cap} reduces the proof to the corner $K=e_S\mathcal J e_S$. The preprojective surjection expresses $K$ as a product of quotients of the preprojective algebras of the Cartan components. The Dynkin components are finite dimensional~\cite{GeomGrant}. We will first obtain finiteness over a field of independent coefficients and then specialize a finite truncation to $k$.

\emph{A family of corrections.} Set $\ell=\max(3,n+1)$. On each affine component, take the cyclic words $\gamma$ in the doubled graph with at least $\ell$ reverse paths, up to cyclic rotation. Introduce independent indeterminates $t_\gamma$, and let $k'$ be the algebraic closure of $k(t_\gamma:\gamma)$. The correction $\sum_\gamma t_\gamma\gamma(p,r)$ converges in the arrow topology. The representatives have positive length and only finitely many cyclic words have bounded length.

\emph{A representation over a curve.} Suppose an affine factor $K_0$ of the corner over $k'$ is infinite dimensional. By the graded McKay correspondence, the ordinary preprojective algebra of its diagram, including the double edge of $\widetilde A_1$, is a full idempotent corner of $k'[u,v]\rtimes G$ for a finite subgroup $G\subseteq\mathrm{SL}_2(k')$~\cite[Theorem~2 and Corollary~4]{GeomDemonet}. The idempotent lies in degree zero. The construction works over any algebraically closed field of characteristic zero, since the group and its representations can be taken over $\overline{\mathbb Q}$. The skew group algebra is finite over $k'[u,v]^G$. Its fiber over the origin is finite dimensional and graded, so the ideal of positive degrees in the fiber is nilpotent. The same holds for the corner. Thus the arrow topology coincides with the topology defined by positive-degree invariants, and completion makes the preprojective algebra finite over $Z=k'[[u,v]]^G$. These properties pass to $K_0$.

The support of $K_0$ over $Z$ then has positive dimension. Choose a prime $\mathfrak p$ in the support such that $\dim(Z/\mathfrak p)=1$. The complete local domain $Z/\mathfrak p$ is excellent, so its normalization is finite. Completing at a point over the closed point gives a discrete valuation ring $\mathcal O\simeq k'[[s]]$. With $L=k'((s))$, the algebra $\Lambda=K_0\otimes_ZL$ is nonzero by Nakayama's lemma at $\mathfrak p$ and extension of its residue field to $L$. Take $V$ to be $K_0\otimes_Z\mathcal O$ modulo its $\mathcal O$-torsion. It is a finite free lattice in the regular right $\Lambda$-module, and we view it as a $K$-module supported on this component.

To evaluate derivatives on the full quiver, let $e=e_S$ and take $M$ to be $V\otimes_K e\mathcal J$ modulo its $\mathcal O$-torsion. By Lemma~\ref{geom:cap}, $e\mathcal J$ is finitely generated as a left $K$-module. Thus $M$ is finite and torsion-free, hence free over $\mathcal O$. Since $V\otimes_K e\mathcal J e=V$ is torsion-free, $Me=V$. The arrow ideal lies in the Jacobson radical. Hence it maps into the nilpotent radical of the finite-dimensional quotient $\mathcal J/\operatorname{ann}_{\mathcal J}(M/sM)$. Thus $M\mathfrak m^h\subseteq sM$ for some $h$.

\emph{The trace identity.} Let $W$ be a potential over a field $\kappa$ of characteristic zero. Suppose its Jacobian algebra acts on a finite free $\kappa[[s]]$-module $X$ and $X\mathfrak m^h\subseteq sX$ for some $h$. For any derivation $\partial$ of $\kappa$, write $\partial W$ for its coefficientwise action on $W$. We claim that
\begin{equation}\label{eq:critical-trace} \operatorname{Tr}\bigl((\partial W)(X)\bigr)=0. \end{equation}
Let $Q_1$ be the arrow set and $X_b$ the matrix of the action of $b$ on $X$. For $\Delta=d/ds$ or a coefficientwise derivation fixing $s$, the cyclic chain rule gives
\[
 \Delta\operatorname{Tr}W(X)
 =\operatorname{Tr}\bigl((\Delta W)(X)\bigr)
  +\sum_{b\in Q_1}\operatorname{Tr}\bigl((\Delta X_b)(\partial_b W)(X)\bigr).
\]
The sum vanishes by the Jacobian relations. First take $\Delta=d/ds$. The coefficients of $W$ lie in $\kappa$, so $\operatorname{Tr}W(X)$ is constant. Its constant term is zero because every positive-length cycle acts nilpotently on $X/sX$. Now extend $\partial$ coefficientwise, fixing $s$, and apply the formula to this zero trace. This proves~\eqref{eq:critical-trace}. Both differentiations are valid for completed potentials. Indeed every path of length $m$ has order at least $\lfloor m/h\rfloor$ in $s$. Removing one arrow in the cyclic derivative still leaves a path whose order tends to infinity.

\emph{The contradiction.} Apply~\eqref{eq:critical-trace} to $M$ with $\kappa=k'$. Each $\partial/\partial t_\gamma$ extends to $k'$ in characteristic zero. Thus the trace of $\gamma(p,r)$ on $M$ is zero for every chosen cyclic word.

Let $\mathfrak i$ be the closed ideal of $K_0$ generated by the reverse paths. Since the original $p_h,r_h$ topologically generate the corner, the closure of $\mathfrak i^{\ell}$ is the closed span of paths with at least $\ell$ reverse arrows. Paths with distinct initial and terminal vertices have trace zero by the decomposition into vertex spaces. The cyclic paths have trace zero on $M$ by~\eqref{eq:critical-trace}, and their trace agrees with their trace on $V=Me$. By continuity, $\operatorname{Tr}_V(\mathfrak i^{\ell})=0$.

Choose $z$ in the maximal ideal of $Z$ whose image in $\mathcal O$ is nonzero. Lemma~\ref{geom:cap} makes $K_0/\mathfrak i$ a finite-dimensional $k'$-vector space, hence a finite-length $Z$-module, so $z^d1_{K_0}$ belongs to $\mathfrak i$ for some $d$. The element $z^{d\ell}1_{K_0}$ of $\mathfrak i^{\ell}$ acts on the regular $L$-module by a scalar and has trace $(\dim_L\Lambda)z^{d\ell}\ne0$. This contradiction proves finiteness on every component.

\emph{Polynomial specialization.} For a completed Jacobian algebra $A$ with arrow ideal $\mathfrak a$ and an integer $d\ge1$,
\begin{equation}\label{eq:jacobian-truncation} \dim A\le d\quad\Longleftrightarrow\quad\dim A/\mathfrak a^{d+1}\le d. \end{equation}
The bound on the right forces $\mathfrak a^j=\mathfrak a^{j+1}$ for some $j\le d$, and separatedness then gives $\mathfrak a^j=0$. This proves~\eqref{eq:jacobian-truncation}. In the truncated path algebra, path multiples of the cyclic derivatives span the Jacobian ideal. Hence the bound $\dim A/\mathfrak a^{d+1}\le d$ is a Zariski-open condition on the finitely many coefficients through degree $d+1$. Take $d$ at least the dimension obtained over $k'$. A minor of the matrix of relations giving the required rank is a nonzero polynomial in finitely many correction coefficients. Since $k$ is infinite, we can specialize those coefficients to $k$ so that the minor remains nonzero. Set the parameters of all remaining words to zero. Only finitely many words have appeared, and $p_h,r_h$ are finite path combinations, so the correction is polynomial.

Each added cycle contains at least three reverse paths, all joining distinct selected left vertices. Cutting at one arrow or two consecutive arrows leaves at least one of them intact. That path acts by zero whenever the support meets $S$ in at most one vertex. This proves the claims about the correction and its derivatives.
\end{proof}

A potential is \emph{rigid} if every potential on its quiver is cyclically equivalent to an element of its Jacobian ideal~\cite[Definition~6.10]{DWZPotentials}. It is \emph{nondegenerate} if every finite sequence of mutations yields reduced quivers without oriented two-cycles~\cite[\S\S7--8]{DWZPotentials}.

\begin{proposition}\label{last:local-finiteness}
Suppose $C_J$ is Dynkin and the attachment and matching hypotheses hold. Assume that the restriction of the left Jacobian algebra to $U_1\sqcup R$ and the full right algebra $\mathcal J_2$ are finite dimensional. If the selected left extracted presentations and the right attachment presentations are rigid, then $W_0$ is Jacobi-finite.

If the restriction of $W_0$ to the complement of $S$ is rigid, then $W_0$ is rigid and nondegenerate.
\end{proposition}
\begin{proof}
The left mutable algebra is a quotient of the restriction to $U_1\sqcup R$, so Proposition~\ref{geom:primitive} applies. The first two assertions of Lemma~\ref{geom:cap} give the preprojective quotient at $S$ using rigidity at the selected vertices. Primitive return paths at $R$ do not enter this calculation because the derivatives at the added arrows $\alpha_\pi$ kill all primitive paths from $S$ to $R$.

The Dynkin preprojective algebra is finite dimensional, hence so is the corner at $S$. Deleting $S$ gives the product of the two finite-dimensional algebras in the hypotheses. The corner criterion in Lemma~\ref{geom:cap} proves Jacobi-finiteness.

In characteristic zero the vertex classes span the zeroth Hochschild homology of a Dynkin preprojective algebra~\cite[Proposition~6.4.1 and Theorem~13.1.1]{SchedlerHH0}. They therefore span the corresponding homology of its quotient $e_S\mathcal J e_S$. The \emph{reduced trace space} is the quotient by commutators and vertex classes. On these spaces deletion of $S$ induces a surjection whose kernel is spanned by the classes of cycles visiting $S$. Rotating each such cycle to start in $S$ shows that its class is zero. If the restricted potential is rigid, its reduced trace space vanishes. Hence $W_0$ is rigid and therefore nondegenerate~\cite[Corollary~8.2]{DWZPotentials}.
\end{proof}

\subsection{Boundary representations and \texorpdfstring{$\mu$}{mu}-supported presentations}\label{geom:boundary-section}

Use $W_0$ or a correction from Theorem~\ref{geom:jacobi}, and assume the resulting Jacobian algebra is finite dimensional. Write $S_w$ for the simple at $w$.

Consider the one-vertex extension of the right factor by $D_i=\tau_2^{-1}E_{2,i_2}$ at $s_i$ used in $W_{\rm att}$. The attachment presentation is rigid by Lemma~\ref{geom:translations} and invariance of rigidity under translation. Its corner at $s_i$ is $ke_{s_i}$, and deleting $s_i$ leaves $\mathcal J_2$. Hence the extension is Jacobi-finite~\cite[Lemmas~1.10(3) and~4.14]{FeiI}. Write $A^{(i)}$ for its Jacobian algebra. Its projective $G_i$ and injective $H_i^R$ at $s_i$ fit into the short exact sequences~\cite[Corollary~1.11(2)]{FeiI}
\[ 0\longrightarrow D_i\longrightarrow G_i\longrightarrow S_{s_i}\longrightarrow0,\qquad 0\longrightarrow S_{s_i}\longrightarrow H_i^{R}\longrightarrow E_{2,i_2}\longrightarrow0. \]
Define $T_i$ by combining $E_{1,i_1}$ on the left factor quiver with $H_i^R$ on the one-vertex extension on $\{s_i\}\sqcup V_2$, identifying their one-dimensional spaces at $s_i$. Define $\widehat D_i$ in the same way from $E_{1,i_1}^*$ and $G_i$. All matching arrows and the arrows added at the remaining left frozen vertices act by zero.

Extend the modules in these sequences by zero on the other factor, with all added arrows acting by zero. The short exact sequences give $D_i\subseteq\widehat D_i$ with quotient $E_{1,i_1}^*$, and $E_{1,i_1}\subseteq T_i$ with quotient $E_{2,i_2}$, as representations of the underlying quiver.

\begin{proposition}\label{geom:inventory}
The representation $T_i$ is the boundary representation at $i_2$, and $\widehat D_i$ is the dual boundary representation at $\sigma_2(i_2)$. The other dual boundary representations are the extensions by zero of $E_{1,q}^*$ for $q\in R$ and $E_{2,v}^*$ for $v\in F_2\setminus\sigma_2(J_2)$. For every $\mathcal J_2$-module $X$, there are natural isomorphisms
\[ \operatorname{Ext}^1_{\mathcal J}(E_{1,i_1}^*,X)\simeq\operatorname{Hom}_{\mathcal J_2}(D_i,X),\qquad \operatorname{Ext}^1_{\mathcal J}(X,E_{1,i_1})\simeq\operatorname{Hom}_{\mathcal J_2}(X,E_{2,i_2}). \]
The two boundary extensions correspond to the identities of $D_i$ and $E_{2,i_2}$, respectively. Each spans its one-dimensional extension space.
\end{proposition}

\begin{proof}
\emph{The local maps.} We first check that $T_i$ and $\widehat D_i$ satisfy the Jacobian relations. The original relations hold on the factor quivers. Every derivative of a matching term contains a path between distinct selected vertices, at one of which the space is zero. The relations at the added arrows from a remaining left frozen vertex $q$ hold because the space at $q$ is zero. Theorem~\ref{geom:jacobi} shows that a correction leaves these relations and the local maps below unchanged.

For a representation $M$ write $M_{\rm in}(w)=\bigoplus_{u\to w} M(u)$ and $M_{\rm out}(w)=\bigoplus_{w\to u} M(u)$, with one summand for each arrow. The arrows induce maps $\alpha_w:M_{\rm in}(w)\to M(w)$ and $\beta_w:M(w)\to M_{\rm out}(w)$. Cutting the potential at consecutive arrows through $w$ gives $\gamma_w:M_{\rm out}(w)\to M_{\rm in}(w)$. The multiplicity at $w$ in the source of a minimal projective presentation is $\dim(\ker\alpha_w/\operatorname{im}\gamma_w)$. The corresponding multiplicity in the second term of a minimal injective presentation is $\dim(\ker\gamma_w/\operatorname{im}\beta_w)$~\cite[(1.3)--(1.5)]{FeiI}. When $M(w)=0$, these are the dimensions of the cokernel and kernel of $\gamma_w$.

\emph{Cancellation at the other selected vertices.} Fix $j\ne i$ and consider $s_j$. Before including the matching terms, the summands of the local map from the left factor and the right extensions can be treated separately. For $T_i$, the left map is obtained by applying $\operatorname{Hom}(-,V_{1,i_1})$ to the presentation at $j_1$. Its cokernel is the left primitive path space $s_i\to s_j$ by Proposition~\ref{geom:primitive}.

The right map has cokernel $\mathsf E(D_j,E_{2,i_2})$, dual to $\operatorname{Hom}(E_{2,i_2},E_{2,j_2})$ since $\tau D_j=E_{2,j_2}$. The boundary representations are generated by their one-dimensional frozen spaces and vanish at the other frozen vertices, so this Hom space has dimension $\delta_{ij}$. Thus the right map is surjective at $s_j$. Its kernel is $\operatorname{Hom}(D_j,E_{2,i_2})$. Auslander--Reiten duality identifies this kernel with the dual of $\mathsf E(D_i,D_j)$, the right primitive path space $s_j\to s_i$.

More explicitly, a right primitive path from $s_j$ to $s_i$ is represented by a linear combination of paths $bu$ with $b:s_j\to w$. The component $x_b$ of a right kernel vector lies in $E_{2,i_2}(w)=H_i^R(w)=(e_w A^{(i)}e_{s_i})^*$. Its pairing with $bu$ is $x_b(u)$. This descends to the primitive space because the tail relations hold in $A^{(i)}$ and the kernel equations annihilate the relations from $D_j$. This is exactly the dual of the cutting map of Proposition~\ref{geom:primitive}.

Write $A,B$ for the left and right maps before matching. Let $m,n$ count the added arrows $s_j\to s_i$ and $s_i\to s_j$, respectively. On $T_i$, all incoming left arrows and outgoing right arrows at $s_i$ act by zero. Thus matching can only map right columns or new columns to left rows or new rows. Since $B$ is surjective, eliminating its image and that of $A$ leaves $\ker A$ unchanged and reduces the calculation to
\[ \ker B\oplus k^m \longrightarrow \operatorname{coker} A\oplus k^n . \]
For $p:s_i\to s_j$ and $q:s_j\to s_i$, cutting $-pq$ at $s_j$ sends the coordinate dual to $q$ to the class of $p$, up to sign. A parallel pair directed toward $s_j$ supplies a new column hitting the class of $p$. A parallel pair directed away from $s_j$ supplies a new row reading the coordinate dual to $q$. In the last two cases the column or row comes from the reverse arrow in $a(p-q)$. Thus the reduced map has a signed permutation matrix in the matched bases. It follows that $\gamma_{s_j}$ is surjective and its kernel is the original left kernel.

On $\widehat D_i$ the right block has zero kernel since $\operatorname{Hom}(D_j,D_i)=0$. Its cokernel is the right primitive space from $s_i$ to $s_j$, and the left kernel is dual to the left primitive space from $s_j$ to $s_i$. Interchanging the two sides in the same evaluation proves injectivity, with cokernel the original left cokernel. In both calculations a term of the original left potential with further frozen visits contributes zero. Each remaining visit meets a zero space or uses an incoming map at the generator of a boundary representation or an outgoing map at the socle of a dual boundary representation.

\emph{Projectivity and injectivity on the restrictions.} Temporarily delete the original left frozen vertices other than $s_i$. In the right one-vertex extension, write the coordinate at $s_i$ first and let $B$ be the signed arrow matrix, with positive entries for outgoing arrows. Its new row on $V_2$ is $\delta(D_i)=-\check\delta(E_{2,i_2})$. Applying $\check\delta(M)=\delta(M)+(\dim M)B$~\cite[\S1.1]{FeiI} to the injective $H_i^R$ and projective $G_i$ gives
\[ \delta(H_i^R)=(0,\delta(E_{2,i_2})),\qquad \check\delta(G_i)=(0,\check\delta(D_i)). \]
Indeed, the first entries are $1+\delta(D_i)\cdot\dim E_{2,i_2}$ and $1-\delta(D_i)\cdot\dim D_i$. Both vanish by the Euler identity, since $\operatorname{hom}(D_i,E_{2,i_2})=\mathsf e(D_i,D_i)=0$, $\mathsf e(D_i,E_{2,i_2})=\dim_k\operatorname{End}(E_{2,i_2})=1$, and $\operatorname{hom}(D_i,D_i)=1$. Skew-symmetry gives equal projective and injective self-pairings, hence rigidity for both presentations. Thus these weights determine the terms of the corresponding minimal presentations.

The boundary representation $E_{2,i_2}$ is the quotient of $P_{i_2}$ by paths through other right frozen vertices. It is generated at $i_2$, and its first relations are generated at those other frozen vertices. The dual statement holds for $D_i$. Thus $H_i^R$ becomes projective at $i_2$ on $U_2\cup\{s_i,i_2\}$, and $G_i$ becomes injective at $\sigma_2(i_2)$ on $U_2\cup\{s_i,\sigma_2(i_2)\}$.

On $U_1\cup\{s_i\}$, the modules $E_{1,i_1}$ and $E_{1,i_1}^*$ are projective and injective at $s_i$, respectively. Given a map from $H_i^R$ to a module restricted to $U_2\cup\{s_i,i_2\}$, the component at $s_i$ determines a unique map out of $E_{1,i_1}$. The two maps give a map out of $T_i$. Dually, a map into $G_i$ from a module restricted to $U_2\cup\{s_i,\sigma_2(i_2)\}$ extends uniquely to a map into $\widehat D_i$. This identifies $T_i$ and $\widehat D_i$ with the required projective and injective before restoring the other selected left vertices.

We restore the other selected left vertices. An extension by or of a simple at any vertex of the smaller quiver still has zero spaces at the restored vertices. At a restored vertex, the local map is surjective for $T_i$ and injective for $\widehat D_i$. Hence the restored vertices contribute no first projective relations for $T_i$ or first injective relations for $\widehat D_i$, respectively. Their simple top and socle are unchanged. This proves the claimed boundary identifications.

\emph{The remaining dual boundaries.} For $q\in R$, every path from $S$ to $q$ is zero by Lemma~\ref{geom:cap}. After the other frozen vertices are deleted, the injective at $q$ therefore has zero spaces on $S$ and $V_2$. Its remaining paths and relations are those of the original left injective.

For $v\in F_2\setminus\sigma_2(J_2)$, every nonzero submodule of $E_{2,v}^*$ meets its socle $S_v$, while $D_i(v)=0$ for each $i$. Thus $\operatorname{Hom}(D_i,E_{2,v}^*)=0$, which is the kernel of the local map at $s_i$ on the zero extension of $E_{2,v}^*$. The original injective data of $E_{2,v}^*$ are unchanged, so the zero extension is injective after deleting the other frozen vertices.

\emph{Extension classes.} Set $s=s_i$. In each extension in the statement, the end terms have disjoint supports. The original left arrows act as prescribed and the added arrows between original left frozen vertices act by zero. Restriction to $\{s\}\sqcup V_2$ gives an extension over $A^{(i)}$ with left-factor term $S_s$ and right-factor term $X$. Conversely, an extension over $A^{(i)}$ combines uniquely with the given left module. Derivatives of matching or correction terms still pass through an original left frozen vertex other than $s$, so they act by zero. The combined action extends to the completed path algebra because sufficiently high powers of the arrow ideal kill each end term and therefore also the extension. The two constructions are inverse on extensions and on maps fixing the end terms.

To compute the two extension spaces over $A^{(i)}$, apply $\operatorname{Hom}(-,X)$ to $0\to D_i\to G_i\to S_s\to0$, and apply $\operatorname{Hom}(X,-)$ to $0\to S_s\to H_i^R\to E_{2,i_2}\to0$. The projectivity of $G_i$ and injectivity of $H_i^R$, together with $X(s)=0$, give the two Hom isomorphisms. The connecting maps send the identity maps of $D_i$ and $E_{2,i_2}$ to the boundary extensions. Both endomorphism rings are $k$, by the simple socle of $D_i$ and the simple top of $E_{2,i_2}$, each of multiplicity one.
\end{proof}

For a module $M$, the \emph{quiver Grassmannian} $\operatorname{Gr}_{\mathbf d}(M)$ is the projective scheme parametrizing submodules of dimension vector $\mathbf d$. Use variables $\mathbf y=(y_w)_w$ indexed by the vertices, and write $\mathbf y^{\mathbf d}=\prod_w y_w^{\mathbf d(w)}$. The coefficient of this monomial in the \emph{submodule $F$-polynomial} $F_M^{\rm sub}(\mathbf y)$ is the Euler characteristic of $\operatorname{Gr}_{\mathbf d}(M)$ over $\mathbb C$~\cite[Section~7.2]{FeiI}. In the \emph{motivic $F$-polynomial}, the coefficient is the class of the underlying reduced variety in the Grothendieck ring $K_0(\operatorname{Var}_k)$ of $k$-varieties.

\begin{proposition}\label{whole:joined-Gr}
For $\widehat D_i$ as in Proposition~\ref{geom:inventory}, write $s=s_i$ and $\mathbf d=\dim D_i$. For a dimension vector $(a,b)$, with $a$ on the left and $b$ on the right, there are natural isomorphisms
\[
 \operatorname{Gr}_{(a,b)}(\widehat D_i)\simeq
 \begin{cases}
 \operatorname{Gr}_{b}(D_i), & a=0,\\
 \operatorname{Gr}_{a-\mathbf e_s}(E_{1,i_1}^*/S_s), & a(s)=1,\ b=\mathbf d,\\
 \varnothing, & \text{otherwise}.
 \end{cases}
\]
For the factor variables $\mathbf y_1,\mathbf y_2$, both the ordinary and the motivic submodule polynomials satisfy
\[
\begin{aligned}
 F_{\widehat D_i}^{\rm sub}&=F_{D_i}^{\rm sub}(\mathbf y_2)+y_s\mathbf y_2^{\mathbf d}F_{E_{1,i_1}^*/S_s}^{\rm sub}(\mathbf y_1)\\
 &=F_{D_i}^{\rm sub}(\mathbf y_2)+\mathbf y_2^{\mathbf d}\bigl(F_{E_{1,i_1}^*}^{\rm sub}(\mathbf y_1)-1\bigr).
\end{aligned}
\]
\end{proposition}
\begin{proof}
The restriction of $\widehat D_i$ to the first factor quiver is $E_{1,i_1}^*$, whose socle $S_s$ is essential. If a submodule $N\subseteq\widehat D_i$ has $N(s)=0$, its left restriction is zero. It is the extension by zero of a submodule of $D_i$. Restriction to the second factor quiver and extension by zero give inverse morphisms of the corresponding Grassmannians.

If $N(s)\ne0$, it contains the one-dimensional space at $s$. In the one-vertex extension on $\{s\}\sqcup V_2$, this space generates $G_i$, so $N$ contains $D_i$. The quotient $N/D_i$ is then a submodule of $E_{1,i_1}^*$ containing $S_s$, hence is determined by its image in $E_{1,i_1}^*/S_s$. Taking images and inverse images along $\widehat D_i\to E_{1,i_1}^*\to E_{1,i_1}^*/S_s$ gives the Grassmannian isomorphism. These constructions apply to locally free families of submodules and commute with base change, so they identify the schemes. Summing Euler characteristics or classes of varieties proves the polynomial identities. The last equality uses that every nonzero submodule of $E_{1,i_1}^*$ contains $S_s$.
\end{proof}

The \emph{submodule Newton polytope} $\mathcal N(M)$ is the convex hull of the dimension vectors of submodules of $M$. Over $\mathbb C$, this is the Newton polytope of $F_M^{\rm sub}$~\cite{FeiCombinatorics}. The proposition gives
\[ \mathcal N(\widehat D_i) =\operatorname{conv}\bigl((\{0\}\times\mathcal N(D_i)) \cup ((\mathbf e_s+\mathcal N(E_{1,i_1}^*/S_s))\times\{\mathbf d\})\bigr). \]

For a real weight $\delta$, the \emph{tropical $F$-polynomial} $f_M(\delta)=\max_{N\subseteq M}\delta(\dim N)$ is the support function of $\mathcal N(M)$. The zero submodule gives $f_M(\delta)\ge0$. The \emph{dual tropical $F$-polynomial} is $\check f_M(\delta)=\max\{\delta(\dim Q):M\twoheadrightarrow Q\}$~\cite[Definition~2.6]{FeiI}.

For any row vector $\delta$, write $[\delta]_+$ for its coordinatewise positive part. When $\delta$ is integral, the \emph{presentation space} of weight $\delta$ consists of maps $P([-\delta]_+)\to P([\delta]_+)$, with $P(b)=\bigoplus_w P_w^{b(w)}$. A property holds for a \emph{general presentation} of weight $\delta$ if it holds on a nonempty Zariski-open subset of this affine space. We write $\operatorname{hom}(\delta,M)$ and $\mathsf e(\delta,M)$ for the generic values of $\operatorname{hom}(d,M)$ and $\mathsf e(d,M)$, respectively. A projective presentation is \emph{$\mu$-supported} if its cokernel vanishes at every frozen vertex. The weight is $\mu$-supported if this holds for a general presentation of that weight. For finite-dimensional Jacobian algebras, this is equivalent to $\operatorname{hom}(\delta,E_v^*)=0$ for every frozen vertex $v$~\cite[Theorem~4.16]{FeiI}.

A mutation sequence of QPs is \emph{admissible} if, just before each mutation, the reduced quiver has no loop or oriented two-cycle incident with the vertex to be mutated. A boundary or dual boundary representation at a frozen vertex $v$ is \emph{reachable} if an admissible sequence of mutations at mutable vertices takes it to the simple at $v$~\cite[Definition~4.7]{FeiI}. Following~\cite[Section~8.1]{FeiI}, the resulting seeds are \emph{$v$-optimized} for a boundary representation and \emph{dually $v$-optimized} for a dual boundary representation. The corresponding cluster charts are sink and source charts, respectively~\cite[Section~2]{TensorFiltered}. One sufficient condition for $f_M(\delta)=\operatorname{hom}(\delta,M)$ at every integral $\delta$ is that an admissible sequence in the full quiver takes $M$ to a decorated representation with zero ordinary part~\cite[Theorem~3.22]{FeiTropicalF}.

We identify $s_i$ with $i_1$ in $V_1$. Let $D$ be the $V_2\times V_1$ matrix with column $(\dim D_i)^{\mathsf T}$ at $s_i$ and zero columns elsewhere. Write a weight as $\delta=(\delta_1,\delta_2)$ in the coordinates of $V_1,V_2$. The tensor factorization map on presentation weights and its inverse are the shears
\[ \Phi_{\mathrm{pres}}(\delta_1,\delta_2)=(\delta_1+\delta_2 D,\delta_2),\qquad \Phi_{\mathrm{pres}}^{-1}(\eta_1,\eta_2)=(\eta_1-\eta_2 D,\eta_2). \]
The \emph{boundary cone} of a QP is the cone of real weights $\delta$ with $\delta(\dim N)\le0$ for all submodules $N$ of all dual boundary representations.

\begin{theorem}\label{geom:rsk}
The shear $\Phi_{\mathrm{pres}}$ maps the boundary cone of the $\tau$-amalgamation onto the product of the two factor boundary cones. The map also gives a bijection from the $\mu$-supported integral presentation weights of the $\tau$-amalgamation to pairs of $\mu$-supported factor weights.

Write $(\eta_1,\eta_2)=\Phi_{\mathrm{pres}}(\delta)$ and fix a selected color $i$. For every real weight $\delta$ we have
\[ f_{\widehat D_i}(\delta)=\max\{f_{E_{1,i_1}^*}(\eta_1),f_{D_i}(\eta_2)\}. \]
For every integral weight $\delta$ we also have
\[ \operatorname{hom}(\delta,\widehat D_i)=\max\{\operatorname{hom}(\eta_1,E_{1,i_1}^*),\operatorname{hom}(\eta_2,D_i)\}. \]
\end{theorem}

\begin{proof}
\emph{The real cone.} By Proposition~\ref{whole:joined-Gr}, a submodule with nonzero space at $s_i$ has dimension vector $(a,\dim D_i)$ with $a(s_i)=1$ and no other nonzero selected coordinate. Its evaluation against $\delta$ is $(\delta_1+\delta_2D)(a)$. These submodules account for the nonzero submodules of $E_{1,i_1}^*$. The submodules vanishing at $s_i$ give $f_{D_i}(\eta_2)$. Since this value is nonnegative, including the zero submodule of $E_{1,i_1}^*$ leaves the maximum unchanged. This proves the first formula.

At the other frozen vertices the dual boundary representations are extensions by zero, and the corresponding polynomials are $f_{E_{1,q}^*}(\delta_1+\delta_2 D)$ and $f_{E_{2,v}^*}(\delta_2)$. For the left polynomial, the shear has no effect because $E_{1,q}^*$ vanishes on $S$. The support functions are nonnegative. Hence the cone inequalities are equivalent to the vanishing of all these maxima. Proposition~\ref{geom:inventory} accounts for all dual boundary representations, and the shear therefore identifies the cone with the product of the factor cones.

\emph{Integral weights.} For an integral weight $\delta$, evaluate a general presentation on $\widehat D_i$. In factor order, the induced linear map has matrix $\left(\begin{smallmatrix}A&0\\ C&B\end{smallmatrix}\right)$, with $A,B$ the factor evaluations on $E_{1,i_1}^*,D_i$ at weights $\delta_1,\delta_2$, respectively. Paths from $V_2$ to $V_1$ act by zero since $D_i$ is a submodule. The new arrows between left vertices act by zero as well. Thus the diagonal blocks involve only paths in their respective factors, with the original action.

The lower left matrix $C$ is arbitrary. To see this, set $s=s_i$. Evaluations of left paths $u\to s$ span $E_{1,i_1}^*(u)^*$, since $E_{1,i_1}^*$ is the injective at $s$ on $U_1\cup\{s\}$. Evaluations along $s\to w$ span $D_i(w)$, since the space at $s$ generates $G_i$. Concatenating these paths gives all rank-one maps $E_{1,i_1}^*(u)\to D_i(w)$ up to linear combinations on each side. Different pairs of projective summands vary independently, so $A,B,C$ are independently general.

Write $a=\dim\ker A$, $b=\dim\ker B$, and $t=\delta_2\cdot\dim D_i$. Projection to the first coordinate gives the exact sequence
\[
 0\longrightarrow\ker B\longrightarrow
 \ker\begin{pmatrix}A&0\\C&B\end{pmatrix}
 \longrightarrow\ker A\xrightarrow{\ \overline C\ }\operatorname{coker} B.
\]
The induced map $\overline C$ is general. Since $\dim\operatorname{coker}B=b-t$, the dimension of the full kernel is $b+[a-(b-t)]_+=\max\{b,a+t\}$.

Let $h$ be the generic kernel dimension for $E_{1,i_1}^*$ with the $s$-coordinate of $\delta_1$ set to zero. A positive coordinate $c$ at $s$ adds $c$ zero columns because $E_{1,i_1}^*(s)$ is its socle. A negative coordinate adds $-c$ arbitrarily chosen rows by the left path evaluation. Their restrictions to the original kernel have generic rank $\min(h,-c)$. Both cases give kernel dimension $[h+c]_+$. The remaining coordinates in $S$ do not contribute, because $E_{1,i_1}^*$ vanishes there. Consequently $a=[h+\delta_1(s)]_+$ and $\operatorname{hom}(\eta_1,E_{1,i_1}^*)=[h+\delta_1(s)+t]_+$. As $b=\operatorname{hom}(\eta_2,D_i)\ge\max(0,t)$, this gives the claimed maximum.

At a right frozen vertex outside the selected partners, the generic Hom dimension is the same as in the right factor. At a remaining left frozen vertex $q$, evaluate over the restriction to $U_1\cup\{q\}$. This Jacobian algebra is the same for the glued quiver and the left factor, and $\delta$ and $\eta_1$ agree on its vertices. In each case the vertex quotient is surjective on maps between projectives. The vanishing criterion for $\mu$-support now proves the integral bijection.
\end{proof}

An integral weight lies in the boundary cone exactly when some positive integral multiple of it is $\mu$-supported. One direction follows from $f_{E^*}(\delta)\le\operatorname{hom}(\delta,E^*)$. For the other, choose a common $n>0$ such that $\operatorname{hom}(n\delta,E^*)=nf_{E^*}(\delta)$ for all dual boundary representations~\cite[Theorem~3.6]{FeiTropicalF}. If the two functions already agree at $\delta$ for each boundary, $\mu$-support at $\delta$ is equivalent to membership in the cone.

\section{Orthogonal projections of presentations}\label{geom:orthogonal}

\subsection{The projection functors}

Let $\mathcal J$ be the finite-dimensional Jacobian algebra of a $\tau$-amalgamation as in Section~\ref{geom:construction}, and write $\operatorname{rad}\mathcal J$ for its Jacobson radical. We realize the two components of $\Phi_{\mathrm{pres}}$ by orthogonal projections. The right projection recovers the right factor. For the left projection we first give a presentation of the perpendicular algebra and then compare it with the left factor by passing to a common quotient. We use this quotient to prove joint generality in Theorem~\ref{geom:genericity}.

The \emph{right perpendicular category} of a presentation $h:P^-\to P^+$ is the full subcategory $h^\perp$ of finite-dimensional modules $N$ for which the induced map $\operatorname{Hom}_{\mathcal J}(P^+,N)\to\operatorname{Hom}_{\mathcal J}(P^-,N)$ is an isomorphism. If $h$ is rigid, this category is equivalent to the module category of a basic finite-dimensional algebra, called the \emph{perpendicular algebra}. The inclusion has a left adjoint, which sends projective modules to projective objects of $h^\perp$~\cite[Theorem~2.2 and Corollary~2.3]{FeiProj}. Applying this adjoint to the two projectives and their differential gives the \emph{orthogonal projection} of a presentation.

We regard $P_{\rm L}=\bigoplus_{u\in V_1}P_u$ as a presentation concentrated in degree zero. For $w\in V_2$, a \emph{left approximation} of $P_w$ by summands of finite direct sums of $P_{\rm L}$ is a map $h_w:P_w\to R_w$ into one of those summands through which all maps from $P_w$ to such summands factor. It is \emph{minimal} if every endomorphism $a$ of $R_w$ satisfying $a h_w=h_w$ is invertible. We regard $h_w$ as a complex in degrees $-1$ and $0$.

\begin{proposition}\label{geom:projections}
For each $w\in V_2$, there is a minimal left approximation
\[ h_w:P_w\longrightarrow \bigoplus_{i\in J}P_{s_i}^{\,D(w,s_i)}. \]
The direct sum $H=\bigoplus_{w\in V_2}h_w$ is the \emph{negative complement} of $P_{\rm L}$, so $P_{\rm L}\oplus H$ is a maximal rigid two-term complex. The perpendicular algebras for $H$ and $P_{\rm L}$ are a Jacobian algebra $\mathcal J_{\rm L}$ on $V_1$ and the right factor algebra $\mathcal J_2$, respectively. We write $\pi_{\rm L}$ and $\pi_{\rm R}$ for the corresponding projections. They send a presentation of weight $(\delta_1,\delta_2)$ to presentations of weights $\delta_1+\delta_2D$ and $\delta_2$, respectively.
\end{proposition}

\begin{proof}
We compute the multiplicity of $P_u$ in the target of a minimal left approximation as the dimension of $e_u\mathcal J e_w/e_u(\operatorname{rad}\mathcal J)e_{V_1}\mathcal J e_w$. This quotient consists of maps $P_w\to P_u$ modulo compositions through a left projective for which the map to $P_u$ lies in the radical. Indeed, precomposition with $h_w$ gives a surjection $\operatorname{Hom}_{\mathcal J}(R_w,P_u)\to\operatorname{Hom}_{\mathcal J}(P_w,P_u)$. Its kernel lies in the radical by minimality, and the radical of the source maps onto the subspace of radical compositions. A path from $u$ to $w$ therefore gives zero if it visits a left vertex after $u$. For $u\in U_1\sqcup R$, every path to $w\in V_2$ passes through a selected left vertex, so the multiplicity is zero.

When $u=s_i$, the paths that remain lie in the one-vertex extension at $s_i$. Every derivative of a matching or correction term contains a path between distinct original left frozen vertices and hence gives zero in the quotient. The remaining relations are those in the one-vertex extension. By its construction, the space at $w$ is $D_i(w)$. Choose path representatives for a basis of each of these spaces and use them as the components of $h_w$. The minimal left approximations give $H$ by the negative completion construction~\cite[Equation~(5.2)]{GeomDF} (see also~\cite[\S1.4]{FeiProj}).

A module belongs to $P_{\rm L}^\perp$ exactly when it vanishes on $V_1$. Deleting $V_1$ gives $\mathcal J_2$. A module $N$ belongs to $H^\perp$ exactly when the chosen paths induce the evaluation isomorphisms
\begin{equation}\label{geom:eval} \bigoplus_i N(s_i)\otimes_k D_i(w)\ \xrightarrow{\;\sim\;}\ N(w)\qquad (w\in V_2). \end{equation}
Let $I_{V_a}$ denote the identity matrix indexed by $V_a$. The weight matrix of $P_{\rm L}\oplus H$, with the rows ordered by the indicated summands and the columns by $V_1,V_2$, is $\left(\begin{smallmatrix}I_{V_1}&0\\D&-I_{V_2}\end{smallmatrix}\right)$. It is its own inverse. The columns of the inverse indexed by $P_{\rm L}$ are nonnegative, so $P_{\rm L}$ is the positive complement of $H$. The signed-completion formulas give the matrices $\binom{I_{V_1}}{D}$ and $\binom{0}{I_{V_2}}$ of simple dimension vectors for $H^\perp$ and $P_{\rm L}^\perp$, respectively~\cite[Lemmas~3.5 and~3.7 and Remark~5.8]{FeiProj}. By adjunction, the weight of a projected presentation is the original weight multiplied by the corresponding matrix. The algebra $\mathcal J_{\rm L}$ is the completed Jacobian algebra of a quiver with potential on $V_1$. This quiver may have loops or oriented two-cycles~\cite[Corollary~6.7]{FeiProj}.
\end{proof}

\subsection{Projective modules at the glued vertices}

Let $e_{\rm fr}$ be the sum of the idempotents at the frozen vertices $R\sqcup F_2$. The Jacobian algebra of the restriction to the mutable vertices is $\mathcal J_\mu=\mathcal J/\mathcal J e_{\rm fr}\mathcal J$.

\begin{lemma}\label{lem:rigid-seam-projective}
Let $T:P^-\to P^+$ be a minimal rigid presentation over $\mathcal J$ with $\mu$-supported cokernel. If its weight restricts to $\mathbf e_s$ on the mutable vertices, then $\operatorname{coker}T\simeq e_s\mathcal J_\mu$.
\end{lemma}
\begin{proof}
The two terms of a minimal rigid presentation share no indecomposable summands~\cite{GeomDF}. The mutable weight therefore determines the mutable projectives in both terms. There are none in $P^-$, and $P^+$ has one copy of $P_s$. Tensoring with $\mathcal J_\mu$ kills all frozen projectives and fixes the cokernel, giving the claim.
\end{proof}

\begin{proposition}\label{prop:matched-seam-projective}
For $w\in V_2$, write $Q_w$ for the summand $h_w$ of the negative complement. Its weight is $q_w=(D(w,*),-\mathbf e_w)$, where $D(w,*)$ is the row of $D$ indexed by $w$, and its cokernel is $\mu$-supported. If $w=\sigma_2(k_2)$ for a selected color $k$, then
\begin{equation}\label{energy:seam-projective}
 \operatorname{coker}Q_w\simeq e_{s_k}\mathcal J_\mu .
\end{equation}
Let $\Delta$ be the weight matrix of $P_{\rm L}\oplus H$. The column $c_w$ of $\Delta^{-1}$ paired with the row $q_w$ is
\begin{equation}\label{eq:completion-column}
 c_w=(0,-\mathbf e_w)^{\mathsf T}.
\end{equation}
\end{proposition}
\begin{proof}
The shear sends $q_w$ to the $\mu$-supported pair $(0,-\mathbf e_w)$, so $q_w$ is $\mu$-supported by Theorem~\ref{geom:rsk}. The rigidity of $Q_w$ means that its orbit under changes of bases is open in the presentation space~\cite{GeomDF}. Since this space is irreducible, $Q_w$ has $\mu$-supported cokernel.

For $w=\sigma_2(k_2)$, the supports of the $D_i$ give $\dim D_i(w)=\delta_{ik}$. Thus $Q_w:P_w\to P_{s_k}$, and its mutable weight is $\mathbf e_{s_k}$. Lemma~\ref{lem:rigid-seam-projective} gives~\eqref{energy:seam-projective}.

Proposition~\ref{geom:projections} gives $\Delta^{-1}=\Delta$.
The column at $w\in V_2$ is the one in~\eqref{eq:completion-column}.
\end{proof}

\subsection{A presentation of the left perpendicular algebra}\label{sec:perpendicular-presentation}

Write $\mathcal J=kQ/\mathfrak a$ using an ordinary path algebra and a finitely generated ideal of relations. To do this, choose an arrow-ideal power contained in the closed Jacobian ideal. The paths of that length, together with the cyclic derivatives truncated below that length, give the required relations.

For $w\in V_2$, index the summands of the target of $h_w$ by a set $\mathcal I_w$. The component indexed by $t\in\mathcal I_w$ is represented by a linear combination $p_{w,t}$ of paths from the corresponding selected left vertex $s(w,t)$ to $w$.

\begin{proposition}\label{whole:universal-localization}
Adjoin to $Q$ an arrow $z_{w,t}:w\to s(w,t)$ for each $w\in V_2$ and $t\in\mathcal I_w$. In the ordinary path algebra of the enlarged quiver, impose the relations of $\mathfrak a$ together with
\begin{equation}\label{whole:inverse-relations}
 p_{w,t}z_{w,t'}=\delta_{tt'}e_{s(w,t)},\qquad
 \sum_{t\in\mathcal I_w}z_{w,t}p_{w,t}=e_w .
\end{equation}
If $\mathcal I_w$ is empty, the second relation sets $e_w=0$. The resulting algebra $\mathcal J_H$ is the \emph{universal localization} of $\mathcal J$ at the maps $h_w$. It is finite dimensional. The idempotent $e_{\rm L}=e_{V_1}$ is full, meaning that $\mathcal J_H e_{\rm L}\mathcal J_H=\mathcal J_H$, and $e_{\rm L}\mathcal J_He_{\rm L}\simeq\mathcal J_{\rm L}$ with its vertex idempotents preserved.
\end{proposition}
\begin{proof}
Relations~\eqref{whole:inverse-relations} invert each $h_w$ over $\mathcal J_H$. If an algebra map $f:\mathcal J\to A$ also inverts these maps, the inverse of $h_w\otimes_{\mathcal J}A$ has entries in $f(e_w)Af(e_{s(w,t)})$ satisfying~\eqref{whole:inverse-relations}. Assigning these entries to $z_{w,t}$ gives the unique factorization of $f$ through $\mathcal J_H$.

A right $\mathcal J$-module of any dimension extends to $\mathcal J_H$ exactly when the evaluations~\eqref{geom:eval} are isomorphisms. The inverse evaluations determine the extension and commute with module maps.

Let $L$ be the left adjoint of~\cite[Theorem~2.2]{FeiProj}. Its construction of $L(\mathcal J)$ takes a triangle of presentations with third term a finite sum of summands of $H$, then quotients the new cokernel by the sum of the images of maps from $\operatorname{coker}H$. For any right module $N$ with invertible evaluations, even of infinite dimension, the Hom complex from $H$ to $N$ is acyclic. The triangle preserves maps into $N$, as does the quotient because $\operatorname{Hom}_{\mathcal J}(\operatorname{coker}H,N)=0$. Thus $L(\mathcal J)$ represents $\operatorname{Hom}_{\mathcal J}(\mathcal J,-)$ on this category, as does the regular $\mathcal J_H$-module by extension of scalars. Therefore $\mathcal J_H\simeq L(\mathcal J)$ as right $\mathcal J$-modules, so $\mathcal J_H$ is finite dimensional.

The second relation in~\eqref{whole:inverse-relations} expresses each right idempotent as an element of the ideal generated by $e_{\rm L}$, so $e_{\rm L}$ is full. The corner projective at $u\in V_1$ represents evaluation at $u$. The identity matrix on $V_1$ in Proposition~\ref{geom:projections} shows that the projective at $u$ over $\mathcal J_{\rm L}$ represents the same functor. The sums of the corresponding projectives thus have isomorphic endomorphism algebras, with the vertex labels preserved.
\end{proof}

For $u\in V_1$, take $\mathcal I_u=\{*\}$ and $s(u,*)=u$. Replace each arrow $a:u\to w$ by a matrix $X_a$ whose rows are indexed by $\mathcal I_u$ and columns by $\mathcal I_w$. The $(\lambda,\mu)$ entry is an arrow from $s(u,\lambda)$ to $s(w,\mu)$. For a path $p$, let $X_p$ be the product of the corresponding matrices in traversal order, using diagonal idempotents for the paths of length zero. Extend this assignment linearly to combinations of paths with a common source and target.

\begin{theorem}\label{advance:left-presentation}
The algebra on $V_1$ whose arrows are the entries of the $X_a$ and whose relations are the entries of
\begin{equation}\label{advance:matrix-relations}
 X_r=0\quad(r\in\mathfrak a),\qquad
 (X_{p_{w,t}})_\mu=\delta_{t\mu}e_{s(w,t)}
 \quad(w\in V_2,\ t,\mu\in\mathcal I_w)
\end{equation}
is isomorphic to $\mathcal J_{\rm L}$. It suffices to impose the first family on a finite set of generators of $\mathfrak a$. For each fixed dimension vector on $V_1$, its representation scheme is isomorphic to the locus of $\mathcal J$-representations in which the evaluations~\eqref{geom:eval} are identities in the indicated direct-sum coordinates.
\end{theorem}
\begin{proof}
For the algebra identification we allow modules of arbitrary dimension, as in Proposition~\ref{whole:universal-localization}. For a module with invertible evaluations $N$, identify $N(w)$ with $\bigoplus_{t\in\mathcal I_w}N(s(w,t))$ at each $w\in V_2$ by~\eqref{geom:eval}. The paths $p_{w,t}$ act as the summand inclusions, and the original path relations become $X_r=0$. Conversely, matrices satisfying~\eqref{advance:matrix-relations} define a perpendicular module on those direct sums. These constructions are inverse on modules and their morphisms and preserve evaluation at every left vertex. Taking endomorphism algebras of the sums of projectives representing the evaluations identifies the presented algebra with the corner of Proposition~\ref{whole:universal-localization}. In that corner, the $(\lambda,\mu)$ entry for an arrow $a:u\to w$ is $p_{u,\lambda}a z_{w,\mu}$, with $p_{u,*}=z_{u,*}=e_u$ for $u\in V_1$. The same constructions with free vertex modules over a commutative $k$-algebra give the isomorphism of representation schemes.
\end{proof}

For a basic algebra $A$ with fixed primitive idempotents $e_v$ and a set $F$ of its vertices, let $\mathfrak b_F(A)=\sum_{f,g\in F,\ f\ne g}Ae_fAe_gA$. This is the ideal generated by paths between distinct vertices of $F$, and is zero if $|F|\leq1$.

Let $T$ be the completed Jacobian algebra of the right attachment on $S\sqcup V_2$ before matching, and write $T^\circ=T/\overline{\mathfrak b_S(T)}$. Deleting $S\setminus\{s_i\}$ identifies $e_{s_i}T^\circ$ with the one-vertex extension projective $G_i$. Indeed, $\overline{\mathfrak b_S(T)}$ is contained in the deleted-idempotent ideal, and every path from $s_i$ through a deleted vertex already vanishes in $T^\circ$. The one-vertex extension has corner $ke_{s_i}$ at $s_i$, so every positive-length path with both ends in $S$ vanishes in $T^\circ$.

If the restriction $N'$ of a representation $N$ to the right attachment is a $T^\circ$-module, path action gives a natural map
\[ \bigoplus_{i\in J}N(s_i)\otimes_k G_i\longrightarrow N'. \]
At $S$ it is the identity, and at each $w\in V_2$ it is the evaluation~\eqref{geom:eval}, using $G_i(w)=D_i(w)$ and the chosen path representatives. Conversely, given a left module $L$ with nilpotent arrow action, take this direct sum on the right attachment and identify the spaces at $S$. A morphism extends on the right by tensoring its maps at $s_i$ with $\operatorname{id}_{G_i}$. The combined action extends to the completed path algebra. Any right segment between two left segments of a path has both ends in $S$ and vanishes, so a nonzero path can have at most one left segment and two right segments. Their lengths are bounded by nilpotence of the arrow actions on $L$ and the $G_i$.

For a finite-dimensional algebra $A$, evaluation of right modules at a vertex $v$ is represented by $e_vA$. By Yoneda, natural maps from evaluation at $f$ to evaluation at $g$ are right multiplication by elements of $e_fAe_g=\operatorname{Hom}_A(e_gA,e_fA)$. Thus an equivalence preserving each vertex evaluation identifies the corner spaces and their products.

\begin{corollary}\label{whole:orthogonal-left-recovery}
If $C_J=2\operatorname{Id}$, then $\mathcal J_{\rm L}$ is the Jacobian algebra of the left quiver with added arrows $\alpha_\pi$ and potential $W_1+\sum_\pi\alpha_\pi\pi$ as in~\eqref{geom:potential}. In particular, $\mathcal J_{\rm L}\simeq\mathcal J_1$ if no such arrows are added.
\end{corollary}
\begin{proof}
Write $A$ for the left algebra in the statement. There are no matching or correction terms, and the left and right potentials use disjoint arrow sets. Deleting vertices gives quotient maps from $\mathcal J$ to $A$ and $T$. By Lemma~\ref{geom:cap}, $e_S\mathcal J e_S$ is a quotient of $k^S$, so its image $e_STe_S$ has zero off-diagonal corners. Thus $T=T^\circ$.

For an $A$-module the extension satisfies both sets of Jacobian relations and has invertible evaluations~\eqref{geom:eval}. The path-action map identifies the right restriction of any perpendicular module with this extension of its left restriction. Since the two quivers share only the vertices $S$, restriction and extension are inverse equivalences. They preserve the evaluations at all left vertices, yielding an isomorphism $A\simeq\mathcal J_{\rm L}$ that fixes the vertex idempotents.
\end{proof}

\subsection{A quotient of the left perpendicular algebra}

\begin{theorem}\label{geom:quotient}
The original left arrows induce an isomorphism fixing the vertex idempotents
\[ {\mathcal J}_1/\mathfrak b_{F_1}({\mathcal J}_1)\ \simeq\ {\mathcal J}_{\rm L}/\mathfrak b_{F_1}({\mathcal J}_{\rm L}). \]
The isomorphism identifies the restrictions to $U_1$ and to each $U_1\cup\{f\}$, $f\in F_1$. In particular, the Gabriel quivers of $\mathcal J_1$ and $\mathcal J_{\rm L}$ have the same arrows incident with a mutable vertex, with the same multiplicities.
\end{theorem}

\begin{proof}
Write $A=\mathcal J_1/\mathfrak b_{F_1}(\mathcal J_1)$. By the corner identification in Proposition~\ref{whole:universal-localization}, a path in the glued quiver from $f$ to $g$ in $V_1$ acts on perpendicular modules by an element of $e_f\mathcal J_{\rm L}e_g$. For a module over $\mathcal J_{\rm L}/\mathfrak b_{F_1}(\mathcal J_{\rm L})$, every path between distinct vertices of $F_1$ therefore acts by zero. Each derivative of a matching term, a correction term, or a term $\alpha_\pi\pi$ has a subpath between two such vertices. These derivatives and the added arrows between vertices of $F_1$ thus act by zero. The module restricts to an $A$-module and a $T^\circ$-module, and the path-action map identifies the latter with the right attachment prescribed by its spaces at $S$.

Conversely, extend an $A$-module $E$ by the right attachment and let the added arrows between vertices of $F_1$ act by zero. Every path between distinct vertices of $F_1$ acts by zero. A path in the original left quiver acts through $A$, a path using an added arrow between vertices of $F_1$ has zero action, and any other path entering the right attachment has a positive-length right segment with both ends in $S$. The cyclic derivatives of the added terms therefore act by zero. The extension is perpendicular by~\eqref{geom:eval}.

For distinct $f,g\in F_1$, the action of an element of $e_f\mathcal J_{\rm L}e_g$ on the extended modules is natural in $E$. By Yoneda this action comes from $e_fAe_g=0$. The extension thus factors through $\mathcal J_{\rm L}/\mathfrak b_{F_1}(\mathcal J_{\rm L})$. Restriction and extension are inverse equivalences preserving the left evaluations. They give the stated isomorphism, which is induced by the original left arrows because restriction preserves their action.

The ideal $\mathfrak b_{F_1}$ is contained in each vertex deletion ideal defining the restrictions in the statement. The isomorphism thus identifies those restrictions. An extension between two simples with at least one at a vertex of $U_1$ is supported on $U_1$ together with at most one frozen vertex. The restrictions identify the corresponding $\operatorname{Ext}^1$ spaces and hence the arrow multiplicities.
\end{proof}

\subsection{General presentations}

We use the presentation spaces defined in Section~\ref{geom:boundary-section}. The automorphisms of the source and target projectives act by change of bases. A presentation has $\mu$-supported cokernel exactly when its map at each frozen vertex is surjective, an open condition.

Fix a $\mu$-supported weight $(\delta_1,\delta_2)$ and write $\eta_1=\delta_1+\delta_2D$ and $\eta_2=\delta_2$. We compare the projected presentations after cancelling identity summands. They form a \emph{general pair} if the inverse image of every invariant dense open subset of the product of the two presentation spaces contains a nonempty open subset of the original presentation space. Here invariance means invariance under changes of bases in both factors.

\begin{theorem}\label{geom:genericity}
The orthogonal projections of a general presentation of weight $(\delta_1,\delta_2)$ form a general pair over $\mathcal J_{\rm L}$ and $\mathcal J_2$, and $\eta_1,\eta_2$ are $\mu$-supported over these algebras. The weight $\eta_1$ is also $\mu$-supported over $\mathcal J_1$. The general cokernels of weight $\eta_1$ over $\mathcal J_{\rm L}$ and $\mathcal J_1$ come from the same general presentation over their common quotient on $U_1$.
\end{theorem}

\begin{proof}
\emph{The left projection on modules.} Let $A_\mu$ be the common quotient of $\mathcal J,\mathcal J_{\rm L},\mathcal J_1$ on $U_1$, provided by Theorem~\ref{geom:quotient} and the construction. Suppose $M$ is $\mu$-supported and $N\in H^\perp$. The evaluation at $\sigma_2(i_2)$ identifies $N(s_i)$ with $N(\sigma_2(i_2))$, where $M$ vanishes. Hence any module map $M\to N$ vanishes on $S$. Restrict its image to $V_2$ and extend it by zero at $V_1$. This is a submodule of $N$ supported on $U_2$.

The simple objects of $H^\perp$ are the left simples off $S$ and the one-vertex extension projectives $G_i$, extended by zero. They satisfy~\eqref{geom:eval}, and each has just one nonzero left space, of dimension one, so Proposition~\ref{geom:projections} accounts for all of them. None has a simple submodule at a vertex of $U_2$. For $G_i$ this follows from the essential socle of $D_i$ at its frozen partner. Left exactness of $\operatorname{Hom}(S_u,-)$, where $S_u$ is the ambient simple at $u\in U_2$, gives the same vanishing along a composition series of $N$ in $H^\perp$. Consequently $N$ has no nonzero submodule supported on $U_2$. The map $M\to N$ therefore vanishes on $V_2$ as well as $S$. The quotient of $M$ by the submodule generated by its spaces outside $U_1$ belongs to $H^\perp$, and every map $M\to N$ factors through it uniquely. Thus it is $\pi_{\rm L}(M)$.

\emph{Comparison of the two left algebras.} Let $K$ be an $A_\mu$-module and $S_u$ the simple at $u\in V_1$. The multiplicities of the vertex projective at $u$ in the first two terms of a minimal projective resolution of $K$ are $\dim\operatorname{Hom}(K,S_u)$ and $\dim\operatorname{Ext}^1(K,S_u)$. The maps and extensions involve only vertices in $U_1\cup\{u\}$. By Theorem~\ref{geom:quotient}, both multiplicities agree over $\mathcal J_{\rm L}$ and $\mathcal J_1$. A projective presentation decomposes into the minimal presentation of its cokernel, shifted projectives, and identity summands~\cite[Lemma~1.1]{FeiProj}. Thus the possible projective terms in a presentation of $K$ agree over the two left algebras. Over either algebra, presentations with the same projective terms and isomorphic cokernels differ by a change of bases.

\emph{Joint generality before cancellation.} Write $X$ for the presentation space of weight $(\delta_1,\delta_2)$ and $Y_{\rm L},Y_{\rm R}$ for the spaces with the projected projective terms before cancellation. The $\mu$-supported presentations form a nonempty open subset $X^\mu\subseteq X$. For $d\in X^\mu$, right exactness identifies the cokernels of $\pi_{\rm L}d,\pi_{\rm R}d$ with the images of $\operatorname{coker}d$ under the projections on modules. These cokernels are supported on $U_1$ and $U_2$, respectively. Thus the open loci of $\mu$-supported cokernels in both target spaces are nonempty. The preceding comparison of projective terms gives the same conclusion for the corresponding left space over $\mathcal J_1$.

Let $Z$ be the product of the presentation spaces for $\delta_1|_{U_1}$ over $A_\mu$ and for $\eta_2$ over $\mathcal J_2$. Deleting $F_1$ gives the quotient $A_\mu\times\mathcal J_2$ of $\mathcal J$ and the quotient $A_\mu$ of $\mathcal J_{\rm L}$. The left projection of a projective at a right vertex is a sum of projectives at selected left vertices, which vanish over $A_\mu$. Moreover, every $A_\mu$-module extended by zero satisfies~\eqref{geom:eval}. By adjunction, reducing $\pi_{\rm L}$ to $A_\mu$ is naturally isomorphic to reducing directly. With these identifications of the reduced projectives we obtain the commutative diagram
\[
 \begin{CD}
 X @>{(\pi_{\rm L},\pi_{\rm R})}>> Y_{\rm L}\times Y_{\rm R}\\
 @V{p}VV @VV{q}V\\
 Z @= Z .
 \end{CD}
\]
Both vertical maps are surjective linear maps, since a quotient of algebras is surjective on maps between the corresponding projectives. The right component of $q$ is the identity.

Take an invariant dense open subset $\mathcal U\subseteq Y_{\rm L}\times Y_{\rm R}$ and intersect it with the loci of $\mu$-supported cokernels in both factors. Surjective linear maps are open, so the image of this intersection under $q$ meets $p(X^\mu)$. Choose preimages $(d_{\rm L},d_{\rm R})$ and $d$ in these two sets. Since the right component of $q$ is the identity, $\pi_{\rm R}d=d_{\rm R}$. The cokernels of $\pi_{\rm L}d$ and $d_{\rm L}$ are supported on $U_1$, so reduction to $A_\mu$ fixes both cokernels. Their reduced presentations agree, hence their cokernels are isomorphic.

The left presentations have identical projective terms and isomorphic cokernels, so a change of bases carries one to the other. By invariance, $(\pi_{\rm L}d,\pi_{\rm R}d)\in\mathcal U$, and the inverse image of $\mathcal U$ under the linear projection map is nonempty and open. Likewise, reducing the presentation spaces of weight $\eta_1$ over $\mathcal J_{\rm L}$ and $\mathcal J_1$ to $A_\mu$ gives surjective linear maps. The images of any two nonempty open sets of $\mu$-supported presentations are dense open. A point of their intersection lifts into both chosen sets, and the two cokernels are isomorphic as $A_\mu$-modules.

\emph{Cancellation.} Fix a largest common summand of the two projected terms. The locus where the corresponding component of the differential is invertible is open and nonempty, so it meets the open locus of $\mu$-supported cokernels. Cancellation on this locus is regular by the Schur complement formula. Adjoining an identity on the common summand lifts every presentation in the smaller terms. Thus an invariant dense open subset of the smaller spaces lifts to a nonempty open subset of the larger spaces. Its saturation under change of bases is open, and cancellation is well defined up to isomorphism on each orbit. The general-pair assertion before cancellation now gives the assertion for the projected weights $\eta_1,\eta_2$.
\end{proof}

Over $\mathbb C$, write $\chi$ for Euler characteristic. For a module $M$, the \emph{quotient quiver Grassmannian} $\operatorname{Gr}^{\mathbf e}(M)$ parametrizes quotients of $M$ of dimension vector $\mathbf e$. Its Euler characteristic is the coefficient of $\mathbf y^{\mathbf e}$ in the \emph{quotient $F$-polynomial} $F_M^{\rm quot}(\mathbf y)$.

For a $\mu$-supported weight $-s$, let $M_s$ be the cokernel of a general presentation of that weight. In a chart with variables $\mathbf z$ and exchange matrix $B$, the \emph{generic character} is given by~\cite[Definition~7.5]{FeiI}
\[ X_s=\mathbf z^s\sum_{\mathbf e}\chi\bigl(\operatorname{Gr}^{\mathbf e}(M_s)\bigr)\mathbf z^{-\mathbf e B}. \]
The sum runs over nonnegative dimension vectors on the mutable vertices, extended by zero at the frozen vertices. The \emph{upper cluster algebra} with noninvertible frozen variables is the intersection of the chart rings over the mutation class. Each chart ring consists of Laurent polynomials in its mutable variables with polynomial coefficients in the frozen variables.

By Theorem~\ref{geom:quotient}, $\mathcal J_{\rm L}$ and $\mathcal J_1$ have the same exchange rows at all mutable vertices and hence define the same upper cluster algebra. For a $\mu$-supported weight $\delta=(\delta_1,\delta_2)$ of the $\tau$-amalgamation, write $\eta_1=\delta_1+\delta_2D$ and let $\iota$ be the inclusion of the left perpendicular category.

\begin{corollary}\label{cor:generic-cokernels}
The algebras $\mathcal J_{\rm L}$ and $\mathcal J_1$ have the same $\mu$-supported weights on $V_1$. At these weights, the submodule Newton polytopes and $F$-polynomials of the general cokernels agree, as do their generic characters. The generic Hom and $\mathsf E$ dimensions between $\mu$-supported weights agree as well, together with their canonical decompositions into weights of indecomposable presentations.

For every $\mathcal J_{\rm L}$-module $N$, orthogonal projection gives
\[ \operatorname{hom}_{\mathcal J}(\delta,\iota N)=\operatorname{hom}_{\mathcal J_{\rm L}}(\eta_1,N), \qquad \mathsf e_{\mathcal J}(\delta,\iota N)=\mathsf e_{\mathcal J_{\rm L}}(\eta_1,N). \]
Consequently $f_{\iota N}(\delta)=f_N(\eta_1)$. This equality extends to every real $\delta$ in the boundary cone of the $\tau$-amalgamation.
\end{corollary}
\begin{proof}
The comparison of minimal projective terms in the proof of Theorem~\ref{geom:genericity} is symmetric in the two left algebras. A weight therefore admits a presentation with $\mu$-supported cokernel over one algebra exactly when it does over the other. This condition is open, so their $\mu$-supported weights agree. At such a weight, the general cokernels come from a common general presentation over $A_\mu$. Their submodules and quotients agree because the actions factor through $A_\mu$. Equality of the mutable exchange rows in Theorem~\ref{geom:quotient} then gives equality of the generic characters.

For two $\mu$-supported left weights, choose general presentations over both algebras with the same reductions over $A_\mu$. The Hom complex from the first presentation to the second cokernel can be computed after reduction to $A_\mu$. Its kernel and cokernel therefore have the same dimensions over the two algebras. For the canonical decomposition, decompose the common general cokernel into indecomposable $A_\mu$-modules. Their minimal presentations have the same projective terms over the two algebras by the multiplicity calculation in Theorem~\ref{geom:genericity}. Those terms, together with the terms of the original presentation, also determine the remaining shifted projectives after cancellation. These are the data of the canonical decomposition~\cite[\S4]{GeomDF}.

Adjunction identifies the two-term Hom complex from a presentation $d$ to $\iota N$ with that from $\pi_{\rm L}d$ to $N$. Theorem~\ref{geom:genericity} makes the latter presentation general of weight $\eta_1$ after cancellation, proving the generic Hom and $\mathsf E$ identities.

Taking direct sums of a presentation with $\mu$-supported cokernel shows that each positive integral multiple of its weight is again $\mu$-supported. The Hom identity for those multiples and the asymptotic formula for tropical $F$-polynomials give $f_{\iota N}(\delta)=f_N(\eta_1)$~\cite[Theorem~3.6]{FeiTropicalF}. Each integral point of the boundary cone has a $\mu$-supported positive multiple, as noted after Theorem~\ref{geom:rsk}. The cone is rational polyhedral, so homogeneity and continuity extend the identity to all its real points.
\end{proof}

\subsection{Faces of submodule Newton polytopes}\label{sec:perpendicular-faces}

Write $A_{\rm L}=\mathcal J_{\rm L}$ and $A_{\rm R}=\mathcal J_2$. For $s\in\{{\rm L},{\rm R}\}$, let $\iota_s$ be the inclusion of $A_s$-modules into $\mathcal J$-modules. The induced maps on dimension vectors are $j_{\rm L}(d)=(d,dD^{\mathsf T})$ and $j_{\rm R}(d)=(0,d)$ by Proposition~\ref{geom:projections}. We write $\operatorname{Gr}^A_d(M)$ for the quiver Grassmannian scheme of submodules of an $A$-module $M$ of dimension vector $d$.

The right face has an elementary description. Maximizing a positive combination of the left coordinates forces a submodule to contain every left vertex space of $M$. The least such submodule is $M e_{V_1}\mathcal J$ and the greatest is $M$, so their quotient is $\pi_{\rm R}M$. For the left face, the path evaluations in~\eqref{geom:eval} replace this coordinate condition.

\begin{proposition}\label{prop:perpendicular-faces}
For a finite-dimensional $\mathcal J$-module $M$ and $s\in\{{\rm L},{\rm R}\}$, let $\Lambda_s$ be the face of $\mathcal N(M)$ where the linear functional $\epsilon_s$ attains its maximum, with
\[ \epsilon_{\rm L}=(\lambda D,-\lambda),\qquad \epsilon_{\rm R}=(\rho,0),\qquad \lambda\in\mathbb R_{>0}^{V_2},\quad \rho\in\mathbb R_{>0}^{V_1}. \]
The faces are independent of the positive vectors $\lambda$ and $\rho$. The submodules with dimension vector in $\Lambda_s$ have a least element $U_s^-$ and a greatest element $U_s^+$ under inclusion. For an $A_s$-module $M_s$ we have $U_s^+/U_s^-\simeq\iota_s M_s$ and $\Lambda_s=\dim U_s^-+j_s(\mathcal N(M_s))$. For every dimension vector $d$, taking the quotient by $U_s^-$ induces an isomorphism of schemes
\[ \operatorname{Gr}^{\mathcal J}_{\dim U_s^-+j_s(d)}(M)\ \simeq\ \operatorname{Gr}^{A_s}_d(M_s). \]
If $M=\iota_s N$, then $U_s^-=0$, $U_s^+=M$, and $M_s=N$.
\end{proposition}

\begin{proof}
Take $h=H$ for $s={\rm L}$ and $h=P_{\rm L}$ for $s={\rm R}$. Let $T$ be the sum of the images of all maps $\operatorname{coker}h\to M$. For each indecomposable summand $g$ of $h$, the Euler identity gives $\delta(g)\cdot\dim U\leq\operatorname{hom}(g,M)$ for every submodule $U\subseteq M$. The submodule $T$ attains all these bounds. Every map from $\operatorname{coker}h$ to $M$ factors through $T$, and $\mathsf E(h,T)=0$ by rigidity and right exactness since $T$ is a quotient of a finite sum of copies of $\operatorname{coker}h$. Both $\epsilon_s$ and $\delta(h)$ are positive combinations of the $\delta(g)$, so they have the same maximizing submodules, independently of $\lambda$ and $\rho$. Every maximizing submodule $U$ satisfies $\mathsf E(h,U)=0$.

We recall the argument for the extremal submodules of~\cite[Corollary~3.13 in arXiv v3]{FeiCombinatorics}. Let $K$ be the intersection of the kernels of all maps from $M$ to the ordinary module of $\tau h$. Equality in the Euler bound implies that every map $\operatorname{coker}h\to M$ factors through $U$. Also $\operatorname{Hom}(U,\tau h)=0$ by Auslander--Reiten duality. Thus $T\subseteq U\subseteq K$. Since $M/K$ embeds in a finite sum of copies of $\tau h$, rigidity gives $\operatorname{Hom}(\operatorname{coker}h,M/K)=0$. Applying the Hom complex of $h$ to $0\to K\to M\to M/K\to0$ shows that $\mathsf E(h,K)\to\mathsf E(h,M)$ is injective. By duality it is also zero, since every map $M\to\tau h$ vanishes on $K$. Hence $K$ attains the bound as well, so $U_s^-=T$ and $U_s^+=K$.

For any maximizing $U$, right exactness gives $\mathsf E(h,U/T)=0$. Also $\delta(h)\cdot\dim(U/T)=0$ since $U$ and $T$ both maximize. The Euler identity now gives $\operatorname{Hom}(\operatorname{coker}h,U/T)=0$, so $U/T\in h^\perp$. In particular, $K/T\simeq\iota_s M_s$ for an $A_s$-module $M_s$. Conversely, the inverse image in $K$ of a submodule of $M_s$ has the same $\delta(h)$-value as $T$ because its quotient by $T$ lies in $h^\perp$. The formula for $\Lambda_s$ follows by taking dimension vectors and convex hulls. If $M\in h^\perp$, then $T=0$ and $K=M$ by the two Hom vanishings, using Auslander--Reiten duality for the second.

To prove the scheme isomorphism, take a family of submodules $\mathcal U\subseteq M_B$ of dimension vector $\dim T+j_s(d)$ over a $k$-scheme $B$. The subscript $B$ denotes extension to $\mathcal O_B$. The functional $\epsilon_s$ vanishes on the image of $j_s$, so each geometric fiber $U$ maximizes $\epsilon_s$. Hence $\operatorname{Hom}(U,\tau h)=0$ by Auslander--Reiten duality. Applying the Hom complex of $h$ to $0\to U\to M\to M/U\to0$ also gives $\operatorname{Hom}(\operatorname{coker}h,M/U)=0$, since every map $\operatorname{coker}h\to M$ factors through $U$ and $\mathsf E(h,U)=0$. The corresponding relative Hom sheaves are the kernels of the maps between vector bundles expressing commutation with the arrows. Each map is injective on geometric fibers and hence locally split injective. The same vanishings thus hold over $B$, so the maps from $(\operatorname{coker}h)_B$ to $M_B$ have image in $\mathcal U$, and the maps from $M_B$ to $(\tau h)_B$ vanish on $\mathcal U$. This gives $T_B\subseteq\mathcal U\subseteq K_B$ as subbundles.

For the left face, the evaluations~\eqref{geom:eval} on $\mathcal U/T_B$ are injective on fibers because they are restrictions of the evaluations on $K_B/T_B$. Their source and target have equal ranks, so they are isomorphisms. Theorem~\ref{advance:left-presentation} then gives the induced $A_{\rm L}$-action on the spaces at $V_1$, which form a submodule family of $M_{{\rm L},B}$. For the right face, $\mathcal U/T_B$ vanishes on $V_1$, and restriction to the right factor gives an $A_{\rm R}$-submodule family of $M_{{\rm R},B}$. Conversely, the inclusions $\iota_s$ recover the quotient families. Their inverse images in $K_B$ recover $\mathcal U$. These constructions commute with base change.
\end{proof}

The corresponding identity for ordinary $F$-polynomials is Fei's face formula~\cite[Theorem~6.8 and Remark~6.12 in arXiv v3]{FeiCombinatorics} (see also~\cite[Corollary~8.11 and Remark~8.13]{FeiProj}). The terms of $F_M^{\rm sub}$ with exponents in $\Lambda_s$ are obtained from $F_{M_s}^{\rm sub}$ by the substitution $\mathbf y^d\mapsto\mathbf y^{j_s(d)}$ and multiplication by $\mathbf y^{\dim U_s^-}$. The scheme isomorphism gives the same identity with the classes of the Grassmannians in the Grothendieck ring of $k$-varieties as coefficients.

\section{Jacobi-finite QP realizations of glued seeds}\label{sec:qp-realizations}
We first compare the exchange rows and changes of coordinates for given QPs. We then start from seeds and construct potentials on their quivers. This second step requires exact partners at every frozen vertex of each factor.

\subsection{Comparison with seed coordinates}

We use the full skew-symmetric matrix $B$ of signed arrow counts, with $B(u,w)$ equal to the number of arrows $u\to w$ minus the number of arrows $w\to u$. For a representation $M$ of the corresponding algebra, write its dimension vector as a row. The projective and injective weights satisfy $\check\delta(M)=\delta(M)+(\dim M)B$~\cite[(1.6)]{FeiI}. Let $B^a$ be the full matrix for factor $a$. Set $\check\epsilon_{a,i}=\check\delta(E_{a,i_a})$ and write $\mathbf v_i$ for the dimension vector of the ordinary module of $V_{1,i_1}$, extended by zero at the frozen vertices.

\begin{lemma}\label{geom:rows}
In the reference chart, $\Phi_{\mathrm{pres}}$ sends the exchange row at each original mutable vertex to the corresponding factor row, extended by zero on the other factor. For the selected left vertex $s_i$, we have
\[ \Phi_{\mathrm{pres}}\bigl(B^{\mathrm{pres}}(s_i,-)\bigr)=\bigl(\check\epsilon_{1,i}-\mathbf v_iB^1,\,-\check\epsilon_{2,i}\bigr), \]
where $B^{\mathrm{pres}}$ is the full skew-symmetric matrix of the glued quiver.
\end{lemma}

\begin{proof}
The original left mutable rows vanish on $V_2$ and are fixed by the shear. For an original right mutable vertex $w$, the entries added to its factor row are $-\delta(D_i)(w)$ at the $s_i$. The projective--injective identity gives $B^2(w,-)(\dim D_i)^{\mathsf T}=\delta(D_i)(w)$, since $\check\delta(D_i)$ vanishes on the right mutable vertices. The shear therefore cancels the added entries.

For the row at $s_i$, write $a_{ij}=\dim\mathsf E(V_{1,i_1},V_{1,j_1})$ and $b_{ij}=\dim\mathsf E(D_i,D_j)$. On the original left mutable vertices and on $V_2$ the row restricts to $\delta(V_{1,i_1})$ and $\delta(D_i)=-\check\epsilon_{2,i}$, respectively. Matching first in opposite directions and then adding one reverse arrow for each pair in the same direction gives the entry $a_{ij}-b_{ji}$ at $s_j$. At an unselected left frozen vertex $q$, the entry is $-\dim\mathsf E(V_{1,q},V_{1,i_1})$.

Lemma~\ref{geom:translations} and the Euler identity give $\delta(D_i)\cdot\dim D_j=\delta_{ij}-b_{ij}$. The shear therefore changes the entry at $s_j$ to $a_{ij}-b_{ji}+\delta_{ij}-b_{ij}$. Equality of the selected Cartan entries gives $a_{ij}+a_{ji}=b_{ij}+b_{ji}$, so the new entry is $\delta_{ij}-a_{ji}$. The boundary-weight formula identifies it with the entry at $j_1$ of $\check\epsilon_{1,i}-\mathbf v_iB^1$~\cite[Lemma~4.20]{FeiI}. At $q\in R$, that formula and the Euler identity give the entry $-\mathsf e(V_{1,q},V_{1,i_1})$. On the original left mutable vertices, the projective--injective identity gives $\delta(V_{1,i_1})$. This proves the row formula.
\end{proof}

For the comparison with seeds, work over $\mathbb C$ and assume the QP hypotheses of Section~\ref{geom:construction}. The factor seeds have polynomial frozen variables, a reddening sequence on the mutable vertices, and a reachable source chart at every frozen vertex. We use the same injections $J\to F_a$ for seeds and QPs, with matching selected Cartan matrices. A \emph{paired chart} is reached from the reference chart by mutations in $U_1\sqcup U_2$.

At a frozen vertex $i$ of a factor, a sink chart has $B(i,u)\le0$ for every mutable $u$, and a source chart has $B(i,u)\ge0$. Write $g(M)$ for the extended $g$-vector of a cluster monomial. The boundary monomial at a sink $i$ and the source monomial at a source $q$ are, in their respective charts,
\[
 M_i=\prod_{u\ {\rm mutable}} x_u^{-B(i,u)},\qquad
 M_q^\star=\prod_{u\ {\rm mutable}} x_u^{B(q,u)}.
\]
A frozen vertex $q$ is an \emph{exact source partner} of $i$ if both charts are reachable and $g(M_q^\star)=\mathbf e_i+\mathbf e_q-g(M_i)$ in an $i$-sink chart~\cite[\S1]{TensorFiltered}. Superscripts on the monomials indicate the factor.

Assume that every selected vertex has an exact source partner, and write $\sigma_a$ for the partner map in factor $a$. We also assume reachability of every factor dual boundary representation and every selected factor boundary representation. Thus we may use admissible mutation sequences to the indicated sources and sinks. The proof of~\cite[Proposition~4.6]{FeiTheta} identifies the seed partners with the $\tau$-exact partners under these hypotheses. Rigidity ensures that in an optimized sink chart no arrow enters the sink from another frozen vertex, and dually at a source~\cite[Lemma~4.19]{FeiI}.

Write $\Sigma_{12}^J$ for the glued seed and $\Phi_J$ for its shear~\cite[\S2]{TensorFiltered}. If $y$ is the right exponent vector, the shear adds $H_i(y)$ at $s_i$ for each $i\in J$ and leaves the other coordinates fixed. The covector $H_i$ takes on the coordinate vector $\mathbf e_w$ the greatest Laurent exponent of the variable at $\sigma_2(i_2)$ in the expression of $x_w$ in a source chart at that partner. We use the row convention for the exchange matrices in both constructions.

\begin{lemma}\label{lem:presentation-comparison}
In the reference chart, $H_i(\mathbf e_w)=\dim D_i(w)$ for every $i\in J$ and $w\in V_2$. The quiver of the $\tau$-amalgamation along $J$ and the glued seed $\Sigma_{12}^J$ have the same mutable exchange rows. Their shears satisfy $\Phi_J(-\delta)=-\Phi_{\mathrm{pres}}(\delta)$ for every integral presentation weight $\delta$. These assertions also hold after any common admissible sequence of mutations at original mutable vertices.
\end{lemma}

\begin{proof}
In a source chart at $\sigma_2(i_2)$, both $(H_i(\mathbf e_w))_{w\in V_2}$ and the dimension vector of the transported dual boundary representation are the coordinate vector at $\sigma_2(i_2)$. For Laurent polynomials with positive coefficients, the greatest exponent of a given variable is additive on products and takes the maximum on sums. The exchange relation therefore changes these exponents by tropical $\mathcal A$-mutation. The dimension vector of the transported dual boundary representation obeys the same rule by the opposite-quiver version of~\cite[Lemma~7.9]{FeiI}. Transporting back to the reference chart identifies the covectors $H_i$ with the columns of $D$. Negating the weights then identifies the two shears.

To compare exchange rows, work in one factor, omit its superscript, and use $i$ for the frozen vertex $i_a$. Let $h_i$ be the \emph{codegree} of $M_i$, its degree for the opposite exchange matrix. The boundary-weight formulas in the proof of~\cite[Proposition~4.6]{FeiTheta} give $h_i-\mathbf e_i=-\check\epsilon_i=\mathbf e_{\sigma(i)}-g(M_{\sigma(i)}^\star)$. Let $f(M_i)$ be the componentwise greatest exponent of its principal $F$-polynomial. The degree and codegree satisfy $g(M_i)-h_i=f(M_i)B$, and the exponent $f(M_i)$ is the same in the original and opposite patterns~\cite[Proposition~1.6]{FeiTheta}.

With our row convention, the mutable quiver is that of the opposite pattern in~\cite[(1.4)]{DWZRep}. In an $i$-sink chart the extracted decorated representation $V_i$ and the decorated representation of $M_i$ in that pattern are both sums of negative simples, with multiplicities given by the exponents of $M_i$. Mutating back identifies them in the reference chart. The formula for $F$-polynomials in~\cite[Theorem~5.1]{DWZRep} then gives $f(M_i)=\dim V_i$. Indeed, the whole ordinary module contributes its dimension vector with coefficient one, and all other submodule dimension vectors are componentwise smaller. The negative simples contribute the polynomial one. Thus
\[ \mathbf e_i-g(M_i)=\check\epsilon_i-(\dim V_i)B,\qquad \mathbf e_{\sigma(i)}-g(M_{\sigma(i)}^\star)=-\check\epsilon_i . \]
For clarity, let $N_i=M_{\sigma_2(i_2)}^{2,\star}$. The seed row at $s_i$ has right part $\mathbf e_{\sigma_2(i_2)}-g(N_i)$~\cite[(2.1)]{TensorFiltered}. At $s_j$ the shear changes its entry to
\[ -g(M_{i_1}^1)_{j_1}+H_j(g(N_i))+H_j(\mathbf e_{\sigma_2(i_2)}-g(N_i))
   =\delta_{ij}-g(M_{i_1}^1)_{j_1}. \]
Indeed, the partners are distinct and $H_j$ on a frozen variable reads its exponent at $\sigma_2(j_2)$. The entries at the other left vertices are unchanged. They equal the corresponding entries of $-g(M_{i_1}^1)$ by the attachment formula and the equality $B^1(i_1,U_1)=-g(M_{i_1}^1)|_{U_1}$~\cite[Lemma~2.1]{TensorFiltered}. Thus the sheared row has left part $\mathbf e_{i_1}-g(M_{i_1}^1)$. By the two weight identities and Lemma~\ref{geom:rows}, both parts agree with the sheared QP row. The original mutable rows in either construction give the factor rows extended by zero. Since the common shear is invertible, the mutable exchange rows agree. Mutation preserves their equality, and the calculation of $H_i$ applies in every paired chart reached by a common admissible sequence.
\end{proof}

We also obtain the comparison on regular points. For each factor frozen vertex $v$, choose a sequence $\nu_v$ taking $E_v^*$ to $S_v$, and write $\delta^{(v)}=\nu_v(\delta)$. Mutation preserves generality and the Hom dimensions into dual boundary representations~\cite[Theorem~2.2(4) and Lemma~5.3]{FeiI}. Thus
\[ \operatorname{hom}(\delta,E_v^*)=\operatorname{hom}(\delta^{(v)},S_v)=[\delta^{(v)}(v)]_+. \]
By~\cite[Theorem~4.16]{FeiI}, $\mu$-support is equivalent to the inequalities $\delta^{(v)}(v)\le0$ for all $v$. Negation converts weight mutation into degree mutation. These are therefore the source inequalities on $-\delta$, which characterize regular tropical points because reddening makes the principal theta series finite~\cite[\S1]{FeiTheta}.

For the gluing, Theorem~\ref{geom:rsk} and~\cite[Theorem~2.3]{TensorFiltered} identify the two sets in question with pairs of factor weights and pairs of regular factor points, respectively. The glued seed also admits a reddening sequence~\cite[Theorem~6.2]{TensorFiltered}. Since the two shears agree under negation by Lemma~\ref{lem:presentation-comparison}, $\delta\mapsto-\delta$ gives the required bijection on the gluing.

\subsection{Potentials for the factor and glued quivers}

\begin{lemma}\label{lem:qp-factor-realization}
Let $\Sigma$ be a skew-symmetric seed with polynomial frozen variables, a mutable reddening sequence and an exact source partner at every frozen vertex as in~\cite[\S1]{TensorFiltered}. Take its quiver without arrows between frozen vertices. It admits a polynomial potential with finite-dimensional full Jacobian algebra for which every boundary and dual boundary representation is reachable. The Cartan matrix computed from the extracted presentations agrees with the boundary Cartan matrix of $\Sigma$.
\end{lemma}

\begin{proof}
We first work over $\mathbb C$. Let $Q$ be the quiver in the statement, $F$ its frozen set, and $C$ the boundary Cartan matrix of $\Sigma$. Take $W=\sum_c t_c c$, with one coefficient for each cyclic path up to rotation. Choose the $t_c$ algebraically independent over a countable field of definition for the mutation admissibility conditions on $Q$ and its full subquivers. Then $W$ and its restrictions are nondegenerate~\cite[Corollary~7.4]{DWZPotentials}.

Write $\mathcal J$ for the completed Jacobian algebra, $e=\sum_{v\in F}e_v$, and $\mathcal J_\mu=\mathcal J/\overline{\mathcal J e\mathcal J}$ for its mutable quotient. The reddening sequence implies that $\mathcal J_\mu$ is finite dimensional by the theorem of Br\"ustle, Dupont, and P\'erotin~\cite[Corollary~5.2]{KellerGreen}. We prove finite dimensionality of the boundary corner by determining its primitive paths and treating the components with a directed cycle.

\emph{The boundary algebra.} Let $\mathfrak r$ be the closed ideal of positive-length paths in the \emph{boundary algebra} $e\mathcal J e$~\cite[\S4.3]{FeiI}. Write $V_k$ for the mutable decorated representation corresponding to the presentation extracted at $k\in F$. Proposition~\ref{geom:primitive} identifies $e_i(\mathfrak r/\overline{\mathfrak r^2})e_j$ with $\mathsf E(V_j,V_i)$.

To determine $V_k$, restrict to the mutable vertices and $k$ and mutate to a sink chart at $k$. No cycle visits $k$ there, and a positive-length path ending at $k$ is a mutable path followed by one arrow. The Jacobian algebra on these vertices in the sink chart is finite dimensional, since its mutable quotient has a reddening sequence. Finite dimensionality is invariant under the mutations in this sequence~\cite[Corollary~6.6]{DWZPotentials}. The projective at $k$ in the sink chart is simple. Mutating it back and extending it by zero at the other frozen vertices gives the boundary representation at $k$~\cite[Lemma~4.5]{FeiI}. Extraction commutes with these mutations. In the sink chart the extracted presentation is rigid, and so is its mutation back to the reference chart. Mutating to a source chart likewise gives reachability of the dual boundary representation~\cite[Lemma~1.18 and Definition~4.7]{FeiI}.

In the sink chart the extracted decorated representation has zero ordinary module and negative multiplicities given by the exponents of $M_k$. Its mutable weight is therefore the negative of the mutable degree of $M_k$, and the equality persists under mutation.

Rigidity rules out primitive return paths. For $i\ne j$, compute the symmetrized $\mathsf E$-pairing in an $i$-sink chart, using its invariance under simultaneous mutation~\cite[Lemma~1.6(2)]{FeiI}. Write $m_i$ for the exponent vector of $M_i$ on the mutable vertices. Since $V_i$ consists of negative simples with multiplicities $m_i$, we have $\mathsf e(V_j,V_i)=0$ and $\mathsf e(V_i,V_j)=m_i\cdot\dim V_j$, where $\dim V_j$ is the dimension vector of its ordinary part. The $F$-polynomial calculation in the proof of Lemma~\ref{lem:presentation-comparison} identifies $\dim V_j$ with the componentwise greatest exponent of the principal $F$-polynomial of $M_j$. As $m_i$ is nonnegative, the sink degree formula gives $m_i\cdot\dim V_j=\deg_{x_i}M_j=-c_{ij}$~\cite[Proposition~2.2 and \S2.3]{FeiTheta}. The underlying multigraph of the quiver of primitive paths is therefore the diagram of $C$.

Successive reduction modulo powers of $\mathfrak r$ shows that the frozen idempotents and primitive path representatives topologically generate $e\mathcal J e$. The topology comparison in the proof of Lemma~\ref{geom:cap} applies because $\mathcal J_\mu$ is finite dimensional. Thus $e\mathcal J e$ is a quotient of the completed path algebra of the quiver of primitive paths. Every connected component of its underlying graph has finite or affine Cartan type~\cite[Corollary~6.11]{FeiTheta}.

\emph{The directed cycle case.} An acyclic component has finite-dimensional path algebra. A connected symmetric Dynkin or affine diagram with a directed cycle is a cycle, including the double edge of type $A_1^{(1)}$, and the component is entirely oriented around that cycle. Every nonzero closed ideal in the completed path algebra of such a component has finite codimension. To see this, multiply a nonzero series in the ideal on the left and right by vertex idempotents to obtain a nonzero series with fixed source and target. This series is its shortest path times an invertible series in the cycle at the terminal vertex. The ideal contains that shortest path and hence every sufficiently long path.

Suppose a component of the boundary algebra is the entire completed path algebra of a directed cycle. For a vertex $j$ on the cycle, write $p=e_j$ and let $z$ be the oriented cycle at $j$ in $p\mathcal Jp=\mathbb C[[z]]$. The proof of Lemma~\ref{geom:cap} makes $e\mathcal J$ finitely generated as a left $e\mathcal J e$-module. The module $p\mathcal J e$ is free over $\mathbb C[[z]]$, with basis the shortest paths from $j$ to the vertices of the cycle. Consequently $p\mathcal J$ is finitely generated as a left $\mathbb C[[z]]$-module.

Let $X$ be $p\mathcal J$ modulo its $\mathbb C[[z]]$-torsion. It is finite free over $\mathbb C[[z]]$, and $Xp$ is the rank-one summand $\mathbb C[[z]]$. The arrow ideal lies in the Jacobson radical of $\mathcal J$, so its image in the finite-dimensional algebra acting on $X/zX$ is nilpotent. Extend the $t_c$ to a transcendence basis of $\mathbb C$ over the chosen countable field. Apply~\eqref{eq:critical-trace} with $s=z$ and $\partial=\partial/\partial t_c$. Each cyclic path of $Q$ then has trace zero on $X$. By linearity and continuity the same holds for $z$, represented by a series of paths from $j$ to itself. But it acts by $z$ on $Xp$ and by zero on the other vertex spaces, a contradiction.

Every component oriented around a cycle therefore has a nonzero relation and is finite dimensional. The acyclic components are already finite dimensional, so $e\mathcal J e$ is finite dimensional. The corner criterion in Lemma~\ref{geom:cap} proves Jacobi-finiteness of $W$.

\emph{Specialization.} For every frozen vertex, fix a sequence to a sink chart and a sequence to a source chart. The truncation test~\eqref{eq:jacobian-truncation} gives a nonzero polynomial minor in finitely many potential coefficients whose nonvanishing guarantees Jacobi-finiteness. Finitely many further nonvanishing conditions guarantee admissibility of the fixed sequences on $Q$ and on the relevant restrictions~\cite[Proposition~7.3]{DWZPotentials}.

The quiver, the truncated Jacobian relations, and the mutation formulas are defined over $\mathbb Q$, so we can take these polynomials over $\mathbb Q$. Choose the finitely many coefficients in $\overline{\mathbb Q}\subset k$ where their product is nonzero, and set the remaining coefficients to zero. The chosen sequences give reachability, and the preceding calculation gives the prescribed Cartan matrix.
\end{proof}

\begin{theorem}\label{thm:qp-realization}
Let $\Sigma_1,\Sigma_2$ be skew-symmetric seeds with polynomial frozen variables, a mutable reddening sequence in each factor, and an exact source partner at every frozen vertex~\cite[\S2]{TensorFiltered}. Suppose their Cartan matrices agree on the selected colors $J$. There are polynomial potentials on the two factor quivers and their $\tau$-amalgamation giving Jacobi-finite QPs. The amalgamation has the same mutable exchange rows as $\Sigma_{12}^J$, including the frozen columns. Deleting the remaining frozen vertices gives a Jacobi-finite QP realizing the principal part of the glued exchange matrix.

Over an uncountable algebraically closed field of characteristic zero, we can choose polynomial nondegenerate potentials on both factor quivers and on the glued quiver.
\end{theorem}

\begin{proof}
Choose the polynomial factor potentials over $\overline{\mathbb Q}$ as in Lemma~\ref{lem:qp-factor-realization}. Extend scalars to $k$ and to $\mathbb C$. Since a finite-dimensional Jacobian algebra is given by the cyclic derivatives in a sufficiently large truncation of the completed path algebra, its formation commutes with these scalar extensions. The boundary representations and their mutations along the chosen admissible sequences commute with extension as well.

Over $\mathbb C$, the proof of~\cite[Proposition~4.6]{FeiTheta} identifies the exact seed partners with $\tau$-exact boundary pairs, using rigidity and the admissible optimizing sequences as above. Auslander--Reiten translation commutes with scalar extension, and the set of isomorphisms between two fixed representations is open in their Hom space. If it has a complex point, it therefore has an $\overline{\mathbb Q}$-point. This proves $\tau$-exactness over $\overline{\mathbb Q}$. The Cartan matrix of the selected extracted presentations is $C_J$ over both fields. It is positive semidefinite, so its components have finite or affine type.

Apply Theorem~\ref{geom:jacobi} over $\overline{\mathbb Q}$ to obtain a Jacobi-finite potential on the glued quiver. After extension to $\mathbb C$, Lemma~\ref{lem:presentation-comparison} identifies the mutable exchange rows with those of $\Sigma_{12}^J$. The arrow counts are the same after extension to $k$. Deleting the frozen vertices takes a quotient of the Jacobian algebra and leaves the principal exchange matrix. The proof of the nondegeneracy assertion appears at the end of Section~\ref{new:coefficient-closure-section}, where we control the coefficient variations under mutation.
\end{proof}

\section{The tensor product crystal and iterated \texorpdfstring{$\tau$}{tau}-amalgamation}\label{sec:iterated-amalgamation}
The binary tensor product rule requires $\tau$-exact partners only in the right factor. In an iterated product any interval of factors after the first can occur on the right. We determine the partners of a binary product and use them to compare all parenthesizations. The quiver and the map on weights are independent of parentheses. We then prove closure under iteration for rigid potentials in Dynkin type and for a family of potentials with independent coefficients in affine type.

\subsection{Boundary weights and the one-sided tensor product}\label{sec:iteration-boundary-mutation}

We use the notation of Section~\ref{geom:construction}. Write $H_q$ for the dual boundary representation at a remaining left frozen vertex $q\in R$.

\begin{lemma}\label{assoc:boundary-weights}
Under the hypotheses of Proposition~\ref{geom:inventory}, the following weight identities hold in the coordinates on $V_1\sqcup V_2$.
\begin{align*}
 \delta(T_i)&=(0,\delta(E_{2,i_2})),&
 \check\delta(T_i)&=(\check\delta(E_{1,i_1}),0),\\
 \delta(\widehat D_i)&=(\delta(E_{1,i_1}^*),0),&
 \delta(H_q)&=(\delta(E_{1,q}^*),0).
\end{align*}
\end{lemma}

\begin{proof}
We compare the local maps $\alpha_w,\beta_w,\gamma_w$ of Proposition~\ref{geom:inventory} with those in the factors. At a vertex where the module vanishes, $\dim\operatorname{coker}\gamma_w$ and $\dim\ker\gamma_w$ count the first projective and injective relations, respectively.

At $s_j$ for $j\ne i$, the cancellation in that proof gives a surjection $\gamma_{s_j}$ with the original left kernel for $T_i$, and an injection with the original left cokernel for $\widehat D_i$. At $s_i$ we combine the left restriction with the right one-vertex extension along their common one-dimensional space. On $T_i$ the right injective $H_i^R$ has zero outgoing map and injective $\gamma_{s_i}$. Thus the socle and first injective relations at $s_i$ are those of the left restriction. Dually, $G_i$ has zero incoming map and surjective $\gamma_{s_i}$, so the projective data of $\widehat D_i$ at $s_i$ come from the left. The projective data of $T_i$ at $s_i$ vanish by Proposition~\ref{geom:inventory}.

At the original left mutable vertices the local maps are unchanged. On $V_2$ they are those of $H_i^R$ or $G_i$. The calculation in Proposition~\ref{geom:inventory} gives $\delta(H_i^R)|_{V_2}=\delta(E_{2,i_2})$, while $\check\delta(H_i^R)$ and $\delta(G_i)$ are supported at $s_i$.

Finally consider the arrows $\alpha_\pi:q\to s_i$ with $q\in R$. On $T_i$, cutting $\alpha_\pi\pi$ at $q$ sends the new outgoing basis vectors to the classes of the primitive paths $\pi$. They form a basis of the old cokernel, so the new map is surjective with unchanged kernel. On $\widehat D_i$ the same columns vanish, since the first arrow of $\pi$ kills the left socle at $s_i$. On $H_q$ the new incoming summands at $s_i$ pair by evaluation with the old kernel, dual to the primitive paths $s_i\to q$. This leaves the cokernel unchanged. All other projective data of $H_q$ are those of the left restriction.
\end{proof}

Write $\wt=(\wt_i)_{i\in J}$ for a grading of the presentation-weight lattice. It is \emph{compatible} if it vanishes on the mutable exchange rows and \emph{adapted} to $J$ if $\wt_i(\check\delta(E_j))=c_{ij}$ for $i,j\in J$, where $E_j$ is the boundary representation of color $j$~\cite[Definitions~4.22--4.23]{FeiI}. For a $\tau$-exact pair $(E_i,D_i)$, the \emph{canonical grading in coroot coordinates} is $\wt_i(\delta)=\delta(\dim E_i-\dim D_i)$~\cite[(4.5) and Corollary~4.31]{FeiI}.

\begin{proposition}\label{assoc:partner-grading}
Assume that each selected left boundary representation has a $\tau$-exact partner $\sigma_1(i_1)$. The $\tau$-exact partner of $T_i$ is the frozen vertex
\[
 \sigma_{12}(i)=
 \begin{cases}
 \sigma_1(i_1),&\sigma_1(i_1)\in R,\\
 \sigma_2(j_2),&\sigma_1(i_1)=j_1\in J_1.
 \end{cases}
\]
The canonical coroot grading of the $\tau$-amalgamation is the sum of the canonical gradings on the two factors pulled back along $\Phi_{\mathrm{pres}}$.
\end{proposition}

\begin{proof}
By Lemma~\ref{assoc:boundary-weights} and $\tau$-exactness in the left factor, the projective weight of $\tau^{-1}T_i$ is $-\check\delta(T_i)=(\delta(E^*_{1,\sigma_1(i_1)}),0)$. This is the weight of $H_{\sigma_1(i_1)}$ in the first case and of $\widehat D_j$ in the second.

The boundary and dual boundary representations are rigid. Indeed, on the restriction to the mutable vertices and their own frozen vertex they are projective or injective, and extension by zero preserves the self-$\mathsf E$ pairing~\cite[Lemma~4.3]{FeiI}. Translation preserves rigidity as well. Hence the two presentations of the same weight belong to the unique open orbit in the presentation space~\cite[\S2]{GeomDF}. This proves the partner formula. The two cases take values in disjoint frozen sets, and each factor partner map is injective.

The difference $\dim E_{1,i_1}-\dim E^*_{1,\sigma_1(i_1)}$ has entry $\delta_{ij}-\mathbf1_{\{\sigma_1(i_1)=j_1\}}$ at $s_j$. Pulling back the left grading along $\Phi_{\mathrm{pres}}$ therefore adds the pairing of the right weight with $\dim D_i$ in the first case and with $\dim D_i-\dim D_j$ in the second. The right grading pairs with $\dim E_{2,i_2}-\dim D_i$. The sum equals the canonical grading of the $\tau$-amalgamation by the two short exact sequences in Proposition~\ref{geom:inventory}.
\end{proof}

A sequence witnessing reachability uses only mutable vertices. We call a QP mutation at a frozen vertex an \emph{auxiliary mutation}. When admissible, it takes the simple there to the corresponding negative simple~\cite[Definition~4.7]{FeiI}.

\begin{proposition}\label{assoc:boundary-mutation}
Along a sequence of mutations at original mutable vertices admissible in the factors and in the $\tau$-amalgamation, the boundary identifications of Proposition~\ref{geom:inventory} and the weights of Lemma~\ref{assoc:boundary-weights} persist in the new charts.

Suppose all factor dual boundary representations are reachable. Then all dual boundary representations of the $\tau$-amalgamation are reachable if the sequences to simples lift admissibly and the subsequent mutation at $s_i$ is admissible for each selected pair. Under the same admissibility conditions, $T_i$ is reachable whenever both factor boundary representations of color $i$ are reachable.
\end{proposition}

\begin{proof}
Delete the original left frozen vertices other than $s_i$. Every matching term and every affine correction meets a deleted vertex. The restriction is the union, along $s_i$, of the left restriction to $U_1\cup\{s_i\}$ and the right one-vertex extension by $D_i$.

Mutation commutes with this restriction and with the one-vertex extension~\cite[Lemmas~1.18 and~2.3]{FeiI}. Since $T_i$ and $\widehat D_i$ vanish at the deleted vertices, their representation mutations can be computed on the restriction~\cite[\S10]{DWZPotentials}. The boundary mutation rule identifies the resulting representations in the full quiver~\cite[Lemma~4.5]{FeiI}. For the other dual boundary representations, mutation in the corresponding factor commutes with extension by zero.

The projective weight of $T_i$ is $(0,\delta(E_{2,i_2}))$, zero at every original mutable vertex~\cite[Proposition~4.8(2)]{FeiI}. By rigidity, neither term of the minimal projective presentation has a summand at such a vertex. For the injective weight $(\check\delta(E_{1,i_1}),0)$, mutation on the left follows the left factor rule because the exchange row vanishes on $V_2$. On the right neither term of the injective presentation has a summand at the mutated vertex. The same argument applies to the projective weights of $\widehat D_i$ and $H_q$. The weight mutation formulas~\cite[Lemma~1.5]{FeiI} thus preserve all four identities.

When both factor boundaries of color $i$ are simple, $T_i$ is an extension of $S_{i_2}$ by $S_{s_i}$. There is exactly one arrow $i_2\to s_i$, acting nontrivially. Indeed, $T_i$ is projective at $i_2$ after deletion of the other frozen vertices, and its space at $s_i$ is one-dimensional. Dually, when $E_{1,i_1}^*$ and $D_i$ are simple, $\widehat D_i$ has a single nonzero arrow map along $s_i\to\sigma_2(i_2)$. In either case mutation at $s_i$ removes the space there and gives the simple at the other vertex. An admissible auxiliary mutation there gives the negative simple.
\end{proof}

The shear $\Phi_{\mathrm{pres}}$ commutes with these changes of chart. For mutation at an original left mutable vertex, the exchange row vanishes on $V_2$ and the $D_i$ are unchanged. For mutation at a right mutable vertex $k$, write $\delta_2'$ and $D_i'$ for the mutated weight and representation. Since $B^{\mathrm{pres}}(k,s_i)=-\delta(D_i)(k)$, the presentation weight at $s_i$ changes by
\[ t_i=[\delta_2(k)]_+[-\delta(D_i)(k)]_+-[-\delta_2(k)]_+[\delta(D_i)(k)]_+ . \]
Neither term of the minimal injective presentation of $D_i$ has a summand at $k$. In the minimal projective presentation the target and source multiplicities at $k$ are the positive and negative parts of $\delta(D_i)(k)$. The mutation formulas preserve $\operatorname{hom}(\delta_2,D_i)$ and change $\mathsf e(\delta_2,D_i)$ by $t_i$~\cite[Lemmas~1.5 and~1.6]{FeiI}. The two Euler identities then give $\delta_2'(\dim D_i')-\delta_2(\dim D_i)=-t_i$, which cancels the change at $s_i$ in the first component of the shear.

For a boundary representation $E_i$ and a $\mu$-supported weight $\delta$, set $\rho_i(\delta)=\mathsf e(\delta,E_i)$ and $\lambda_i(\delta)=\rho_i(\delta)+\wt_i(\delta)$~\cite[\S5]{FeiI}. In an \emph{upper seminormal} crystal, $\rho_i(\delta)$ counts successive applications of the raising operator $r_i$. In a \emph{lower seminormal} crystal, $\lambda_i(\delta)$ counts successive applications of the lowering operator. A crystal with both properties is \emph{seminormal}. A \emph{strict crystal isomorphism} preserves weights and both string parameters and commutes with raising and lowering, including where an operator is undefined.

\begin{theorem}\label{assoc:presentation-crystal}
Give the right factor the canonical grading of its selected $\tau$-exact pairs and the left factor a compatible adapted grading, possibly with rational coroot coordinates~\cite[\S5.2]{FeiI}. On the $\tau$-amalgamation use their sum pulled back along $\Phi_{\mathrm{pres}}$. No $\tau$-exact partners are required on the left.

For a $\mu$-supported weight $\delta$ of the $\tau$-amalgamation, write $(\eta_1,\eta_2)=\Phi_{\mathrm{pres}}(\delta)$. Superscripts $1,2,12$ refer to the two factors and their $\tau$-amalgamation. For each selected color $i$, set $a=\lambda_i^2(\eta_2)-\rho_i^1(\eta_1)$. Then
\[ \rho_i^{12}(\delta)=\rho_i^2(\eta_2)+[-a]_+,\qquad \lambda_i^{12}(\delta)=\lambda_i^1(\eta_1)+[a]_+. \]

Assume also that the sequences to simples in Proposition~\ref{assoc:boundary-mutation} and the auxiliary mutations to negative simples are admissible for the selected boundary representations and the right partners. Then the left and glued crystals are upper seminormal in these colors, and the right crystal is seminormal. The map $\Phi_{\mathrm{pres}}$ is a strict isomorphism from the glued crystal to the tensor product. Raising acts on the left for $a<0$ and on the right for $a\ge0$. Lowering acts on the left for $a\le0$ and on the right for $a>0$.
\end{theorem}

\begin{proof}
\emph{String parameters.} Write $\delta=(\delta_1,\delta_2)$, so $\eta_2=\delta_2$, and abbreviate $E_{b,i_b}$ to $E_b$ for $b=1,2$. In the reference chart, paths from $V_1$ to $V_2$ act by zero on $T_i$ because $E_1$ is a subrepresentation. For $w\in V_2$, the paths $w\to s_i$ in the right extension span $E_2(w)^*$ by injectivity of $H_i^R$. For $u\in V_1$, the paths $s_i\to u$ span $E_1(u)$ since $E_1$ is generated at $s_i$. Their concatenations span all maps $E_2(w)\to E_1(u)$. The triangular matrix calculation of Theorem~\ref{geom:rsk} therefore gives
\[ \mathsf e(\delta,T_i)=\max\{\mathsf e(\delta_2,E_2),\,\mathsf e(\delta_1,E_1)-\delta_2\cdot\dim E_2\}. \]
In the evaluation on $E_1$, keep all coordinates of $\delta_1$ except $c=\delta_1(s_i)$ fixed. Let $r$ be the generic cokernel dimension for $c=0$. Negative $c$ adds $-c$ zero rows, since incoming paths at $s_i$ act by zero. Positive $c$ adds $c$ arbitrary columns, since $E_1$ is generated at $s_i$. The generic cokernel dimension is therefore $[r-c]_+$.

By Theorem~\ref{geom:rsk}, $\eta_2$ is $\mu$-supported. Thus $\operatorname{hom}(\eta_2,D_i)=0$ and $t=\eta_2\cdot\dim D_i=-\mathsf e(\eta_2,D_i)\le0$. The shear replaces $c$ by $c+t$ and changes no other coordinate in the support of $E_1$. Hence $\mathsf e(\delta_1,E_1)=[\rho_i^1(\eta_1)+t]_+$. In the maximum above we can drop this positive part, since
\[ \mathsf e(\eta_2,E_2)+\eta_2\cdot\dim E_2=\operatorname{hom}(\eta_2,E_2)\ge0. \]
Substituting $\wt_i^2(\eta_2)=\eta_2\cdot\dim E_2-t$ gives the asserted $\rho_i^{12}$. Adding the two coroot coordinates gives $\lambda_i^{12}$.

\emph{Crystal operators.} Theorem~\ref{geom:rsk} gives the bijection on $\mu$-supported weights. By Lemma~\ref{geom:rows} the sum grading kills the original mutable rows. On the row at $s_j$ its $i$th coordinate is $c_{ij}-c_{ij}=0$, since $\mathbf v_j B^1$ is a combination of mutable rows. Lemma~\ref{assoc:boundary-weights} gives $\Phi_{\mathrm{pres}}(\check\delta(T_j))=(\check\epsilon_{1,j},0)$, so the grading is adapted. The upper seminormal crystals and the partial-inverse rule for lowering now follow from~\cite[Theorem~5.15]{FeiI}. The reachable $\tau$-exact pairs on the right give seminormality~\cite[Theorem~5.18]{FeiI}.

When $\rho_i^{12}(\delta)>0$, let $\delta'=r_i(\delta)$. The generic-rank formula~\cite[Theorem~3.7 and proof of Theorem~5.15]{FeiI} gives
\[ \delta'-\delta=\check\delta(T_i)-\gamma B^{\mathrm{pres}}, \]
where $\gamma$ is the dimension vector of the image of a general map to $T_i$ from the cokernel of a general presentation of the \emph{raised} weight $\delta'$.

Take factor charts optimized at $i_1$ and $i_2$. Since the factor cokernels vanish at frozen vertices, the Euler identity gives $\rho_i^b(\eta_b)=-\eta_b(i_b)$ for $b=1,2$. Thus $\lambda_i^2(\eta_2)=-\eta_2(\dim D_i)$ and $a=\delta(s_i)$. By Proposition~\ref{assoc:boundary-mutation}, $T_i$ is now the representation of the arrow $i_2\to s_i$. Every map from a $\mu$-supported cokernel to $T_i$ has image in $S_{s_i}$. For any $\mu$-supported weight $\xi$ we consequently have
\[ \operatorname{hom}(\xi,T_i)=\operatorname{hom}(\xi,S_{s_i})=[\xi(s_i)]_+. \]

Write $b_i=B^{\mathrm{pres}}(s_i,-)$. The possible increments are $\check\delta(T_i)$ and $\check\delta(T_i)-b_i$. The shear takes the first to $(\check\epsilon_{1,i},0)$. For the second, $\dim T_i=\mathbf e_{s_i}+\mathbf e_{i_2}$ and the projective--injective identity give
\[ \check\delta(T_i)-b_i=(0,\delta(S_{i_2}))+B^{\mathrm{pres}}(i_2,-). \]
Its right component is $\check\delta(S_{i_2})=\check\epsilon_{2,i}$. Its only possible left entries are $-\delta(D_j)(i_2)$ at $s_j$, to which the shear adds $\check\delta(S_{i_2})\cdot\dim D_j$.

These entries cancel. Indeed, in any right chart optimized at $i_2$ the two Euler identities give
\begin{equation}\label{eq:sink-seam-euler}
 \delta(D_j)(i_2)=\operatorname{hom}(D_j,S_{i_2})-\delta_{ij}
         =\check\delta(S_{i_2})\cdot\dim D_j.
\end{equation}
In the projective identity the subtracted term is $\operatorname{hom}(S_{i_2},\tau D_j)=\delta_{ij}$, since $S_{i_2}=E_{2,i_2}$ and $\tau D_j=E_{2,j_2}$. In the injective identity it is $\operatorname{hom}(\tau^{-1}S_{i_2},D_j)=\operatorname{hom}(D_i,D_j)=\delta_{ij}$, since the dual boundary representations have distinct frozen socles. Thus the second increment maps to $(0,\check\epsilon_{2,i})$.

Both increments increase the $s_i$-coordinate by one, since $\check\epsilon_{1,i}(i_1)=1$ and $b_i(s_i)=0$. Consequently $\operatorname{hom}(\delta',T_i)=[a+1]_+$. As $a$ is integral, $\gamma=0$ for $a<0$ and $\gamma=\mathbf e_{s_i}$ for $a\ge0$. These are precisely the increments for raising on the left and on the right, respectively. When $\rho_i^{12}(\delta)=0$, the string formula gives $a\ge0$ and $\rho_i^2(\eta_2)=0$, so both raising operators under comparison are undefined.

Each raising step increases $a$ by one. A predecessor must therefore have parameter $a-1$, which forces lowering on the left for $a\le0$ and on the right for $a>0$. Conversely, whenever that factor admits a lowering step, its result has parameter $a-1$ and raises back to the given pair. This proves the rule also at the ends of strings. Mutation covariance transports it to the reference chart.
\end{proof}

The same charts compute maximal raising. For a reachable boundary representation $E_i$, let $\nu_i$ transport presentation weights to a chart where $E_i=S_i$. In this chart each raise adds $\check\delta(S_i)$, and the Euler identity computes the upper length~\cite[Lemmas~5.3 and~5.4]{FeiI}. Thus
\[ \rho_i(\delta)=-(\nu_i\delta)(i),\qquad r_i^{\rho_i(\delta)}(\delta)=\nu_i^{-1}\bigl(\nu_i\delta+\rho_i(\delta)\check\delta(S_i)\bigr). \]

A weight is \emph{highest in the selected colors} if no raising operator in these colors is defined there. By Theorem~\ref{assoc:presentation-crystal}, this holds for $\delta$ exactly when $\eta_2$ is highest in those colors and $\rho_i^1(\eta_1)\le\wt_i^2(\eta_2)$ for every $i\in J$. Indeed, both summands of $\rho_i^{12}(\delta)$ must vanish, and $\rho_i^2(\eta_2)=0$ gives $\lambda_i^2(\eta_2)=\wt_i^2(\eta_2)$.

For a finite-dimensional Jacobian algebra $\mathcal J=J(Q,W)$, its \emph{deformation space} is the vector-space quotient $\operatorname{Def}(\mathcal J)=\mathcal J/([\mathcal J,\mathcal J]+\bigoplus_{w\in Q_0}k e_w)$, where $Q_0$ is the vertex set and $[\mathcal J,\mathcal J]$ is the span of the commutators~\cite[Definition~6.7]{DWZPotentials}.

\begin{lemma}\label{assoc:local-admissibility}
Let $O$ be the complement of the set $S$ of selected left vertices, and use a potential as in Theorem~\ref{geom:jacobi}. Every sequence of mutations in $O$ that is admissible on the restriction to $O$ is admissible on the full QP. Suppose in addition that every principal Cartan submatrix on two selected colors is Dynkin and that the restriction to $O$ has no oriented two-cycles after this sequence. Then mutation at any one selected left vertex is admissible, and the resulting reduced quiver has no oriented two-cycle meeting $O$.
\end{lemma}

\begin{proof}
For $s\in S$ restrict to $O\cup\{s\}$. This removes the matching terms involving any other selected vertex and all affine corrections. Lemma~\ref{geom:cap} for the matrix $[2]$ gives the scalar corner $ke_s$. It remains scalar under mutations in $O$, since mutation preserves the corner away from the mutated vertex~\cite[Corollary~6.6]{DWZPotentials}.

In a reduced QP without loops, a two-cycle survives modulo paths of length at least three in the corner at either incident vertex. Indeed, the quadratic parts of the cyclic derivatives have distinct initial and terminal vertices. Multiplication by a positive-length path raises the degree. Thus a two-cycle through the next mutation vertex in $O$ would occur either in the restriction to $O$ or in a restriction with one selected vertex, contradicting admissibility or the scalar corner. Mutation commutes with restriction to a full subquiver containing the mutated vertex~\cite[Lemma~2.3]{FeiI}, so induction proves the first assertion.

For distinct $s,t\in S$, restrict to $O\cup\{s,t\}$. By the same corner calculation the corner on $\{s,t\}$ is a quotient of the preprojective algebra of $A_1\sqcup A_1$ or $A_2$. Both have scalar corners at each vertex, and mutation in $O$ preserves these corners. This excludes a two-cycle joining $s$ to $t$. The restriction to $O\cup\{s\}$ excludes a two-cycle joining $s$ to $O$, so mutation at $s$ is admissible.

To examine two-cycles within $O$ after this mutation, work in the restriction to $O\cup\{s\}$. A positive-length cycle through $s$ vanishes upon rotation to $s$, since the radical of $ke_s$ is zero. The deformation space is therefore spanned by cycles avoiding $s$, all of length at least three by hypothesis. The mutation isomorphism on deformation spaces comes from the corner isomorphism. Premutation fixes these cycles, and the change of arrows and projection to the reduced part preserve the arrow-ideal filtration~\cite[Propositions~4.5 and~6.9]{DWZPotentials}. A two-cycle on $O$ would give a nonzero class modulo paths of length at least three in the new deformation space. Indeed, the quadratic Jacobian relations still involve only paths with distinct endpoints, while commutators in degree two identify precisely cyclic rotations of cycles. This contradicts the spanning assertion.

After mutation at $s$, the scalar corner at $t$ in the restriction to $O\cup\{s,t\}$ still excludes a two-cycle between $t$ and $O$. Mutation introduces no two-cycle incident with $s$ itself. Thus the resulting reduced quiver has no two-cycle meeting $O$, and the next mutation at any vertex of $O$ is admissible.
\end{proof}

\begin{corollary}\label{combined:affine-RSK}
Suppose the $\tau$-amalgamation is Jacobi-finite and has the boundary representations of Proposition~\ref{geom:inventory}. If every factor dual boundary representation $E^*$ satisfies $\operatorname{hom}(\delta,E^*)=f_{E^*}(\delta)$ at every integral weight $\delta$, then every dual boundary representation of the $\tau$-amalgamation satisfies the same identity. The $\mu$-supported weights of the $\tau$-amalgamation are then exactly the integral points of its boundary cone.

Reachability of all factor dual boundary representations suffices for the equality of the two functions in each factor. For Dynkin or affine selected components, including $A_1^{(1)}$, Theorem~\ref{geom:jacobi} supplies the Jacobi-finite potential with the prescribed boundaries.
\end{corollary}

\begin{proof}
For a selected dual boundary representation, Theorem~\ref{geom:rsk} gives both functions as maxima of the two factor functions. At the remaining frozen vertices the functions are those of the corresponding factor. By the criterion for $\mu$-support in Section~\ref{geom:boundary-section}, vanishing of the generic Hom dimensions is equivalent to $\mu$-support. Vanishing of the tropical $F$-polynomials defines the boundary cone.

For the reachability assertion, mutate a reachable dual boundary representation to $S_v$. In that chart both $\operatorname{hom}(\delta',S_v)$ and $f_{S_v}(\delta')$ are $[\delta'(v)]_+$. Their difference is invariant under simultaneous mutation of the weight and the representation~\cite[Lemma~3.21]{FeiTropicalF}, so they agree in the reference chart.
\end{proof}

\begin{corollary}\label{assoc:local-presentation-crystal}
Suppose the factor potentials are nondegenerate, every factor dual boundary representation is reachable, and every selected factor boundary representation is reachable. Suppose also that the selected Cartan components are Dynkin or affine and none is of type $A_1^{(1)}$. For every Jacobi-finite potential constructed in Theorem~\ref{geom:jacobi}, the shear of Theorem~\ref{assoc:presentation-crystal} is a strict tensor product isomorphism for the gradings specified there.
\end{corollary}

\begin{proof}
Deleting the selected left vertices leaves the disjoint union of the corresponding restriction of the left factor and the right factor. Nondegeneracy makes the sequences to simples admissible there. Each two-color principal Cartan submatrix is Dynkin. Lemma~\ref{assoc:local-admissibility} lifts the sequences and permits mutation at the selected left vertex followed by the auxiliary mutation at the relevant frozen vertex. For the dual boundary representations extended by zero, the factor sequence and its auxiliary mutation avoid the selected left vertices, so the first assertion of that lemma suffices. Proposition~\ref{assoc:boundary-mutation} identifies the resulting simples and negative simples. Theorem~\ref{assoc:presentation-crystal} now applies.
\end{proof}

\subsection{Boundary data under iteration}
\label{assoc:matrix-section}

Fix $m$ ordered factors on disjoint vertex sets satisfying the hypotheses of Section~\ref{geom:construction}. Index the selected colors in every factor by the same set $I$, with the same Cartan matrix. In each factor all selected colors have $\tau$-exact partners, which may be unselected.

Write $X\star Y$ for the $\tau$-amalgamation with $X$ on the left. Each step combines two consecutive intervals. The selected vertices of every original factor except the last become mutable. We compare parenthesizations for which every intermediate product exists with the prescribed boundaries.

For a factor or an intermediate $\tau$-amalgamation $X$, let $I_X=\{i_X:i\in I\}$ be its selected vertices, and write $\sigma_X(i)$ for the $\tau$-exact partner of $i_X$. The attachment representation of color $i$ is $D_i^X=\tau_X^{-1}E_{i_X}^X$, where $E_{i_X}^X$ is the boundary representation at $i_X$. Write $\iota_X$ for the matrix that sends a row vector on $I$ to the row on $V_X$ with the same entries at $I_X$ and zero elsewhere. Set
\[ \mathbf d_X(w,i)=\dim D_i^X(w),\qquad \mathbf g_X(w,i)=\delta(D_i^X)(w),\qquad P_X=\iota_X\mathbf d_X. \]
Since $D_i^X=E_{\sigma_X(i)}^{*,X}$, one has $P_X(j,i)=\delta_{j_X,\sigma_X(i)}$. In particular $P_X$ is a partial permutation matrix. Let $\epsilon_i^X=\delta(E_{i_X}^X)$ and $\check\epsilon_i^X=\check\delta(E_{i_X}^X)$ be the projective and injective weights of $E_{i_X}^X$.

\begin{lemma}
\label{assoc:primitive-from-primal}
Let $(Q,W)$ be a reference factor with Jacobian algebra $\mathcal J$ and frozen set $F$, and let $\mathfrak r$ be the ideal of positive-length paths in $e_F\mathcal J e_F$. For distinct $v,q\in F$, one has
\[ \dim e_v(\mathfrak r/\overline{\mathfrak r^2})e_q =-\epsilon_v(q),\qquad \epsilon_v=\delta(E_v). \]
The primitive path space from $v$ to itself is zero and $\epsilon_v(v)=1$.
\end{lemma}

\begin{proof}
The kernel of $P_v\twoheadrightarrow E_v$ is generated by paths from $v$ meeting another frozen vertex. Its minimal generators ending at $q$ are obtained by quotienting these paths by those factoring through an earlier frozen visit. Their multiplicity is the arrow multiplicity from $v$ to $q$ in the Gabriel quiver of $e_F\mathcal J e_F$~\cite[Lemma~4.18]{FeiI}. Any positive-length return to $v$ factors through another frozen vertex, since the one-vertex corner is scalar. This also gives $\epsilon_v(v)=1$.
\end{proof}

\begin{lemma}
\label{assoc:numerical-gluing}
Let $X\star Y$ be a $\tau$-amalgamation with selected left vertices $i_X$ and remaining left frozen vertices $R_X$. Write $\widehat B_X,\widehat B_Y$ for the full skew-symmetric matrices of signed arrow counts. The matrix $\widehat B_{X\star Y}$ agrees with the factor matrices except at the following entries and their skew-symmetric counterparts.
\begin{align*}
 \widehat B_{X\star Y}(i_X,w)&=\mathbf g_Y(w,i)
    &&(w\in V_Y),\\
 \widehat B_{X\star Y}(i_X,q)&=\epsilon_i^X(q)
    &&(q\in R_X),\\
 \widehat B_{X\star Y}(i_X,j_X)
    &=\mathbf g_Y(-,j)\cdot\mathbf d_Y(-,i)
                -\epsilon_j^X(i_X)
    &&(i,j\in I).
\end{align*}
All other entries between the factors are zero.
\end{lemma}

\begin{proof}
Use the signed arrow counts in the proof of Lemma~\ref{geom:rows}, before applying the shear. The entries at $w\in V_Y$ are the attachment weights $\mathbf g_Y(w,i)$. At $q\in R_X$ the entry is minus the primitive path dimension from $i_X$ to $q$, which is $\epsilon_i^X(q)$ by Lemma~\ref{assoc:primitive-from-primal}. For $i\ne j$, that lemma identifies the left term $a_{ij}$ of the count $a_{ij}-b_{ji}$ with $-\epsilon_j^X(i_X)$. The right term is $b_{ji}=\mathsf e(D_j^Y,D_i^Y)=-\mathbf g_Y(-,j)\cdot\mathbf d_Y(-,i)$, since $\operatorname{Hom}(D_j^Y,D_i^Y)=0$ by Lemma~\ref{geom:translations}. For $i=j$, rigidity and the one-dimensional endomorphism ring give $\mathbf g_Y(-,i)\cdot\mathbf d_Y(-,i)=1=\epsilon_i^X(i_X)$.
\end{proof}

\begin{lemma}
\label{assoc:boundary-propagation}
Use the selected vertices of $Y$ as the selected vertices of $X\star Y$. Under the identification $V_{X\star Y}=V_X\sqcup V_Y$, the boundary data satisfy
\begin{align}
 \epsilon_i^{X\star Y}&=(0,\epsilon_i^Y),&P_{X\star Y}&=P_YP_X, \notag\\
 \mathbf g_{X\star Y}&=\begin{pmatrix}\mathbf g_X\\0\end{pmatrix},
 &\mathbf d_{X\star Y}&=
   \begin{pmatrix}\mathbf d_X\\\mathbf d_Y P_X\end{pmatrix}
    \label{assoc:eq-boundary-recursion}.
\end{align}
\end{lemma}

\begin{proof}
The first formula is Lemma~\ref{assoc:boundary-weights}. For the selected boundary representation $T_i$ of $X\star Y$, we have $D_i^{X\star Y}=\tau^{-1}T_i$. The same lemma gives $\delta(D_i^{X\star Y})=-\check\delta(T_i)=(-\check\epsilon_i^X,0)=(\delta(D_i^X),0)$, proving the formula for $\mathbf g_{X\star Y}$.

If $\sigma_X(i)\in R_X$, Proposition~\ref{assoc:partner-grading} keeps the partner in $X$. The corresponding dual boundary representation is the extension of $D_i^X$ by zero. If $\sigma_X(i)=j_X$, the partner is in $Y$, and the dual boundary representation is $\widehat D_j$ of Proposition~\ref{geom:inventory}. Its restrictions to $X$ and $Y$ are $D_i^X$ and $D_j^Y$. As $\mathbf d_X(j_X,i)=\delta_{j_X,\sigma_X(i)}$, the two cases give the formula for $\mathbf d_{X\star Y}$. Its rows at the selected vertices of $Y$ give $P_{X\star Y}$.
\end{proof}

For a parenthesization $T$, let $\Phi_T$ be the composite of its presentation shears, from the weights of the product to the ordered tuple of factor weights.

\begin{proposition}\label{assoc:strict-matrix}
The reference quiver on the given vertex set and the map $\Phi_T$ are independent of the parenthesization, primitive bases, path representatives and matchings. For factor weights $(\eta_1,\ldots,\eta_m)$, the inverse image $(\delta_1,\ldots,\delta_m)$ is given by
\[ \delta_m=\eta_m,\qquad \delta_a=\eta_a-\eta_{a+1}\mathbf d_{a+1}\iota_a\quad(1\le a<m). \]
\end{proposition}

\begin{proof}
At a split after factor $c$, Lemma~\ref{assoc:boundary-propagation} gives the projective boundary weights from factor $c$ and the attachment weights from factor $c+1$. The pairings in Lemma~\ref{assoc:numerical-gluing} use only these two factors, since the attachment weights vanish on later factors. Thus the new signed arrow counts are those for gluing factors $c$ and $c+1$. Each gap between successive factors occurs once. The counts determine the quiver up to identification of parallel arrows because it has no oriented two-cycles.

For a last step $X\star Y$, first invert the shears within $X$ and $Y$ to get $\delta_X$ and $\delta_Y$. Applying the inverse shear for $X\star Y$ gives $(\delta_X-\delta_Y\mathbf d_Y\iota_X,\delta_Y)$. By~\eqref{assoc:eq-boundary-recursion} and $P_X=\iota_X\mathbf d_X$,
\[ (\delta_X-\delta_Y\mathbf d_Y\iota_X,\delta_Y)\mathbf d_{X\star Y}=\delta_X\mathbf d_X. \]
Inductively, $\delta_Y\mathbf d_Y$ is computed in the first factor of $Y$ alone. The matrix $\iota_X$ inserts this vector at the selected vertices of the last factor in $X$. Applying this at each gap gives the formula.
\end{proof}

For Jacobi-finite intermediate products, Theorem~\ref{geom:rsk} identifies the $\mu$-supported weights with the same ordered product. In charts reached by admissible mutations at original mutable vertices, let $\nu$ be the product of the changes between corresponding factor charts. The comparison from $T$ to $T'$ is $\Phi_{T'}^{-1}\nu\Phi_T$. It is strict under the hypotheses of Theorem~\ref{assoc:presentation-crystal} at each gluing, and is the identity in the common reference chart. In a composite the intermediate shears cancel and the factor changes compose. Hence both routes around the pentagon for four factors agree. For the seed shear see~\cite[Theorem~5.3]{TensorFiltered}.

\subsection{Iteration in Dynkin type}\label{sec:iteration}

Fix a symmetric Dynkin Cartan matrix $C$ on the selected colors $I$. Suppose the factors satisfy the boundary and attachment hypotheses of Section~\ref{geom:construction}, have Cartan matrix $C$ on $I$, and have specified $\tau$-exact partners. Assume that the factor potentials are rigid and that every dual boundary representation and every selected boundary representation is reachable.

\begin{theorem}
\label{tensor:Dynkin-closure}
The $\tau$-amalgamation of two such factors satisfies the same conditions. Every ordered binary parenthesization thus gives a Jacobi-finite QP with rigid potential, whose crystal on $\mu$-supported weights is the ordered tensor product of the factor crystals. On the common quiver of Proposition~\ref{assoc:strict-matrix}, the right-equivalence class of the potential is independent of the parenthesization, primitive bases, path representatives and matchings.
\end{theorem}

\begin{proof}
Each new arrow is incident with a selected left vertex, which becomes mutable. Thus there are no new arrows between frozen vertices. The minimal attachment presentations and the matching rule give a quiver without loops or oriented two-cycles, and all added terms have length at least three.

Upon deleting the selected left vertices, the two potentials are the right factor potential and the restriction of the left factor potential. Both are rigid because restriction is surjective on cyclic classes modulo commutators and vertex idempotents. Proposition~\ref{last:local-finiteness} gives Jacobi-finiteness, rigidity, and nondegeneracy of the $\tau$-amalgamation.

For a frozen vertex $v$ of the glued quiver, let $\mathcal J_{[v]}$ be the Jacobian algebra of the restriction to $v$ and the mutable vertices. Proposition~\ref{geom:inventory} gives a one-dimensional space at $v$ in the dual boundary representation. Thus $\dim e_v\mathcal J_{[v]}e_v=\dim E_v^*(v)=1$. By Proposition~\ref{geom:primitive}, the dimension of the radical of this corner modulo its square is the self-$\mathsf E$ dimension of the extracted presentation. The presentation is therefore rigid.

By Lemma~\ref{assoc:boundary-weights}, the projective weight of $T_i$ is $(0,\delta(E_{2,i_2}))$, and $T_j$ restricts to $E_{2,j_2}$ on $V_2$. The two Euler pairings agree. The two Hom dimensions are both $\delta_{ij}$ because the boundary representations are generated at distinct frozen vertices, with a one-dimensional space at their own vertex. Hence $\mathsf e(T_i,T_j)=\mathsf e(E_{2,i_2},E_{2,j_2})$, and symmetrization gives the same Cartan matrix $C$ on the selected colors~\cite[Definition~4.21]{FeiI}.

Proposition~\ref{assoc:partner-grading} gives the new $\tau$-exact partners and their canonical grading. In the nondegenerate glued QP, the sequences of Proposition~\ref{assoc:boundary-mutation} establish the required reachability. Induction gives the construction for every parenthesization, and Theorem~\ref{assoc:presentation-crystal} gives the ordered tensor product crystal.

Identify the parallel arrow spaces of the quivers in Proposition~\ref{assoc:strict-matrix}. Over the algebraically closed field $k$, any two rigid potentials on this quiver are right equivalent by Hua and Zhou's uniqueness theorem~\cite[Theorem~5.2(2)]{HuaZhouRigidity}. The equivalence fixes vertex idempotents but need not fix individual factor arrows.
\end{proof}

\begin{corollary}
\label{tensor:iterated-ranks}
For $m$ factors as in Theorem~\ref{tensor:Dynkin-closure}, write $U_a,F_a$ for the mutable and frozen vertex sets of factor $a$ and $U_T,F_T$ for those of a parenthesization $T$. Write $B_a,B_T$ for the corresponding exchange matrices with only the mutable rows. For $n=(m-1)|I|$ we have
\[ |U_T|=\sum_a|U_a|+n,\qquad |F_T|=\sum_a|F_a|-n,\qquad \operatorname{rank} B_T=\sum_a\operatorname{rank} B_a+n. \]
There is an algebraic tensor factorization for every parenthesization. It identifies the tensor product of the factor upper cluster algebras with the upper cluster algebra of $T$, without a rank or reddening hypothesis.
\end{corollary}

\begin{proof}
At each gluing, $|I|$ frozen vertices become mutable. By Lemma~\ref{geom:rows}, the shear takes the original mutable rows to the factor rows in complementary coordinate spaces. The right coroot coordinates on presentation weights vanish on these rows and evaluate on the new rows as $-C$~\cite[Corollary~4.31]{FeiI}. Since $C$ is invertible, the rank increases by $|I|$ at each step. For the seed calculation see~\cite[Corollary~5.4]{TensorFiltered}.

For the algebra assertion it suffices to consider one gluing. We verify the ingredients of the proof of~\cite[Theorem~3.3]{TensorFiltered} directly for these QPs. The reachable $\tau$-exact pairs give integrable actions of the semisimple Lie algebra of type $C$ by derivations on the upper cluster algebras $A_1,A_2,A_{12}$~\cite[Proposition~8.1 and Theorem~8.6]{FeiI}. We can use these results over $k$. Indeed, all coefficients of the three potentials lie in a countable subfield that embeds in $\mathbb C$. The chosen mutations and exact pairs descend after enlarging this subfield by countably many coefficients. Upper cluster algebras commute with scalar extension here, since we can expand a Laurent polynomial in a basis of the larger field and test membership in each chart on its coefficients. The formulas for the derivations in optimized charts are defined over the subfield, so the relations and local nilpotence descend and extend as well. Write $R_i^{(a)}$ for the factor raising derivations, $h_i^{(2)}$ for the right coroot derivation, $\partial_i=R_i^{(1)}+R_i^{(2)}$, and $Z_i$ for the glued raising derivation.

\emph{The derivations in factor coordinates.} In paired charts write $x_j=x_{s_j}$ and denote the right factor variables by $Y_w$. The corresponding glued variables are $y_w=X_wY_w$, where $X_w=\prod_{j\in I}x_j^{\dim D_j(w)}$. These coordinates respect mutation of the original mutable vertices. Indeed, the left exchanges are unchanged. For a right exchange at $w$ the left exponents of its two terms agree after substitution by Lemma~\ref{geom:rows} and mutation covariance. Their common monomial is $X_wX'_w$ by tropical mutation of the dual boundary dimensions~\cite[Lemma~7.9, applied to the opposite quiver]{FeiI}.

Choose sink charts for $i$ in both factors and let $m_i^a$ denote the exponent vector of $M_i^a$. No other frozen vertex sends an arrow to the optimized vertex~\cite[Lemma~4.19]{FeiI}, so $\check\delta(S_{i_a})=\mathbf e_{i_a}-m_i^a$. Write $t=i_2$. We have $\operatorname{Hom}(D_j,S_t)=0$ for every $j$. Indeed, a nonzero map requires $\sigma_2(j_2)=t$. Then $D_j$ has essential socle $S_t$ and a one-dimensional space at $t$, so the map would split off the socle and force $D_j=S_t$. Thus $t$ would have no mutable neighbors. This property persists under mutable mutation, so $t$ would be isolated in the reference quiver, which has no arrows between frozen vertices. Then $\tau_2^{-1}E_{2,t}$ would be a negative simple, contrary to $\tau$-exactness.

Equation~\eqref{eq:sink-seam-euler} gives $\delta(D_j)(t)=\check\delta(S_t)\cdot\dim D_j=-\delta_{ij}$. Subtracting the two increments in the proof of Theorem~\ref{assoc:presentation-crystal} yields
\[ B^{\mathrm{pres}}(s_i,-)=(-m_i^1,m_i^2-\mathbf e_t),\qquad x_ix_i'=M_i^1y_t+x_iX_tM_i^2. \]
Here $M_i^2$ is evaluated on the $Y_w$, since $\prod_w X_w^{m_i^2(w)}=x_iX_t$. After mutation at $s_i$, the vertex $t$ is a sink relative to the mutable vertices with incoming monomial $x_i'$. Thus $Z_i(y_t)=x_i'$ and $Z_i$ kills all the other variables of this new chart. Differentiating the exchange gives $Z_i(x_i)=M_i^1$. The right coroot degree of $Y_w$ is $\dim D_i(w)-\delta_{tw}$, since its presentation weight is $-\mathbf e_w$. Substitution in $y_w=X_wY_w$ now gives the formula of~\cite[Proposition~3.1]{TensorFiltered},
\[ Z_i=\partial_i-(M_i^1/x_i)h_i^{(2)}. \]

\emph{Regularity.} Let $s=\prod_{i\in I}x_i$. After freezing and inverting these variables, each paired chart ring is the tensor product of the corresponding factor chart rings with $s$ inverted. Intersecting first in one factor and then in the other, using a vector-space basis of the fixed factor, gives by~\cite[Theorem~2.11]{TensorFiltered}
\[ A_{12}[s^{-1}]=A_1[s^{-1}]\otimes A_2. \]
Polynomial freezing in the same theorem gives $A_1\otimes1\subseteq A_{12}$ and $1\otimes b\in A_{12}$ for each right lowest vector $b$, that is, a vector annihilated by all the simple lowering derivations on the right. Indeed, in a source chart for $\sigma_2(i_2)$, the lowering derivation is a nonzero monomial times differentiation in the partner variable. Thus $b$ is independent of that variable. Since $D_i$ is simple there, only that variable acquires an $x_i$-denominator in the inverse substitution. We can check the orders separately in these charts because mutation away from a frozen variable preserves its order.

The construction in~\cite[\S3.3 and Lemma~3.7]{TensorFiltered} uses the left sink formulas and the positive Serre relations. It gives an element of the negative unipotent subgroup over $A_1[s^{-1}]$ whose substitution $P$ on the right factor fixes the left field and satisfies $P\partial_i=Z_iP$. This is the \emph{algebraic tensor factorization map}. By finite-type integrability, $P^{\pm1}$ act on $A_1[s^{-1}]\otimes A_2$. The right lowest vectors are fixed by $P$ and generate $A_2$ under raising. Thus $P(A_1\otimes A_2)\subseteq A_{12}$.

Conversely, for $u\in A_{12}$, each $\partial_i$ kills $P^{-1}u$ after sufficiently many applications. In a left $i$-sink chart, $\partial_i$ preserves the valuation ring at $x_i=0$ and sends $x_i$ to the unit $M_i^1$. In characteristic zero it therefore raises any positive pole order by one. Hence $P^{-1}u$ has no pole there. In an expansion in a $k$-basis of $A_2$, its order is the minimum of the orders of the nonzero left coefficients, by linear independence over the remaining left variables. All left coefficients are consequently in $A_1[s^{-1}]$ with nonnegative orders at every $x_i$, hence in $A_1$. This proves the reverse inclusion.
\end{proof}

\subsection{Iteration with affine components}
\label{new:coefficient-closure-section}

The correction in Theorem~\ref{geom:jacobi} can start in arbitrarily high degree. To ensure nondegeneracy under iteration, we also allow shorter cycles. Open rank conditions will preserve the prescribed boundary presentations.

Let $\mathcal J=J(Q,W)$ be finite dimensional. Rigidity is equivalent to $\operatorname{Def}(\mathcal J)=0$~\cite[Definition~6.10]{DWZPotentials}. Over a coefficient subfield $k_0\subseteq k$, a $k_0$-derivation $\partial$ of $k$ acts on the coefficients of $W$. We use the \emph{coefficient map}
\[ \kappa_W:\operatorname{Der}_{k_0}(k,k)\longrightarrow \operatorname{Def}(\mathcal J),\qquad \partial\longmapsto[\partial W]. \]

\begin{lemma}\label{lem:coefficient-mutation}
Let $(Q,W)$ be a reduced Jacobi-finite QP over $k$, with no loops or oriented two-cycles. If $\kappa_W$ is surjective, then the coefficient map remains surjective after every mutation. In particular, $W$ is nondegenerate.
\end{lemma}
\begin{proof}
The mutation isomorphism on deformation spaces replaces each passage through the mutated vertex by the corresponding composite arrow~\cite[Proposition~6.9]{DWZPotentials}. This operation commutes with coefficient differentiation, and the new cubic terms have constant coefficients. A change of arrows $\varphi$ in the reduction can depend on the coefficients. Modulo cyclic rotation, the chain rule gives
\[ \partial(\varphi W)-\varphi(\partial W)\ \sim_{\rm cyc}\ \sum_a \partial(\varphi(a))\,\varphi(\partial_a W), \]
where $a$ runs over the arrows and $\partial_a$ denotes cyclic differentiation. The sum vanishes in the deformation space because $\varphi$ takes the Jacobian ideal to the transformed Jacobian ideal. The trivial summand contributes zero. The identity holds in every truncation and hence in the completion. Thus the mutation isomorphism identifies the two coefficient maps. Jacobi-finiteness is preserved by~\cite[Corollary~6.6]{DWZPotentials}.

The reduced mutated quiver has no loops. If it had an oriented two-cycle, that cycle would give a nonzero quadratic class in the deformation space, by the degree-two argument in Lemma~\ref{assoc:local-admissibility}. Every coefficient derivative of the reduced potential has order at least three, so such a class contradicts surjectivity of the coefficient map. We can therefore continue after every mutation. Induction proves nondegeneracy and preservation of surjectivity along every finite sequence.
\end{proof}

Let $\mathcal J_a=J(Q_a,W_a)$ and let $\mathcal J_{1,\mathrm{out}}$ be the Jacobian algebra of the restriction to $U_1\sqcup R$. Using the forward and reverse primitive paths $p_h,r_h$ in the corner on $S$ from Section~\ref{geom:construction}, write $W_F=W_0+F(p,r)$ and $\mathcal J_F=J(Q_{12},W_F)$. We allow a series of cyclic words, each containing a reverse path. We require $W_F$ to be reduced and the substitution $r_h\mapsto r_h+\partial_{p_h}F$ fixing the $p_h$ to have invertible linear part. The corrections of Theorem~\ref{geom:jacobi} satisfy these conditions.

The derivative at an arrow $\alpha_\pi$ from a remaining left frozen vertex is $\pi$, so $e_S\mathcal J_Fe_R=0$ by Lemma~\ref{geom:cap}. For a same-direction match, the derivative at the reverse arrow expresses the corresponding right path in $p,r$. The corner is generated by $p,r$, with the preprojective relations in $p_h,r_h+\partial_{p_h}F$ obtained from the left cyclic derivatives. The invertible linear part gives the preprojective surjection. After setting $r_h=0$, the terms in the left relations obtained by differentiating $F$ vanish because they still contain a reverse path. Thus the quotient of the corner by the ideal of reverse paths is a quotient of $e_S\mathcal J_1e_S$.

Let $I_{\rm rev}$ be the closed ideal of $\mathcal J_F$ generated by the reverse primitive paths. Write
\[ T=\operatorname{im}\bigl(I_{\rm rev}\to\operatorname{Def}(\mathcal J_F)\bigr), \qquad L_1=\ker\bigl(\operatorname{Def}(\mathcal J_1)\to \operatorname{Def}(\mathcal J_{1,\rm out})\bigr). \]

\begin{proposition}
\label{new:relative-traces}
If $\mathcal J_F$ is finite dimensional, there is an exact sequence
\[ L_1\longrightarrow\operatorname{Def}(\mathcal J_F)/T \longrightarrow\operatorname{Def}(\mathcal J_{1,\mathrm{out}}\times \mathcal J_2) \longrightarrow0. \]
The first map is induced by inclusion of cyclic paths in the first quiver. The second is induced by deletion of the selected vertices.
\end{proposition}

\begin{proof}
Consider a cyclic multiple of a left Jacobian relation. Its difference from the corresponding multiple for $W_F$ contains, in each term, a reverse path or an arrow $\alpha_\pi:q\to s_i$ with $q\in R$. The first kind gives a class in $T$. In the second kind, rotation to $\alpha_\pi$ leaves a path from $s_i$ to $q$, which vanishes by Lemma~\ref{geom:cap}. Thus inclusion of left cycles induces a map to $\operatorname{Def}(\mathcal J_F)/T$.

Deleting $S$ is the quotient by the ideal generated by $e_S$. The induced map on deformation spaces is surjective, and its kernel is spanned by the classes of cycles meeting $S$. It kills $T$. Rotating such a cycle gives a path in the corner on $S$, and modulo the reverse paths it lifts to a cycle in $e_S\mathcal J_1e_S$. The class of this lift lies in $L_1$, giving exactness.
\end{proof}

Assume the boundary and attachment hypotheses of Section~\ref{geom:construction}, with every component of the selected symmetric Cartan matrix Dynkin or affine. For the next theorem assume also that each $k_0$-derivation of either factor field extends to the common coefficient field while fixing the other factor field. We extend these derivations to any new independent correction parameters by assigning them derivative zero.

\begin{theorem}
\label{new:coefficient-closure}
Suppose both factor coefficient maps are surjective. After adjoining finitely many algebraically independent parameters to the common coefficient field, there are polynomial corrections on the affine components for which the $\tau$-amalgamation is Jacobi-finite, has the prescribed boundary representations and has surjective coefficient map. Its potential is nondegenerate. These properties persist over the algebraic closure.
\end{theorem}

\begin{proof}
Choose the primitive path representatives over the corresponding factor coefficient fields, and the attachment matrices over the right field. Derivations extend across the necessary algebraic extensions in characteristic zero.

Take a polynomial correction $F_0$ from Theorem~\ref{geom:jacobi} and let $d=\dim\mathcal J_{F_0}$. Choose $N\ge d$ at least as large as the length of every word of $F_0$ in the primitive generators. On each affine component, take one representative $\omega$ of each cyclic class of words of length at most $N$ containing a reverse path. Let $F=\sum_\omega t_\omega\omega$ with independent parameters $t_\omega$. The family specializes to $F_0$. Since the quiver has no loops or oriented two-cycles, every correction term has arrow length at least three. The substitution in the reverse generators has invertible linear part at $F_0$, hence also at the generic point.

Write $\mathfrak m_F$ for the image of the arrow ideal in $\mathcal J_F$. The truncation test~\eqref{eq:jacobian-truncation} gives $\dim\mathcal J_F/\mathfrak m_F^{d+1}\le d$ on an open neighborhood of $F_0$, where the proof of the test gives $\mathfrak m_F^d=0$. Thus the generic potential is Jacobi-finite.

\emph{Boundary presentations.} Every correction cycle meets at least two distinct selected left vertices. Its derivative at an arrow still meets both and acts by zero on each prescribed representation. Cutting at two consecutive arrows through $w$ can remove only $w$. Thus a nonzero change to $\gamma_w$ requires $w\in S$ and support at a different selected vertex. The only affected maps are those at $s_j$, $j\ne i$, for $T_i$ and $\widehat D_i$. At $F_0$ they are respectively surjective and injective by Proposition~\ref{geom:inventory}. These conditions are open. The vertex spaces and arrow maps are fixed, so the ranks of $\alpha_w,\beta_w$ are constant. The calculation of first relations in Proposition~\ref{geom:inventory} therefore preserves the prescribed boundaries and the weights of Lemma~\ref{assoc:boundary-weights} at the generic point.

\emph{Reverse paths.} We show $T\subseteq\operatorname{im}\kappa_{W_F}$. Rotate a cyclic multiple of a reverse path to that path and express the rest of the cycle in the primitive generators of $e_S\mathcal J_Fe_S$. Each generator lies in $\mathfrak m_F$, so words of length at least $d$ vanish. On a Dynkin component all positive cyclic classes vanish, since the corner is a quotient of a Dynkin preprojective algebra in characteristic zero~\cite[Theorem~13.1.1]{SchedlerHH0}. On an affine component each surviving cyclic word with a reverse path is, up to rotation, $\partial W_F/\partial t_\omega$.

\emph{Factor contributions.} Deleting $S$ leaves the restricted $W_1$ and all of $W_2$. The extended factor derivations therefore span the deformation space of $\mathcal J_{1,\mathrm{out}}\times\mathcal J_2$. By Proposition~\ref{new:relative-traces}, it remains to realize the image of $L_1$ modulo $T$. For $\ell\in L_1$, write $\ell=[\partial W_1]$ using a linear combination of extended left derivations. These fix the attachment matrices, the right paths, the reverse arrows and the $t_\omega$. Thus differentiating a matching term or a correction leaves a reverse path in every nonzero summand. Differentiating $\alpha_\pi\pi$ leaves paths from $S$ to $R$, all zero by Lemma~\ref{geom:cap}. Hence $[\partial W_F]$ represents the image of $\ell$ modulo $T$. This proves surjectivity, and Lemma~\ref{lem:coefficient-mutation} gives nondegeneracy. These arguments persist over the algebraic closure, since the finite truncation and its quotient by commutators and vertex idempotents commute with scalar extension, and the derivations extend by separability.
\end{proof}

Jacobi-finiteness and the prescribed boundaries hold on a nonempty Zariski-open set of correction parameters. For a fixed finite mutation sequence, choose at each premutation a maximal minor of the quadratic part nonzero at the generic point. On the successive open sets where these minors stay nonzero, reduction is regular in each finite degree and gives the generic arrow counts~\cite[Propositions~4.15 and~7.3]{DWZPotentials}. There are countably many finite sequences. Over an uncountable field a \emph{very general} choice, outside the resulting countable union of proper closed subsets, therefore gives a nondegenerate potential with the prescribed boundaries. The surjectivity assertion of Theorem~\ref{new:coefficient-closure} concerns the parameter field.

For iteration, fix a finite ordered list of factors satisfying the boundary and attachment hypotheses of Section~\ref{geom:construction}. The common selected symmetric Cartan matrix has Dynkin or affine components. Each selected color has a specified $\tau$-exact partner, and every dual boundary representation and every selected boundary representation is reachable.

We use the following condition on the factor coefficient fields. The factor indexed by $a$ and its chosen boundary data are defined over the algebraic closure of $k_0(\mathbf z_a)$ in a common algebraically closed field, where $k_0$ is algebraically closed. The sets $\mathbf z_a$ are disjoint, and their union is algebraically independent over $k_0$. The coefficient map of each factor over $k_0$ is surjective.

\begin{corollary}
\label{new:affine-iteration}
Assume that the factor potentials are rigid or satisfy the coefficient condition just stated. For every ordered binary parenthesization, one can adjoin independent parameters at the affine gluings and choose polynomial corrections so that all intermediate $\tau$-amalgamations are Jacobi-finite and nondegenerate, with the prescribed boundary representations. At each step the crystal on $\mu$-supported weights is the ordered tensor product of the factor crystals. For rigid factors over an uncountable field, the coefficients can be chosen in that field for all parenthesizations at once.
\end{corollary}

\begin{proof}
For rigid factors the deformation spaces vanish, so initially we may take $k_0$ to be the original field and all $\mathbf z_a$ empty. In either case, adjoin independent correction parameters at each gluing. For an interval obtained by successive gluings, take the algebraic closure of the field generated over $k_0$ by the parameters for the factors and corrections in that interval. Algebraic independence and separability allow each derivation from one factor field to extend while fixing the parameters of the other factor and the new correction parameters.

Theorem~\ref{new:coefficient-closure} now gives Jacobi-finiteness, nondegeneracy, the prescribed boundary representations and surjectivity of the coefficient map at every step.

The one-vertex corner computation in Theorem~\ref{tensor:Dynkin-closure} gives rigidity of the extracted presentations at the frozen vertices. Lemma~\ref{assoc:boundary-weights} preserves the Cartan pairings by the same Euler calculation, and Proposition~\ref{assoc:partner-grading} gives the $\tau$-exact partners and their grading. Nondegeneracy makes the sequences of Proposition~\ref{assoc:boundary-mutation} admissible, giving reachability. Theorem~\ref{assoc:presentation-crystal} now identifies the crystal at each step.

For the last assertion, the finite quivers have countably many paths. The factor potentials, boundary data, and mutations witnessing reachability use at most countably many coefficients. Choose a countable algebraically closed subfield $k_0\subset k$ containing them. The truncation test and scalar extension of the deformation space give Jacobi-finiteness and rigidity over $k_0$. The finitely many parenthesizations use only finitely many correction parameters, which can all be chosen algebraically independent over $k_0$ in $k$. Scalar extension back to $k$ preserves the boundary representations and commutes with each finite sequence of mutations.
\end{proof}

\begin{proof}[Nondegeneracy of the potentials in Theorem~\ref{thm:qp-realization}]
Suppose $k$ is uncountable. For each factor, use the independent coefficients $t_c$ of cyclic paths from Lemma~\ref{lem:qp-factor-realization}, and let $d$ be the dimension of the corresponding formal Jacobian algebra. Take $n\ge d+1$ large enough to include all coefficients used in the mutation conditions for the chosen sink and source sequences. Truncate above degree $n$ and keep the coefficients through degree $n$ independent. The polynomial potential has the same boundary data and satisfies $\mathfrak m^d=0$ by~\eqref{eq:jacobian-truncation}. The deformation space is spanned by the classes of cycles of positive length less than $d$, and each is the derivative with respect to its coefficient. Thus the coefficient map is surjective.

An uncountable algebraically closed field of characteristic zero has infinite transcendence degree over $\overline{\mathbb Q}$. Choose in $k$ algebraically independent parameters for both factors and for the affine corrections. The rank and mutation conditions used over $\mathbb C$ are defined over $\overline{\mathbb Q}$, and the Jacobian algebras and deformation spaces commute with scalar extension as in Corollary~\ref{new:affine-iteration}. Theorem~\ref{new:coefficient-closure} gives the Jacobi-finite nondegenerate $\tau$-amalgamation with the prescribed boundaries. Lemma~\ref{lem:coefficient-mutation} gives nondegeneracy for each factor. All three potentials are polynomial, since the attachment and matching terms use finite path representatives.
\end{proof}

\section{Complementary characters and algebraic tensor factorization}\label{assoc:algebraic-section}

\subsection{Exchange relations for complementary characters}
\label{sec:complementary-exchanges}

We work over $\mathbb C$. The complementary characters satisfy the exchange relations of the right factor in both finite and affine type. In finite type we identify the resulting substitution with algebraic tensor factorization by comparing raising derivations in sink charts and lowering derivations in source charts.

For $w\in V_2$, let $\mathbf d_w=D(w,*)$ be the row of $D$ indexed by $w$. We call the minimal left approximation $Q_w=h_w$ the \emph{complementary presentation} at $w$. By Proposition~\ref{prop:matched-seam-projective} it has $\mu$-supported weight
\[ q_w=(\mathbf d_w,-\mathbf e_w)=\Phi_{\rm pres}^{-1}(0,-\mathbf e_w). \]
We call $\psi_w=X_{-q_w}$ its \emph{complementary character}, using the generic character defined by quotient quiver Grassmannians in Section~\ref{geom:orthogonal}. Since $Q_w$ is rigid, its orbit is open and its character is generic.

We record why the exponents of frozen variables in the quotient character formula are nonnegative. Let $N$ be a quotient of dimension $\mathbf e$ of the cokernel $M$ of a $\mu$-supported presentation of weight $q$. At a frozen vertex $v$, write $M_{\rm out}$ and $M_{\rm in}$ for the direct sums of the spaces at the targets of outgoing arrows and the sources of incoming arrows, counting arrows separately. The potential gives $\gamma_v^M:M_{\rm out}\to M_{\rm in}$ by cutting consecutive arrow pairs through $v$. Since $M(v)=0$, the projective multiplicity formula gives $-q(v)\geq\dim\operatorname{coker}\gamma_v^M$~\cite[(1.3)]{FeiI}. The quotient map induces a surjection on these cokernels, whence
\[ \mathbf e B(*,v)=\dim N_{\rm in}-\dim N_{\rm out}\leq\dim\operatorname{coker}\gamma_v^N\leq -q(v). \]
Thus the exponent $-q(v)-\mathbf e B(*,v)$ is nonnegative.

We consider sequences of mutations in $U_1\sqcup U_2$ admissible in the factors and in the $\tau$-amalgamation. We require the boundary identifications and the bijection on $\mu$-supported weights in each chart along the sequence.

Let $\Gamma$ be the completed Ginzburg differential graded algebra of the full glued QP, including the frozen vertices. Its \emph{cluster category} is the Verdier quotient $\mathcal C=\operatorname{per}\Gamma/\mathcal D_{\rm fd}\Gamma$ of the perfect derived category by the objects with finite-dimensional total cohomology. By Jacobi-finiteness, $\mathcal C$ is Hom-finite and $2$-Calabi--Yau, and the image $\overline\Gamma$ of $\Gamma$ is cluster-tilting~\cite[Theorem~7.21]{KellerYang}. Write $\overline\Gamma_v$ for the image of $\Gamma_v=e_v\Gamma$.

We may use ordinary differential graded modules for the Morita equivalence below. Indeed, forgetting the topology on pseudocompact modules identifies the two perfect categories. It preserves the morphisms between shifts of the free module, computed by $H^*(\Gamma)$ in both categories, and these shifts generate the perfect categories as thick subcategories. The equivalence identifies the subcategories $\mathcal D_{\rm fd}\Gamma$ as well. By truncation they are generated by finite-dimensional modules over $H^0(\Gamma)=\mathcal J$, which are continuous since $\mathcal J$ is finite dimensional~\cite[Proposition~7.14]{KellerYang}.

Set $T_{\rm L}=\bigoplus_{u\in V_1}\overline\Gamma_u$, and write $\operatorname{add}T_{\rm L}$ for the direct summands of its finite direct sums. The map $h_w$ induces a left $\operatorname{add}T_{\rm L}$-approximation of $\overline\Gamma_w$. Let $C_w$ be its cone. The negative completion gives a cluster-tilting object $\mathcal T=T_{\rm L}\oplus\bigoplus_{w\in V_2}C_w$~\cite[\S6]{FeiProj}. We write $\Lambda=\operatorname{End}_{\mathcal C}(\mathcal T)$.

\begin{lemma}\label{alg:completion-simples}
Write $S_v$ for the simple $\mathcal J$-module at $v$. For $u\in V_1\setminus S$, set $N_u=S_u$. For $s_i\in S$, let $N_{s_i}$ be the extension by zero of the projective $G_i$ at $s_i$ in the one-vertex extension of the right factor on $\{s_i\}\sqcup V_2$ (Proposition~\ref{geom:inventory}).

There is a bounded $t$-structure on $\mathcal D_{\rm fd}\Gamma$ whose heart is equivalent to the category of finite-dimensional right $\Lambda$-modules. The simple objects corresponding to the summands $\overline\Gamma_u$ and $C_w$ of $\mathcal T$ are $N_u$ and $S_w[1]$, respectively.
\end{lemma}

\begin{proof}
Since $H^0(\Gamma)=\mathcal J$, the map $h_w$ lifts to $\Gamma_w\to\bigoplus_{i\in J}\Gamma_{s_i}^{D(w,s_i)}$. Let $\widetilde C_w$ be its cone and set $\widetilde{\mathcal T}=(\bigoplus_{u\in V_1}\Gamma_u)\oplus\bigoplus_{w\in V_2}\widetilde C_w$. The cone triangles recover the right vertex projectives, so $\widetilde{\mathcal T}$ generates $\operatorname{per}\Gamma$. Extension of scalars along $\Gamma\to\mathcal J$ sends $\widetilde{\mathcal T}$ to $P_{\rm L}\oplus H$, the rigid negative completion from Proposition~\ref{geom:projections}~\cite[Equation~(5.2)]{GeomDF}.

Write $X_{\mathcal J}$ for extension of scalars along $\Gamma\to\mathcal J$. Let $X,Y$ be summands of $\widetilde{\mathcal T}$, viewing each left projective as the cone of the map from zero. Apply $\operatorname{Hom}(P,-)$ to the cone triangle for $Y$, with $P$ any vertex projective. Since $\Gamma$ is concentrated in nonpositive degrees, $\operatorname{Hom}(P,Y[n])=0$ for $n>0$. In degree zero, $\operatorname{Hom}(P,Y)$ and $\operatorname{Hom}(P_{\mathcal J},Y_{\mathcal J})$ are cokernels of the same map, using $H^0(\Gamma)=\mathcal J$. Applying $\operatorname{Hom}(-,Y[n])$ to the cone triangle for $X$ now gives $\operatorname{Hom}(X,Y[n])=0$ for $n>1$ and $\operatorname{Hom}(X,Y[1])\simeq\operatorname{Hom}(X_{\mathcal J},Y_{\mathcal J}[1])$, with Hom taken in the respective perfect categories. The latter space vanishes by rigidity.

The quotient functor $\operatorname{per}\Gamma\to\mathcal C$ is fully faithful on cones of maps between objects of $\operatorname{add}\Gamma$~\cite[Propositions~4.2 and~7.14(c)]{KellerYang}. Thus the differential graded endomorphism algebra of $\widetilde{\mathcal T}$ has zeroth cohomology $\Lambda$ and, by the preceding calculation, no positive cohomology. We replace it by its quasi-isomorphic nonpositive truncation. Derived Morita equivalence~\cite[\S8.2]{KellerDG} restricts to the categories of objects with finite-dimensional total cohomology, since $\Gamma$ and $\widetilde{\mathcal T}$ generate the same thick subcategory. Transporting the standard $t$-structure of the truncation gives a bounded $t$-structure on $\mathcal D_{\rm fd}\Gamma$ with heart equivalent to the finite-dimensional right $\Lambda$-modules.

For a $\mathcal J$-module $N$ in degree zero, the derived Hom from $\widetilde C_w$ is the complex $\operatorname{Hom}_{\mathcal J}(R_w,N)\to N(w)$ in degrees zero and one. If $N=N_u$, its differential is an isomorphism by~\eqref{geom:eval}. The derived Hom from the left projectives is then concentrated in degree zero, with a one-dimensional space at $\Gamma_u$ and zero at the other summands. If $N=S_{w'}$, both the left projectives and $R_w$ give zero, leaving one-dimensional cohomology in degree one at $\widetilde C_{w'}$. The shift $S_{w'}[1]$ moves this cohomology to degree zero. Thus the stated objects correspond to the simples of $\Lambda$.
\end{proof}

\begin{lemma}\label{alg:completion-arrows}
The full subquiver of the Gabriel quiver of $\Lambda$ on the summands $C_w$, $w\in V_2$, is the quiver of the right factor. If $k\in U_2$ and $u\in V_1$, there are no arrows in either direction between $C_k$ and $\overline\Gamma_u$.
\end{lemma}

\begin{proof}
We compute arrows using first extensions between the simples of the transported heart. For $S_w[1]$ and $S_{w'}[1]$, shifting both objects by $[-1]$ identifies this space with $\operatorname{Ext}^1_{\mathcal J}(S_w,S_{w'})$. Its dimension is the number of arrows $w\to w'$ in the right factor, including arrows incident with frozen vertices.

The extensions from $S_k[1]$ to $N_u$ form $\operatorname{Hom}_{\mathcal J}(S_k,N_u)$. In the reverse direction, $3$-Calabi--Yau duality gives the dual of $\operatorname{Ext}_{\mathcal J}^1(S_k,N_u)$~\cite[Theorem~7.17]{KellerYang}. We show that both spaces vanish.

If $u\notin S$, the two spaces vanish because $S_k$ and $N_u=S_u$ are distinct simples and no arrow joins them. For $u=s_i$, we use the exact sequence
\[ 0\longrightarrow G_i\longrightarrow\widehat D_i\longrightarrow E_{1,i_1}^*/S_{s_i}\longrightarrow 0. \]
Indeed, the restriction of $\widehat D_i$ to the full subquiver on $\{s_i\}\sqcup V_2$ is $G_i$ by Proposition~\ref{geom:inventory}. The arrows of the left factor leaving $s_i$ kill the socle $S_{s_i}\subseteq E_{1,i_1}^*$, and the new arrows between original left frozen vertices act by zero. Extending $G_i$ by zero thus gives a subrepresentation of $\widehat D_i$. Its quotient is $E_{1,i_1}^*/S_{s_i}$, extended by zero on $V_2$.

The socle of $\widehat D_i$ lies at the frozen partner $\sigma_2(i_2)$, so $\operatorname{Hom}_{\mathcal J}(S_k,\widehat D_i)=0$. The quotient $E_{1,i_1}^*/S_{s_i}$ vanishes on $V_2$, giving $\operatorname{Hom}_{\mathcal J}(S_k,E_{1,i_1}^*/S_{s_i})=0$. Any extension of $S_k$ by $\widehat D_i$ is supported on the mutable vertices and $\sigma_2(i_2)$. On this restriction $\widehat D_i$ is injective, so the extension splits. The long exact sequence gives both vanishings for $N_{s_i}$.
\end{proof}

For a mutation at $k\in U_2$, let $b_{2,kw}$ be the entry of the right exchange matrix in row $k$ and column $w$. Write $\psi'_w$ for the complementary character in the mutated chart.

\begin{theorem}\label{alg:complementary-exchange}
For nonnegative integers $a_w$, the character of $\bigoplus_{w\in V_2}Q_w^{\oplus a_w}$ is $\prod_{w\in V_2}\psi_w^{a_w}$. Under an admissible mutation at $k\in U_2$, the complementary characters satisfy $\psi'_w=\psi_w$ for $w\ne k$ and
\begin{equation}\label{alg:eq-complement-exchange}
 \psi_k\psi_k'
 =\prod_{w\in V_2}\psi_w^{[b_{2,kw}]_+}
  +\prod_{w\in V_2}\psi_w^{[-b_{2,kw}]_+}.
\end{equation}
The frozen exponents are exactly those in the exchange relation of the right factor. An admissible mutation at a vertex of $U_1$ leaves every $\psi_w$ unchanged as a rational function. These formulas hold at every stage of the specified sequences, in both finite and affine Cartan type.
\end{theorem}

\begin{proof}
We use Palu's cluster character for $\overline\Gamma$, normalized by $X^{\rm Pal}(\overline\Gamma_w[1])=z_w$, where $z_w$ is the glued chart variable. The approximation triangle gives $C_w$ index $q_w$ and identifies $\operatorname{Hom}_{\mathcal C}(\overline\Gamma,C_w)$ with $M=\operatorname{coker}h_w$. Its coindex is $q_w+(\dim M)B$~\cite[\S2.2]{PaluChar}. A submodule with quotient dimension $\mathbf e$ therefore contributes exponent $-q_w-(\dim M)B+(\dim M-\mathbf e)B=-q_w-\mathbf eB$. This is the quotient character formula, so $X^{\rm Pal}(C_w)=\psi_w$. Every direct sum of the $Q_w$ is rigid, since they belong to the negative complement of $P_{\rm L}$. Palu's multiplicativity gives its generic character as the stated product.

For an admissible mutation at $k\in U_2$, write $C'_w$ for the cones of the left approximations in the mutated chart, viewed in $\mathcal C$ by the Keller--Yang equivalence. This equivalence identifies the new canonical cluster-tilting object with the mutation of $\overline\Gamma$ at $\overline\Gamma_k$~\cite[Theorem~7.23]{KellerYang}. In the Calabi--Yau reduction by $\operatorname{add}T_{\rm L}$, the left approximation triangles identify the images of $C_w$ and $C'_w$ with the suspensions of the corresponding canonical summands. Suspension preserves exchange triangles, so the cluster-tilting correspondence for the reduction gives $C'_w\simeq C_w$ for $w\ne k$ and identifies $C'_k$ as the summand replacing $C_k$ in the mutation of $\mathcal T$~\cite[Theorems~4.7 and~4.9]{IyamaYoshino}.

Lemma~\ref{alg:completion-arrows} gives the middle terms of the exchange triangles for $C_k$ and $C'_k$, namely
\[ \bigoplus_{w\in V_2}C_w^{[b_{2,kw}]_+}\qquad\text{and}\qquad\bigoplus_{w\in V_2}C_w^{[-b_{2,kw}]_+}, \]
in either order. Apply $\operatorname{Hom}_{\mathcal C}(C_k,-)$ to the triangle in which the middle term maps to $C_k$ by a right approximation. The space $\operatorname{Ext}^1_{\mathcal C}(C_k,C'_k)$ identifies with the quotient of $\operatorname{End}_{\mathcal C}(C_k)$ by the maps factoring through the other summands of $\mathcal T$. There is no loop at $C_k$, so the quotient is one-dimensional. Palu's multiplication formula gives the exchange identity for the characters in the original chart~\cite[Theorem~1.4]{PaluChar}.

In the mutated chart, the same calculation with the approximation triangle gives $\psi'_w$ as the Palu character of $C'_w$ for every $w\in V_2$. Apply Plamondon's substitution formula to $C'_w[-1]$ to match the Palu normalization used here~\cite[Corollary~4.14]{PlamondonCC}. Writing the same algebra in Plamondon's right-to-left path convention reverses the arrow notation and interchanges the two exchange monomials. The substitution therefore identifies $X^{\rm Pal}(C'_w)$ with $\psi'_w$ in the common field. This proves~\eqref{alg:eq-complement-exchange}, and $C'_w\simeq C_w$ for $w\ne k$ gives $\psi'_w=\psi_w$.

A mutation at a vertex of $U_1$ leaves $D$ unchanged. The coordinate of $q_w$ there is zero, so weight mutation fixes $q_w$. Mutation covariance of the generic character gives the assertion for $\psi_w$~\cite[Lemma~7.6]{FeiI}.

It remains to justify repeating the argument after mutation. Deleting $S$ still separates $V_1\setminus S$ from $V_2$. In the quotient computing the multiplicities of the minimal approximation in Proposition~\ref{geom:projections}, every path from $s_i$ that visits another left vertex vanishes. We may thus restrict to $\{s_i\}\sqcup V_2$. The corner at $s_i$ remains scalar under the right mutations~\cite[Corollary~6.6]{DWZPotentials}, so paths returning to $s_i$ also vanish. Proposition~\ref{assoc:boundary-mutation} identifies the surviving path spaces with the spaces of the mutated $D_i$ and gives the description of $\widehat D_i$ used in Lemma~\ref{alg:completion-arrows}. This recovers~\eqref{geom:eval} and both lemmas in every chart along the sequence.
\end{proof}

\subsubsection*{Raising derivations}
Fix $i\in J$ and set $t=i_2$. Proposition~\ref{geom:inventory} gives the boundary extension with submodule $E_{1,i_1}$, supported on $V_1$, and quotient $E_{2,t}$, supported on $V_2$.

The Hom complex of $h_w$ with target $T_i$ evaluates paths from the selected left vertices to $w$. These paths act by zero because their initial spaces lie in the submodule $E_{1,i_1}$ supported on $V_1$. The boundary quotient therefore identifies the cokernel with $E_{2,t}(w)$, giving $\mathsf E(Q_w,T_i)\simeq E_{2,t}(w)$. The same identification holds in every chart covered by Theorem~\ref{alg:complementary-exchange}.

Assume that a right mutation sequence takes $E_{2,t}$ to $S_t$ and lifts to a sequence satisfying the hypotheses of Theorem~\ref{alg:complementary-exchange}. Assume also that $T_i$ is reachable in the $\tau$-amalgamation, with an admissible auxiliary mutation at $t$ taking the resulting simple to the negative simple. The sequence for $T_i$ may use selected left vertices, as in Proposition~\ref{assoc:boundary-mutation}. We leave the left factor chart arbitrary.

In the right chart where $E_{2,t}=S_t$, let $p_w$ be the number of arrows $w\to t$ and set $p=(p_w)_{w\in V_2}$. Every $w$ with $p_w>0$ is mutable~\cite[Lemma~4.19]{FeiI}. The right raising derivation $R_i^{(2)}$ sends the variable at $t$ to the incoming monomial with exponent vector $p$, and kills all other right variables~\cite[Proposition~8.1]{FeiI}. Write $Z_i$ for the raising derivation at $t$ in the $\tau$-amalgamation.

\begin{lemma}\label{lem:raising-complement}
Under these reachability hypotheses, the complementary characters in this chart satisfy
\begin{equation}\label{eq:raising-right-complement}
 Z_i\psi_w=0\quad(w\ne t),\qquad Z_i\psi_t=\prod_{w\in V_2}\psi_w^{p_w}.
\end{equation}
\end{lemma}
\begin{proof}
The upper string length of $q_w$ is $\mathsf e(Q_w,T_i)=\delta_{wt}$. For $w=t$, the quotient $T_i\to S_t$ induces an isomorphism on $\mathsf E(Q_t,-)$, since both spaces identify with the space at $t$. Auslander--Reiten duality then shows that every nonzero map $T_i\to\tau Q_t$ factors through $S_t$ and has image $S_t$. Both presentations are rigid, so the generic rank vector is $\mathbf e_t$. The raising formula gives $r_i(q_t)=q_t+\delta(T_i)+B^{\rm pres}(t,-)$~\cite[Definition~3.3]{FeiI}.

By Lemma~\ref{assoc:boundary-weights} and Proposition~\ref{assoc:boundary-mutation}, the right part of this increment is $\delta(S_t)+B^2(t,-)=\check\delta(S_t)=\mathbf e_t-p$. Its left part after the shear can be nonzero only at selected vertices. At $s_j$, the term $-\delta(D_j)(t)$ cancels the shear contribution $\check\delta(S_t)\cdot\dim D_j$ by~\eqref{eq:sink-seam-euler}. Thus $\Phi_{\rm pres}(q_w)=(0,-\mathbf e_w)$ gives $r_i(q_t)=\sum_w p_wq_w$. It remains to apply the character formula for strings of length zero or one~\cite[Lemma~8.5]{FeiI} and multiplicativity in Theorem~\ref{alg:complementary-exchange}.

To see why the stated admissible sequences suffice for the character formula, transport to a chart where $T_i=S_t$. As in the proof of~\cite[Lemma~8.5]{FeiI}, the exponent of the frozen variable at $t$ for a quotient of dimension $\mathbf e$ is the string length minus $\sum_{u\to t}\mathbf e(u)$. It is nonnegative by the calculation above. For length zero differentiation therefore gives zero. For length one, only quotients vanishing at all incoming neighbors contribute to the derivative. These are precisely the terms of the raised character. Indeed, the surjection to a general raised cokernel in~\cite[Theorem~3.7 and Lemma~5.5]{FeiI} has kernel generated at those neighbors, so such quotients factor uniquely through it. Conversely, every quotient of the raised cokernel vanishes there by the length-zero calculation. Mutation covariance~\cite[Lemma~7.6]{FeiI} transports the identity back.
\end{proof}

Fix a paired chart with glued variables $\mathbf x=(x_u)_{u\in V_1}$ and $\mathbf y=(y_w)_{w\in V_2}$. Let $K=\mathbb C(\mathbf x)$. Under the shear the right factor variables are
\[ Y_w=\mathbf x^{-\mathbf d_w}y_w\qquad(w\in V_2). \]
They are algebraically independent over $K$, so $Y_w\mapsto\psi_w$ defines a $K$-algebra homomorphism $\Theta$ on $K[Y_w:w\in V_2]$. In the right chart optimized at $t$, equation~\eqref{eq:raising-right-complement} gives $Z_i\Theta(Y_w)=\Theta(R_i^{(2)}Y_w)$.

To transport this identity we check the exchange of the $Y_w$. For a right mutation at $k$, put $A_\pm=\sum_{w\in V_2}[\pm b_{2,kw}]_+\mathbf d_w$. The glued row at $k$ restricts to $A_--A_+$ on $V_1$ by Lemma~\ref{geom:rows} and mutation covariance. Tropical mutation of each dual boundary dimension vector gives $\mathbf d_k+\mathbf d'_k=\max(A_+,A_-)$ componentwise~\cite[Lemma~7.9, applied to the opposite quiver]{FeiI}. After substituting $y_w=\mathbf x^{\mathbf d_w}Y_w$ in the glued exchange, both terms have the same left exponent, since
\[ A_+ + [A_--A_+]_+=A_- + [A_+-A_-]_+=\mathbf d_k+\mathbf d'_k. \]
Cancelling this monomial gives precisely~\eqref{alg:eq-complement-exchange} with $Y$ in place of $\psi$ (cf.~\cite[Lemma~2.1]{TensorFiltered}).

Consequently, whenever $\Theta$ extends to a field embedding, these substitutions agree across admissible right mutations. The quotient rule then transports the derivation identity between the charts. One sufficient condition for injectivity is a linear form positive on every mutable exchange row. The zero quotient then contributes the unique leading monomial $Y_w$ to $\psi_w$. Distinct monomials in $\mathbf x,\mathbf Y$ retain distinct leading exponents, so clearing denominators in $K$ proves injectivity. In finite selected Cartan type we can dispense with this positivity condition.

\subsection{Comparison with the algebraic tensor factorization map}\label{sec:finite-comparison}

Assume that $C_J$ has finite type. We grade a glued monomial by the coroot weight of the right component of its exponent after the shear. This is the negative of the grading on presentation weights from Section~\ref{sec:iteration-boundary-mutation}, since the initial exponent of $X_{-q}$ is $-q$. By Lemma~\ref{geom:rows}, an exchange row at a vertex of $U_1\sqcup U_2$ has right weight zero. The row at $s_i$ has right component $-\check\epsilon_{2,i}$ after the shear, and therefore has right weight $\alpha_i$.

The cokernel $M_w$ of $h_w$ is generated at selected left vertices. Every nonzero quotient therefore has dimension $\mathbf e$ with $\mathbf e(s_i)>0$ for some $i$. Its character term has right weight lower than that of $Y_w$ by $\sum_i\mathbf e(s_i)\alpha_i$. Let $H=2\rho^\vee$ be the sum of the positive coroots. Since $\alpha_i(H)=2$, the component of largest right $H$-degree in $\psi_w$ is exactly $Y_w$. The same assertion holds for monomials, with distinct monomials giving distinct leading terms. Thus $\Theta$ extends to a $K$-field embedding and preserves leading right $H$-components.

We compare $\Theta$ with the algebraic tensor factorization map $P_J$ in two settings.
\begin{enumerate}
\item Assume the seed comparison of Section~\ref{sec:qp-realizations} and the hypotheses of~\cite[Theorem~3.3]{TensorFiltered}. For each $i\in J$ assume the two reachability conditions of Lemma~\ref{lem:raising-complement}.
\item Take a binary gluing in Corollary~\ref{tensor:iterated-ranks}, with $J=I$ and $P_J=P$ in its proof. Theorem~\ref{tensor:Dynkin-closure} and Proposition~\ref{assoc:boundary-mutation} give the required reachability and admissibility.
\end{enumerate}

\begin{theorem}\label{prop:complementary-comparison}
In either setting, $\Theta=P_J$ on the product field. Thus substituting complementary characters for the right variables identifies the tensor product of the factor upper cluster algebras with the glued upper cluster algebra. In the first setting it also identifies the tensor product of the regular middle algebras with the glued regular middle algebra.
\end{theorem}

\begin{proof}
We may assume $J\ne\varnothing$, since otherwise both maps are the identity. Let $R_i^{(1)}$ denote the left raising derivation and $h_i^{(2)}$ the right simple coroot derivation. Set $\partial_i=R_i^{(1)}+R_i^{(2)}$ and $b_i=R_i^{(1)}(x_{s_i})/x_{s_i}\in K$. By~\cite[Proposition~3.1 and Theorem~3.3]{TensorFiltered} in the first case and by the proof of Corollary~\ref{tensor:iterated-ranks} in the second,
\[ Z_i=\partial_i-b_i h_i^{(2)},\qquad Z_i P_J=P_J\partial_i. \]
We likewise have $Z_i\Theta=\Theta\partial_i$. On the right variables this follows by transporting Lemma~\ref{lem:raising-complement} by the exchange relations, and on $K$ it follows from $Z_i|_K=R_i^{(1)}$.

For each $i$ we need just one right source chart at the partner $f_i=\sigma_2(i_2)$. By the reachability hypothesis on dual boundary representations, an admissible sequence takes $E_{2,f_i}^*$ to $S_{f_i}$. It lifts to the glued QP by Lemma~\ref{assoc:local-admissibility}, since deleting $S$ separates the right factor from the remaining left vertices. Proposition~\ref{assoc:boundary-mutation} and mutation invariance of $\mu$-support~\cite[Lemma~4.12]{FeiI} preserve the boundary identifications and the weight bijection. Thus Theorem~\ref{alg:complementary-exchange} applies along the sequence.

Write $\mathcal L_i$ for the $K$-algebra generated by the variables of this right source chart and the inverses of its mutable variables. For each chart variable $y$ we claim that both $P_J(y)$ and $\Theta(y)$ belong to $\mathcal L_i$. Indeed, $P_J$ acts by a negative unipotent group element over $K$ on the right upper cluster algebra extended to $K$. For $\Theta(y)$, the exchange relations give the complementary character in the paired chart.

The complementary presentation is rigid and its weight is $\mu$-supported by the weight bijection. Its cokernel therefore vanishes at all frozen vertices. Thus the frozen exponents are nonnegative by the calculation at the start of Section~\ref{sec:complementary-exchanges}. Substituting $y_w=\mathbf x^{\mathbf d_w}Y_w$ preserves the right frozen exponents, proving the claim.

We now compare the first coefficients at which the two substitutions differ, adapting the argument of~\cite[Proposition~B.2]{TensorFiltered}. For an indeterminate $z$, let $\sigma_z$ multiply homogeneous elements of right $H$-degree $n$ by $z^n$. For $G=\Theta,P_J$ set $G_z=\sigma_z^{-1}G\sigma_z$, extending the maps by fixing $z$. We proved above that $\Theta$ preserves leading right components. The same holds for $P_J$, since every nonconstant term of the negative unipotent action lowers the right degree. Thus $G_z$ is regular at $z=0$ with value the identity on the chart variables and hence on the whole field.

Suppose $\Theta\ne P_J$. Let $d>0$ be the least order at zero of a nonzero difference $\Theta_z(y)-(P_J)_z(y)$ among the variables of one right chart. Expanding products and quotients gives
\[ \Theta_z-(P_J)_z=z^d\Delta+O(z^{d+1}) \]
on the field, where $\Delta$ is a nonzero $K$-derivation. Since $\sigma_t^{-1}G_z\sigma_t=G_{zt}$, it has degree $-d$. Conjugating the two intertwining identities by $\sigma_z$ replaces $R_i^{(2)}$ by $z^{-2}R_i^{(2)}$ and leaves $R_i^{(1)}$ and $b_i h_i^{(2)}$ unchanged. Subtracting and comparing coefficients of $z^{d-2}$ gives $[R_i^{(2)},\Delta]=0$.

For each variable $y$ of the $i$th source chart, $\Delta(y)$ is the component of $\Theta(y)-P_J(y)$ of degree $\deg_H y-d$. It belongs to $\mathcal L_i$ by the claim, so the Leibniz rule gives $\Delta(\mathcal L_i)\subseteq\mathcal L_i$. Writing $Y_{f_i}$ for the partner variable and $M_{f_i}^\star$ for the right source monomial in this chart, the simple lowering derivation is $F_i^{(2)}=M_{f_i}^\star\partial/\partial Y_{f_i}$. It is locally nilpotent on $\mathcal L_i$, since $Y_{f_i}$ is frozen and $M_{f_i}^\star$ is independent of it. Consequently $(\operatorname{ad}F_i^{(2)})^m\Delta=0$ on the field for $m$ sufficiently large. Indeed, writing $F=F_i^{(2)}$, on each of the finitely many generators $y$ we have
\[ \bigl((\operatorname{ad}F)^m\Delta\bigr)(y)=\sum_{j=0}^m(-1)^j\binom mj F^{m-j}\bigl(\Delta(F^j y)\bigr). \]
Only finitely many $F^j y$ are nonzero, and sufficiently high powers of $F$ kill each of their images under $\Delta$.

Decompose $\Delta$ into right weight components by decomposing its values on the homogeneous variables of any one source chart. This gives a finite sum of $K$-derivations, since these values are Laurent polynomials. Each nonzero component $\Delta_\lambda$ has $\lambda(H)=-d$. The commutators with the simple raising and lowering derivations shift weights by $\alpha_i$ and $-\alpha_i$, respectively, so $[R_i^{(2)},\Delta_\lambda]=0$ and the iterated commutators with $F_i^{(2)}$ eventually vanish. For each $i$, let $n$ be the largest integer with $(\operatorname{ad}F_i^{(2)})^n\Delta_\lambda\ne0$. Applying $\operatorname{ad}R_i^{(2)}$ to the next iterate gives, by the $\mathfrak{sl}_2$ relations,
\[ 0=(n+1)\bigl(\lambda(h_i)-n\bigr)(\operatorname{ad}F_i^{(2)})^n\Delta_\lambda, \]
where $h_i$ is the simple coroot. Thus $\lambda$ is dominant and $\lambda(H)\geq0$, a contradiction. This proves $\Theta=P_J$. The algebra assertions follow from~\cite[Theorem~3.3]{TensorFiltered} and Corollary~\ref{tensor:iterated-ranks}, respectively.
\end{proof}

In particular, the first case applies in finite selected Cartan type to the nondegenerate realizations over $\mathbb C$ of Theorem~\ref{thm:qp-realization}. Lemma~\ref{lem:qp-factor-realization} and Proposition~\ref{assoc:boundary-mutation} give the required reachability.

\Needspace{10\baselineskip}
\section{Examples}\label{sec:examples}

\subsection{Chains of \texorpdfstring{$\mathrm{SL}_3/U$}{SL3/U}}\label{assoc:SL3-chain-section}

\subsubsection{Interval potentials and perpendicular algebras}

Let $X=\mathrm{SL}_3/U$, where $U$ is the upper unitriangular subgroup. We give explicit potentials for chains of copies of this base affine space.

Factor $j$ has arrows $a_j,r_j\to b_j\to c_j,p_j$, mutable vertex $b_j$, and zero potential. We select $r_j,c_j$. They have Cartan matrix of type $A_2$ and $\tau$-exact partners $a_j,p_j$, respectively~\cite[\S7.1]{TensorFiltered}. We denote a path by its successive vertices, in the order of traversal.

For an interval $[a,b]$, take all factor arrows and, for each $a\leq j<b$, add
\[ r_j\to a_{j+1},\quad b_{j+1}\to r_j,\quad c_j\to b_{j+1},\quad c_{j+1}\to c_j,\quad p_j\to r_j. \]
Call the resulting quiver $Q_{[a,b]}$. Its frozen vertices are $\{a_j,p_j:a\le j\le b\}\sqcup\{r_b,c_b\}$, and its selected pair is $(r_b,c_b)$. We use the potential
\begin{equation}\label{last:chain-potential}
 W_{[a,b]}=\sum_{j=a}^{b-1}
 \bigl(r_ja_{j+1}b_{j+1}r_j+c_jb_{j+1}c_{j+1}c_j
       -r_jb_jc_jb_{j+1}r_j+p_jr_jb_jp_j\bigr).
\end{equation}

Figure~\ref{fig:two-flag-qp} shows the quiver and the four cycles for $[a,b]=[1,2]$. At every cut we use the primitive paths and matching coefficients in~\eqref{last:chain-potential}.

\begin{proposition}
\label{last:SL3-associativity}
For $a\le b<c$, the $\tau$-amalgamation of $(Q_{[a,b]},W_{[a,b]})$ and $(Q_{[b+1,c]},W_{[b+1,c]})$ is the Jacobi-finite rigid QP $(Q_{[a,c]},W_{[a,c]})$. Thus all parenthesizations of the ordered factors give the same QP on the indicated vertices. The $\tau$-exact partners of $r_c,c_c$ are $a_a,p_a$, respectively.
\end{proposition}
\begin{proof}
We induct on the number of factors. A single factor is acyclic with rigid zero potential. Its mutable algebra is $k$, and each extracted presentation is a single projective in degree zero or minus one. Mutation at $b_j$ reverses the arrows, so the two charts supply sink and source charts for every frozen vertex. Thus Theorem~\ref{tensor:Dynkin-closure} applies.

For the inductive step, split $[a,c]$ after $b$ and set $t=b+1$. By induction, both shorter intervals have the stated QPs.

The selected boundary weights on the left are those of factor $b$, extended by zero, by Lemma~\ref{assoc:boundary-propagation}. Lemma~\ref{assoc:primitive-from-primal} then gives exactly two nonzero primitive path spaces starting at selected vertices. Both have dimension one, with source $r_b$ and respective targets $c_b$ and $p_b$. The paths $r_bb_bc_b$ and $r_bb_bp_b$ give bases, since deletion of the earlier factors takes them to nonzero primitive classes in factor $b$.

On the right, the selected partners are $a_t,p_t$, by induction and Proposition~\ref{assoc:partner-grading}. They are unselected in factor $t$. Lemma~\ref{assoc:boundary-propagation} therefore identifies their dual boundary representations and projective weights with those of factor $t$, extended by zero to the later factors.

These representations are $S_{a_t}$ and the representation on $b_t\to p_t$ with one-dimensional spaces and a nonzero map. The kernel of the projective cover of $S_{a_t}$ is generated by $a_t b_t$. For the second representation the kernel is generated by $b_t c_t$. Indeed, if $t<c$, the derivative at $r_t b_t$ gives
\[ b_t p_t r_t=b_t c_t b_{t+1}r_t, \]
so every continuation of $b_t p_t$ lies in the submodule generated by $b_t c_t$. If $t=c$, then $p_t$ is a sink. Thus the two minimal projective presentations have weights $\mathbf e_{a_t}-\mathbf e_{b_t}$ and $\mathbf e_{b_t}-\mathbf e_{c_t}$.

The attachments give the two triangle terms through $r_b$ and $c_b$. Before matching, $c_bb_tr_b$ is a primitive right path from $c_b$ to $r_b$. Its quadratic class is nonzero because no attachment cycle visits both selected vertices and no arrow joins them. Matching it with $r_bb_bc_b$ gives the negative quadrilateral term. The remaining primitive path $r_bb_bp_b$ gives the arrow $p_b\to r_b$ and the last triangle term. These are exactly the terms added to $W_{[a,b]}+W_{[b+1,c]}$ in~\eqref{last:chain-potential}. Theorem~\ref{tensor:Dynkin-closure} gives Jacobi-finiteness and rigidity. The left partners $a_a,p_a$ are unselected, so Proposition~\ref{assoc:partner-grading} makes them the partners of $r_c,c_c$.
\end{proof}

Negating presentation weights identifies the shear with the tropical tensor factorization map for the interval seeds. For the substitutions on two flags see~\cite[\S7.1]{TensorFiltered}. Their iteration is independent of parenthesization by~\cite[Theorems~5.3 and~5.6]{TensorFiltered}.

\begin{corollary}
\label{last:chain-left-recovery}
At the split $[a,b]\mid[b+1,c]$, the left perpendicular category of Proposition~\ref{geom:projections} is the module category of the Jacobian algebra obtained by adding $p_b\to r_b$ to $Q_{[a,b]}$ and taking the potential $W_{[a,b]}+p_b r_b b_b p_b$.
\end{corollary}
\begin{proof}
The evaluations in~\eqref{geom:eval} force all right spaces to vanish except those at $a_{b+1},b_{b+1},p_{b+1}$. Write $x:r_b\to a_{b+1}$, $z:c_b\to b_{b+1}$, and $\ell:b_{b+1}\to p_{b+1}$. Evaluation along $x,z,z\ell$ is invertible. We identify the corresponding spaces so that $x,z,\ell$ act by identities. Every derivative of $W_{[b+1,c]}$ passes through a zero space and therefore acts by zero.

Let $h:a_{b+1}\to b_{b+1}$, $y:b_{b+1}\to r_b$, and $p=r_bb_bc_b$. The derivative at $h$ is $yx$, so $y=0$. The derivative at $y$ is $xh-pz$, so the map of $h$ equals that of $p$ under our identifications. All other derivatives of $xhy-pzy$ contain $y$. The remaining attachment triangle passes through the zero space at $c_{b+1}$. The relations left over are exactly the derivatives of $W_{[a,b]}+p_br_bb_bp_b$.

Conversely, start with a module for this left Jacobian algebra. Use its space at $r_b$ for $a_{b+1}$, its space at $c_b$ for both $b_{b+1}$ and $p_{b+1}$, and zero at all other right vertices. Let $x,z,\ell$ act by identities, $y$ by zero, and $h$ by the map of $p$. This action extends to the completed path algebra because sufficiently long left paths vanish, and a return from a nonzero right space to the left passes through $y$. The same identifications extend morphisms. By~\eqref{geom:eval}, this is inverse to restriction to the left quiver together with the added arrow $p_b\to r_b$.
\end{proof}

\subsubsection{Faces of the submodule Newton polytope}\label{assoc:cut-faces}

For this cut, let $V_{\rm L},V_{\rm R}$ be the vertex sets of the two intervals, and let $\mathbf1_V$ be the vector of ones on $V$. Let $\mathcal J$ be the interval Jacobian algebra on $[a,c]$, and $A_{\rm L}$ the left algebra of Corollary~\ref{last:chain-left-recovery}. That corollary gives the inclusion $\iota_{\rm L}:\operatorname{mod}A_{\rm L}\to\operatorname{mod}\mathcal J$. We now specialize Proposition~\ref{prop:perpendicular-faces}.

\begin{corollary}\label{assoc:cut-newton}
For a $\mathcal J$-module $M$, the left and right faces associated with this cut maximize $\epsilon_{\rm L}=(\mathbf e_{r_b}+2\mathbf e_{c_b},-\mathbf1_{V_{\rm R}})$ and $\epsilon_{\rm R}=(\mathbf1_{V_{\rm L}},0)$, respectively. The kernels of the maps along $r_b\to a_{b+1}$ and $c_b\to b_{b+1}\to p_{b+1}$ generate the least submodule whose dimension vector lies on the left face. For an $A_{\rm L}$-module $N$ and a dimension vector $\mathbf d$ on $V_{\rm L}$,
\[ \operatorname{Gr}^{A_{\rm L}}_{\mathbf d}(N)\simeq\operatorname{Gr}^{\mathcal J}_{(\mathbf d,\mathbf dD^{\mathsf T})}(\iota_{\rm L}N). \]
\end{corollary}
\begin{proof}
The three evaluations in the preceding proof give $\mathbf1_{V_{\rm R}}D=\mathbf e_{r_b}+2\mathbf e_{c_b}$. Each space $\operatorname{Hom}_{\mathcal J}(\operatorname{coker}h_w,M)$ is the kernel of the corresponding path evaluation. Since $\ker M(z)\subseteq\ker M(z\ell)$, only the kernels for $x$ and $z\ell$ are needed to generate the least maximizing submodule. They both vanish when $M=\iota_{\rm L}N$. Proposition~\ref{prop:perpendicular-faces} gives the Grassmannian isomorphism.
\end{proof}

For the two flags of Figure~\ref{fig:two-flag-qp}, take the color $i$ matching $c_1$ with $c_2$ and let $M=\widehat D_i$. Its nonzero part is the chain
\[ b_1\longrightarrow c_1\longrightarrow b_2\longrightarrow p_2 \]
with one-dimensional spaces and identity maps. Its submodules are the five terminal segments, including the empty one. The two functionals take the following values.
\[
 \begin{array}{c|rrrrr}
  \text{Length} & 0 & 1 & 2 & 3 & 4\\ \hline
  \epsilon_{\rm L} & 0 & -1 & -2 & 0 & 0\\
  \epsilon_{\rm R} & 0 & 0 & 0 & 1 & 2
 \end{array}
\]
The right face is the single point $\dim M$. The left face is the triangle with vertices corresponding to $0$, the segment starting at $c_1$, and $M$ itself. Under the equivalence of Corollary~\ref{last:chain-left-recovery}, these are the three submodules of $b_1\to c_1$.

\subsubsection{Complementary characters for two flags}

For $Q_{[1,2]}$, we denote the glued variables by their vertices. The variables obtained by mutation at $b_1$ and $b_2$, respectively, are
\[ b_1'=\frac{a_1r_1+c_1p_1}{b_1},\qquad b'_2=\frac{a_2r_2c_1+c_2p_2r_1}{b_2}. \]

\begin{corollary}\label{cor:two-flag-characters}
The initial right complementary characters are $\psi_{r_2}=r_2$, $\psi_{c_2}=c_2$, and
\[
 \begin{aligned}
 \psi_{a_2}&=\frac{a_2}{r_1}+\frac{b_1'b_2}{r_1c_1}+\frac{a_1c_2}{c_1},&
 \psi_{b_2}&=\frac{b_2+b_1c_2}{c_1},&
 \psi_{p_2}&=\frac{p_2}{c_1}+\frac{b_1b'_2}{r_1c_1}+\frac{p_1r_2}{r_1}.
 \end{aligned}
\]
The remaining right cluster variable, obtained by mutation at $b_2$ in the right factor, has complementary character
\[ \psi'_{b_2}=\frac{b'_2+b_1' r_2}{r_1}. \]
Substitution of these characters for the right factor variables gives the algebraic tensor factorization map, an isomorphism from the tensor product of the factor upper cluster algebras to the upper cluster algebra of the glued seed.
\end{corollary}
\begin{proof}
The three approximations with nonzero target are represented by $r_1a_2$, $c_1b_2$, and $c_1b_2p_2$. Their cokernels are
\[
\begin{aligned}
 \operatorname{coker}h_{a_2}&=(r_1\longrightarrow b_1\longrightarrow c_1),&
 \operatorname{coker}h_{b_2}&=S_{c_1},&
 \operatorname{coker}h_{p_2}&=(c_1\longrightarrow b_2\longrightarrow r_1).
\end{aligned}
\]
Each notation means a representation with one-dimensional spaces at the listed vertices, identity maps along the indicated arrows, and all other spaces and maps zero.

For the first cokernel, killing $r_1a_2$ and using the derivatives of~\eqref{last:chain-potential} gives $r_1b_1p_1=0$ and $r_1b_1c_1b_2=r_1a_2b_2=0$. For the second, killing $c_1b_2$ leaves only the simple at $c_1$. For the third, we kill $c_1b_2p_2$, and the Jacobian relations give $c_1b_2c_2=0$, $b_2r_1a_2=0$, and $c_1b_2r_1b_1=0$. These relations eliminate every further continuation of the basis paths. Conversely, the three stated representations satisfy all Jacobian relations, so the surviving paths are linearly independent. For $w=c_2,r_2$, the approximation target is zero.

The quotients of each chain are its initial segments, including the empty segment. Each corresponding quotient Grassmannian is a point. For instance, the two quotients of $S_{c_1}$ give
\[ \psi_{b_2}=\frac{b_2}{c_1}\left(1+\frac{b_1c_2}{b_2}\right), \]
since the arrows at $c_1$ are $b_1,c_2\to c_1\to b_2$. The two longer chains each give four terms. Collecting them using $b_1'$ and $b'_2$ yields the other two formulas. By the exchange relations defining $b_1'$ and $b'_2$,
\[ \psi_{a_2}r_2+c_2\psi_{p_2}=\frac{(b_2+b_1c_2)(b'_2+b_1'r_2)}{c_1 r_1}. \]
Theorem~\ref{alg:complementary-exchange} identifies the left side with $\psi_{b_2}\psi'_{b_2}$, giving the formula for $\psi'_{b_2}$.

For a direct comparison, write $A_j,B_j,C_j,P_j,R_j$ for the independent factor coordinates and put $H_j=(A_jR_j+C_jP_j)/B_j$. By~\cite[\S7.1.2]{TensorFiltered}, $P_J^{-1}$ sends the left variables to their upper-case counterparts, takes $r_2,c_2$ to $R_2,C_2$, and satisfies
\[
 \begin{aligned}
 a_2&\longmapsto R_1A_2-H_1B_2+P_1C_2,\\
 b_2&\longmapsto C_1B_2-B_1C_2,\\
 p_2&\longmapsto C_1P_2-B_1H_2+A_1R_2 .
 \end{aligned}
\]
Using $B_jH_j=A_jR_j+C_jP_j$ in the exchange numerator gives
\[ P_J^{-1}(a_2r_2c_1+c_2p_2r_1)=(C_1B_2-B_1C_2)(R_1H_2-H_1R_2). \]
It follows that $P_J^{-1}(b'_2)=R_1H_2-H_1R_2$ and $P_J^{-1}(\psi'_{b_2})=H_2$. For the initial characters we obtain
\[ P_J^{-1}(\psi_{a_2},\psi_{b_2},\psi_{c_2},\psi_{r_2},\psi_{p_2})=(A_2,B_2,C_2,R_2,P_2). \]
Thus the character substitution agrees with $P_J$ on the right variables, and both fix the left field. The isomorphism follows from~\cite[Theorem~3.3]{TensorFiltered}.
\end{proof}

\subsection{Matching potentials}\label{sec:matching-potentials}

Let $p$ be a fixed-point-free involution of a finite color set $I$. For each orbit $b=\{v,v'\}$, take $v\to u_b\leftarrow v'$, with $v,v'$ frozen and zero potential. The two extracted presentations have cokernel $S_{u_b}$. The mutable algebra at $u_b$ is $k$, so decorated Auslander--Reiten translation exchanges this simple and its negative simple. In the numerical criterion of~\cite[Lemma~4.29]{FeiI}, the first Hom dimension is one for simples at the same mutable vertex and zero otherwise, while the second is zero. Their sum for colors $i,j$ is $\delta_{ij}+\delta_{p(i),j}$. Thus $p(i)$ is the $\tau$-exact partner of $i$, and the Cartan matrix is $2\operatorname{Id}_I$.

For two such involutions $p_1,p_2$, write $[i]_a=\{i,p_a(i)\}$. Let $L_b,R_c$ be the mutable vertices of the two factors, indexed by their orbits, and glue all colors with factor $1$ on the left. Write $s_i$ for the selected left vertex and $f_i$ for the right frozen vertex of color $i$. The glued quiver has arrows $s_i\to L_{[i]_1}$ and triangles $s_i\to f_{p_2(i)}\to R_{[i]_2}\to s_i$, with potential equal to their sum.

Every nonzero cyclic derivative is a length-two subpath of one triangle. Thus a path using $s_i\to f_{p_2(i)}$ is zero if it enters $s_i$ from $R_{[i]_2}$ or continues to $R_{[i]_2}$. Since every $L_b$ is a sink, all paths of length four vanish. Theorem~\ref{tensor:Dynkin-closure} also gives rigidity and nondegeneracy, because the factor potentials are rigid.

\begin{proposition}\label{prop:matching-qp-word}
Mutate first at all $R_c$, then at all $s_i$, and finally at all $R_c$ again, in any order within each family. The reduced quiver has arrows $s_i\to R_{[i]_2}$ and triangles $s_i\to f_i\to L_{[i]_1}\to s_i$, with potential equal to the sum of these triangles. Relabeling $f_i$ as $f_{p_1(i)}$ identifies it with the $\tau$-amalgamation in reversed factor order.
\end{proposition}
\begin{proof}
Fix an orbit $c$ of $p_2$. For $i\in c$, write $a_i:f_i\to R_c$, $b_i:R_c\to s_i$, $c_i:s_i\to f_{p_2(i)}$, and $x_i:s_i\to L_{[i]_1}$. In premutation let $[ab]$ replace the path $ab$ and let $a^*$ be the reversed arrow~\cite[\S5]{DWZPotentials}. At $R_c$ the terms containing $[a_{p_2(i)}b_i]$ are
\[ [a_{p_2(i)}b_i]\bigl(c_i+b_i^*a_{p_2(i)}^*\bigr). \]
Since $c_i$ occurs nowhere else, a change of arrows splits off this quadratic pair. Reduction leaves $\sum_{i\in c}d_i b_i^*a_i^*$, with $d_i=[a_i b_i]$.

The vertices $s_i$ are now pairwise nonadjacent. At $s_i$ the same reduction splits off the pair $[d_i b_i^*],a_i^*$ and leaves the triangle $[d_i x_i]x_i^*d_i^*$. The vertices $R_c$ are then sources, so the final mutations simply reverse their incident arrows. This gives $s_i\to R_{[i]_2}$ and the triangles $s_i\to f_i\to L_{[i]_1}\to s_i$. The $R_c$ are pairwise nonadjacent at the first and last stages, which proves independence of the order within each family. Relabeling the frozen vertices gives the reversed gluing.
\end{proof}

\appendix

\section{Duality, relative translation and the birational switch}\label{sym:subsection-relative}

There are two ways to separate the weights of a full amalgamation into factor weights. Projective presentations use the dimensions of the right dual boundary representations at the partners. Injective presentations use the dimensions of the right boundary representations themselves. We compare the two shears and lift their composition, with the factors reversed, to a birational map.

\subsection{The injective shear}\label{sec:dual-presentations}

In this subsection we glue along all frozen vertices, label both frozen sets by $I$, and assume that the glued Jacobian algebra is finite dimensional. Write $E_i^{(a)}$ and $E_i^{*,(a)}$ for the boundary and dual boundary representations of color $i$ in factor $a$. The right $\tau$-exact partners define a permutation $p_2$ of $I$, so $\tau_2^{-1}E_i^{(2)}\simeq E_{p_2(i)}^{*,(2)}$.

For the crystal comparison, assume that the left partners also define a permutation $p_1$, and that the sequences in Proposition~\ref{assoc:boundary-mutation} are admissible in the factors and in the glued QP, including the auxiliary mutations to negative simples. The partner permutation of the $\tau$-amalgamation is then $p_2\circ p_1$ by Proposition~\ref{assoc:partner-grading}.

Let $E$ be the matrix with rows indexed by $V_2$ and columns indexed by $V_1$ whose column at $s_i$ is $(\dim E_i^{(2)})^{\mathsf T}$, with zero columns elsewhere. The matrix $D$ of Theorem~\ref{geom:rsk} instead has column $(\dim E_{p_2(i)}^{*,(2)})^{\mathsf T}$ at $s_i$. For either matrix $A$, define $\Phi_A(\delta_1,\delta_2)=(\delta_1+\delta_2A,\delta_2)$. Its inverse is $(\eta_1,\eta_2)\mapsto(\eta_1-\eta_2A,\eta_2)$.

An injective weight $\check\delta$ is \emph{$\mu$-supported} if the kernel of its general injective presentation vanishes at the frozen vertices. For a module $M$, let $\operatorname{hom}(M,\check\delta)$ be the generic dimension of Hom from $M$ to this kernel. Use $Z=1,2,12$ for the two factors and the gluing, and let $\mathcal B_Z,\check{\mathcal B}_Z$ be their sets of $\mu$-supported projective and injective weights. Vector-space duality $\mathbb D$ identifies $\check{\mathcal B}_Z$ with the $\mu$-supported projective weights of the opposite QP. If $M_Z(\delta)$ is the general cokernel of weight $\delta$, and $B_Z$ is the full quiver matrix, this change of coordinates is
\[ \vee_Z:\mathcal B_Z\longrightarrow\check{\mathcal B}_Z,\qquad \delta\longmapsto\delta+(\dim M_Z(\delta))B_Z . \]
Over $\mathbb C$, write $X^\Sigma_{-\delta}$ for the generic character in a chart $\Sigma$ of the QP indexed by $Z$. In the opposite chart $\Sigma^{\rm op}$, the variables are unchanged and the exchange matrix is $-B_Z$. The dual of the general decorated representation of projective weight $\delta$ in $\Sigma$ is general of projective weight $\vee_Z\delta$ in $\Sigma^{\rm op}$~\cite[(1.6) and Theorem~2.2]{FeiI}. Dualizing the kernel of a quotient of $M_Z(\delta)$ with dimension vector $\mathbf e$ gives a quotient of $\mathbb D M_Z(\delta)$ with dimension vector $\dim M_Z(\delta)-\mathbf e$, and this correspondence identifies their quotient quiver Grassmannians. The exponent in the opposite chart is $-\vee_Z\delta+(\dim M_Z(\delta)-\mathbf e)B_Z=-\delta-\mathbf e B_Z$, so $X^{\Sigma^{\rm op}}_{-\vee_Z\delta}=X^\Sigma_{-\delta}$~\cite[Definition~7.5]{FeiI}.

With injective weights viewed as opposite projective weights, $\vee_Z$ takes raising at $i$ to lowering at its $\tau$-exact partner~\cite[\S6.1]{FeiI}. The projective tensor product shear is $\Phi_D$ and the injective shear is $\Phi_E$.

\begin{proposition}\label{lem:exact-dual-rsk}
The shear $\Phi_E$ gives a bijection $\check{\mathcal B}_{12}\to\check{\mathcal B}_1\times\check{\mathcal B}_2$. Under the stated reachability and $\tau$-exactness hypotheses, it intertwines raising and lowering at $p_2(k)$ in the opposite of the glued QP with the tensor product operators for color $k$ in the opposite left factor and color $p_2(k)$ in the opposite right factor.
\end{proposition}
\begin{proof}
We show that reversing all paths gives a $\tau$-amalgamation of the opposite factors, with $s_k$ now paired with the right frozen vertex $p_2(k)$. The factors stay in the same order. This explains both the matrix $E$ and the change of color on the right.

\emph{Attachments.} Write $D_k=E_{p_2(k)}^{*,(2)}$ and $A=\mathcal J_2$. In the opposite right factor the boundary at $p_2(k)$ is $\mathbb D D_k$. Its required attachment is
\[
 \tau_{A^{\rm op}}^{-1}(\mathbb D D_k)
     \simeq \mathbb D(\tau_A D_k)
     \simeq \mathbb D E_k^{(2)}.
\]
Indeed, if $d_k:P^-\to P^+$ is the minimal projective presentation of $D_k$, applying the Nakayama functor gives the injective presentation of $\tau_A D_k$~\cite[\S1.1]{FeiI}. Dualizing gives the projective presentation
\[
 \operatorname{Hom}_A(P^+,A)
 \xrightarrow{\operatorname{Hom}_A(d_k,A)}
 \operatorname{Hom}_A(P^-,A)
\]
over $A^{\rm op}$. The differential is radical. A redundant source summand after transposition would give a projective summand of $D_k$, which is indecomposable with nonzero ordinary translate. Thus the presentation is minimal. The matrix entries are transposed with paths reversed, exactly as in the reversed attachment cycles.

\emph{Matching.} Reversing paths identifies the primitive space from $v$ to $w$ with that from $w$ to $v$ in the opposite quiver. Thus the primitive return spaces of the opposite factors vanish, giving rigidity by Proposition~\ref{geom:primitive}. The total multiplicities between each pair of selected vertices agree for the reversed left quiver and the reversed right attachment. By Lemma~\ref{geom:translations} and the calculation preceding~\eqref{geom:potential}, these totals give the negatives of the off-diagonal Cartan entries for the two opposite factors with the new pairing. In particular their selected Cartan matrices agree.

Opposite matches remain opposite, and parallel matches remain parallel with the added arrow reversed. Reversing $-pq$ or $a(p-q)$ gives the corresponding matching term up to cyclic rotation. Each $r_h$ becomes the reverse representative for the corresponding match in the opposite quiver. Thus reversal preserves the number of such factors in each correction word. Full gluing is used here to ensure that there are no terms $\alpha_\pi\pi$ at unselected left vertices.

\emph{Weights and operators.} The attachment $\mathbb D E_k^{(2)}$ has dimension vector $\dim E_k^{(2)}$, so the projective shear for the opposite factors is $\Phi_E$. Their glued dual boundary at the right vertex $k$ is $\mathbb D T_k$. Apply Theorem~\ref{geom:rsk} to the reversed QP. For $(\check\eta_1,\check\eta_2)=\Phi_E(\check\delta_1,\check\delta_2)$, duality gives
\[
\begin{aligned}
 \operatorname{hom}(T_k,\check\delta)&=\max\{\operatorname{hom}(E_k^{(1)},\check\eta_1),\operatorname{hom}(E_k^{(2)},\check\eta_2)\},\\
 \check f_{T_k}(\check\delta)&=\max\{\check f_{E_k^{(1)}}(\check\eta_1),\check f_{E_k^{(2)}}(\check\eta_2)\}.
\end{aligned}
\]
Indeed, duality takes a quotient of $T_k$ to a submodule of $\mathbb D T_k$ of the same dimension vector. Since the $T_k$ exhaust the glued boundary representations, the Hom identities give the claimed bijection by the dual vanishing criterion.

Under the additional hypotheses, the partner permutations in the opposite factors are $p_1^{-1}$ and $p_2^{-1}$. Duality exchanges the sequences to boundary and dual boundary simples, and reversal of arrows preserves admissibility, including at the auxiliary mutations. Thus Theorem~\ref{assoc:presentation-crystal} applies to the opposite factors with the pairing $k\leftrightarrow p_2(k)$. Its tensor product rule gives both operators with the asserted colors.
\end{proof}

\subsection{Relative translation}\label{sym:realized-transport}

Let $B_\mu$ be the signed arrow matrix of a Jacobi-finite mutable QP and $\tau_\mu$ its Auslander--Reiten translation on decorated representations. For a mutable weight $u$, let $d(u)$ be the dimension vector of its general cokernel. Write $\tau_\mu u$ for the weight of the translate of a general presentation of weight $u$. Given a family $\mathbf V=(V_f)_{f\in F}$ of decorated mutable representations, define
\[ \iota_{\mathbf V}(u)=\bigl(u,(-\mathsf e(V_f,u))_{f\in F}\bigr), \]
where $\mathsf e(V_f,u)$ is the generic dimension of $\mathsf E$ with first argument $V_f$ and second argument of weight $u$. For the family extracted from a Jacobi-finite ice QP with frozen set $F$, this is the \emph{tropical extension map}. The $\mu$-supported weights are precisely $\iota_{\mathbf V}(u)-\mathbf a$, uniquely parametrized by $u$ and a frozen decoration $\mathbf a\in\mathbb Z_{\ge0}^F$ extended by zero on the mutable vertices~\cite[Definition~6.7 and Lemma~6.9]{FeiI}.

We need a formula for inverse translation that also applies to a family for which we have no ice QP. Let $A_{\mathbf V}$ have rows $\dim V_f$ and $C_{\mathbf V}$ have columns $-\delta(V_f)^{\mathsf T}$. For mutable and frozen coordinates $(u,h)$ and any integral matrix $C$ of the size of $C_{\mathbf V}$, define
\[ J_C(u,h)=(u+d(u)B_\mu,h+d(u)C),\qquad N_{\mathbf V}(u,h)=(-u,h+uA_{\mathbf V}^{\mathsf T}). \]
For an extracted family, $C_{\mathbf V}$ consists of the frozen columns of the mutable exchange rows, so $J_{C_{\mathbf V}}$ agrees with $\vee$ on $\mu$-supported weights.

Write $\mathbf V'=\tau_\mu^{-1}\mathbf V$ and $u'=\tau_\mu^{-1}u$. Then
\begin{equation}\label{sym:relative-map}
 N_{\mathbf V}J_{C_{\mathbf V}}\bigl(\iota_{\mathbf V}(u)-\mathbf a\bigr)
   =\iota_{\mathbf V'}(u')-\mathbf a .
\end{equation}
Indeed, applying~\cite[Lemma~6.15]{FeiI} to $V'_f$ and a general object of weight $u'$ gives $u'=-u-d(u)B_\mu$ and
\[ \mathsf e(V_f,u)-\mathsf e(V'_f,u')=-u'\cdot\dim V_f-\delta(V_f)\cdot d(u), \]
since translation preserves generality~\cite[Theorem~2.2]{FeiI}. The right side is exactly the change in the frozen coordinate at $f$. Thus inverse translation preserves the decoration even when it changes the frozen coordinates.

If $\mathbf V'$ and $\mathbf V$ are extracted from two ice QPs with the same mutable QP and frozen set, the second is a \emph{relative $\tau$-model} of the first~\cite[Definition~6.6]{FeiI}. When both are Jacobi-finite and the selected boundary representations are reachable in both, \eqref{sym:relative-map} is the inverse of the relative translation isomorphism of upper seminormal crystals, with the compatible adapted grading transported as in~\cite[Lemma~6.20 and Theorem~6.22]{FeiI}.

\subsection{Birational maps on presentation tori}\label{sec:birational-switch}

We work over $\mathbb C$. To reverse the two factors we first lift the change from projective to injective weights to a rational map. We then compose it with the two shears of Section~\ref{sec:dual-presentations}. The \emph{presentation torus} of an ice QP has one independent coordinate at each vertex. We use two copies, for projective and injective weights. We write $x=(z,s)$ for the mutable and frozen coordinates on the first copy and $y=(w,t)$ on the second. We tropicalize subtraction-free expressions by replacing multiplication, division and addition by addition, subtraction and maximum, respectively. For an integral isomorphism $L$ of row lattices the monomial map $M_L$ with $j$th coordinate $\prod_i x_i^{L_{ij}}$ tropicalizes to $L$. A birational map is \emph{positive} here if both it and its inverse are subtraction-free.

For the mutable QP of Section~\ref{sym:realized-transport}, write $I_i,P_i$ for its indecomposable injective and projective at $i$. Let $F_i$ and $G_i$ be the generating polynomials of the Euler characteristics of the quiver Grassmannians of submodules of $I_i$ and quotients of $P_i$, respectively, graded by dimension vector. We say that a mutable representation is \emph{reachable from a negative simple} if an admissible mutation sequence in the mutable QP takes it to a negative simple.

\begin{lemma}\label{lem:birational-indices}
For any integral matrix $C$ of frozen columns write $\widetilde B=(B_\mu\mid C)$. The map $\mathcal V_C$ and its birational inverse are given by
\begin{equation}\label{eq:birational-indices}
 \mathcal V_C(x)_j=x_j\prod_i F_i(z)^{\widetilde B(i,j)},\qquad
 \mathcal V_C^{-1}(y)_j=y_j\prod_i G_i(w)^{-\widetilde B(i,j)} .
\end{equation}
If every $I_i$ and $P_i$ is reachable from a negative simple, then $\mathcal V_C$ is positive and tropicalizes to $J_C$.
\end{lemma}

\begin{proof}
On mutable coordinates these are the inverse substitutions in~\cite[Proposition~2.4, (2.16)]{FeiSyzygy}, since $B_\mu$ is skew-symmetric. If $w$ is the mutable part of $\mathcal V_C(x)$, then $G_i(w)=F_i(z)$ by the proof of~\cite[Proposition~2.2]{FeiSyzygy}. Thus the two multipliers at each frozen coordinate cancel for arbitrary $C$.

Under the reachability hypothesis, the quiver Grassmannian formula and Laurent positivity give nonnegative coefficients~\cite[Theorem~5.1]{DWZRep}, \cite{LeeSchifflerR}. For quotients use $G_i(z)=z^{\dim P_i}F^{\rm sub}_{P_i}(z^{-1})$, where $F^{\rm sub}_{P_i}$ counts submodules by Euler characteristic. At a vertex of the submodule polytope the quiver Grassmannian consists of one point~\cite[Proposition~5.8]{FeiTropicalF}. The maximum of $u\cdot\mathbf e$ over exponents $\mathbf e$ of $F_i$ therefore equals $f_{I_i}(u)=d(u)(i)$ by~\cite[Corollary~3.23]{FeiTropicalF}. Tropicalizing~\eqref{eq:birational-indices} gives the formula. For a Jacobi-finite ice QP the general cokernel of a $\mu$-supported weight restricts to a general cokernel of its mutable weight~\cite[Lemma~6.9]{FeiI}, so the formula gives $\vee$ and the inverse tropicalizes to $\vee^{-1}$.
\end{proof}

For the family $\mathbf V$ of Section~\ref{sym:realized-transport}, the rational map
\[ \mathcal L_{\mathbf V}=M_{N_{\mathbf V}}\mathcal V_{C_{\mathbf V}} \]
therefore lifts inverse translation~\eqref{sym:relative-map} under the reachability hypothesis.
When all frozen vertices have $\tau$-exact partners with permutation $p$, write $\Pi_p$ for the monomial map moving frozen position $f$ to $p(f)$ and fixing the mutable positions. For the extracted family set
\[ \mathcal C_{\mathbf V}=\Pi_p\,\mathcal L_{\tau_\mu^{-1}\mathbf V}\,\mathcal L_{\mathbf V}. \]

\begin{proposition}\label{prop:birational-switch}
Assume the full gluing hypotheses of Section~\ref{sec:dual-presentations} with partner permutations in both factors. For $Z=1,2,12$ let $\mathbb T_Z$ be the presentation torus of the corresponding QP and $\mathcal V_Z$ its map~\eqref{eq:birational-indices} with the actual frozen columns. Let $\operatorname{flip}$ interchange the factors. The \emph{switch}
\[ \mathscr S_{12}=(\mathcal V_2^{-1}\times\mathcal V_1^{-1})
   \operatorname{flip}\,M_{\Phi_E}\,\mathcal V_{12}\,M_{\Phi_D}^{-1}
   :\mathbb T_1\times\mathbb T_2\dashrightarrow\mathbb T_2\times\mathbb T_1 \]
and the maps $\mathcal C_{\mathbf V}$ of the two factors are birational. Suppose the mutable projectives and injectives of the two factors and the gluing are reachable from negative simples. Then all three maps are positive. On $\mu$-supported weights their tropicalizations are
\begin{align*}
 \mathcal S_{12}
   &=(\vee_2^{-1}\times\vee_1^{-1})\operatorname{flip}\,\Phi_E\,\vee_{12}\,\Phi_D^{-1},\\
 \mathcal C^{\rm trop}_{\mathbf V}\bigl(\iota_{\mathbf V}(u)-\mathbf a\bigr)
   &=\iota_{\mathbf V}(\tau_\mu^{-2}u)-p\mathbf a,
   \qquad (p\mathbf a)_{p(f)}=a_f .
\end{align*}
\end{proposition}

\begin{proof}
The two shears are unimodular and $N_{\mathbf V}$ is an involution. Thus the birationality and positivity assertions follow from Lemma~\ref{lem:birational-indices}. The same lemma gives the tropicalization of the switch, since Theorem~\ref{geom:rsk} and Proposition~\ref{lem:exact-dual-rsk} identify the respective sets of $\mu$-supported weights.

For the factor maps, apply~\eqref{sym:relative-map} first to $\mathbf V$ and then to $\tau_\mu^{-1}\mathbf V$. Lemma~\ref{lem:birational-indices} allows arbitrary frozen columns, so we need no ice QP realizing the intermediate family. After the two steps the mutable weight is $\tau_\mu^{-2}u$ and the decoration is still $\mathbf a$. Exactness gives $\tau_\mu^{-2}V_f\simeq V_{p(f)}$~\cite[Lemma~4.29]{FeiI}. Relabeling by $p$ restores the original family and sends $\mathbf a$ to $p\mathbf a$.
\end{proof}

Under the crystal hypotheses of Section~\ref{sec:dual-presentations}, $\vee_{12}$ takes raising at $i$ to lowering at $p_2p_1(i)$. Proposition~\ref{lem:exact-dual-rsk} gives colors $p_1(i),p_2p_1(i)$ in order $12$. Inverse duality undoes the partner permutations and restores the arrow directions. After the flip the colors are $p_1(i),i$. This also works for lowering, since duality interchanges the string lengths and the flip exchanges the weak and strict inequalities in the tensor rules.

Let $\mathcal C_1,\mathcal C_2$ be the factor maps. Under the reachability hypothesis we obtain positive lifts of the corrected switches
\[ (\operatorname{Id}\times\mathcal C_1)\mathscr S_{12},\qquad
   (\mathcal C_2^{-m}\times\operatorname{Id})\mathscr S_{12}\quad\text{if }p_1=p_2^m. \]
Tropicalization commutes with composition and inversion of positive maps. For a reverse gluing with shear $\Phi_{D'}$, each map $T$ becomes $M_{\Phi_{D'}}^{-1}T M_{\Phi_D}$ on the glued tori.

\begin{corollary}\label{cor:positive-switch}
For the nondegenerate realizations of Theorem~\ref{thm:qp-realization} over $\mathbb C$ with full gluing, the switch and the two factor maps of Proposition~\ref{prop:birational-switch} are positive and have the stated tropicalizations.
\end{corollary}
\begin{proof}
Restriction to the mutable vertices preserves nondegeneracy, since it commutes with mutation~\cite[Lemma~2.3]{FeiI}. The two mutable factor matrices admit reddening sequences by hypothesis, and the glued matrix does by~\cite[Theorem~6.2]{TensorFiltered}.

Consider any of these three mutable QPs in its initial chart $a$. Choose a normalized reddening sequence to $b$, so that the variables of $b$ have degrees $-\mathbf e_i$ at $a$ after relabeling~\cite[\S2.3]{TensorFiltered}. Mutate the negative simples at $b$ back to $a$. Their presentation weights are the negatives of these degrees, since the two mutation rules are conjugate by negation. They remain general under mutation~\cite[(2.1) and Theorem~2.2]{FeiI}. The general presentation of weight $\mathbf e_i$ is $0\to P_i$. Thus every $P_i$ is reachable from a negative simple.

Since the normalized sequence preserves the mutable matrix, its inverse gives a predecessor $a^-$ of $a$. By~\cite[\S2.3]{TensorFiltered}, the variables of $a^-$ have codegrees $-\mathbf e_i$ at $a$, hence degrees $-\mathbf e_i$ in the opposite pattern. Applying the argument there and dualizing gives reachability of the $I_i$, as required in Proposition~\ref{prop:birational-switch}.
\end{proof}

\section*{Declaration of generative AI and AI-assisted technologies}
The author used ChatGPT 6.0 pro to explore proof arguments and revise the exposition. The author takes full
responsibility for the mathematical content.


\begin{thebibliography}{99}

\bibitem{GeomDemonet} L.~Demonet, \href{https://arxiv.org/abs/0902.1390}{\emph{Skew group algebras of path algebras and preprojective algebras}}, J. Algebra \textbf{323} (2010), 1052--1059.

\bibitem{GeomDF} H.~Derksen and J.~Fei, \href{https://arxiv.org/abs/0911.4913}{\emph{General presentations of algebras}}, Adv. Math. \textbf{278} (2015), 210--237.

\bibitem{DWZPotentials} H.~Derksen, J.~Weyman, and A.~Zelevinsky, \href{https://arxiv.org/abs/0704.0649}{\emph{Quivers with potentials and their representations I: Mutations}}, Selecta Math. (N.S.) \textbf{14} (2008), 59--119.

\bibitem{DWZRep} H.~Derksen, J.~Weyman, and A.~Zelevinsky, \href{https://arxiv.org/abs/0904.0676}{\emph{Quivers with potentials and their representations II: Applications to cluster algebras}}, J. Amer. Math. Soc. \textbf{23} (2010), 749--790.

\bibitem{FeiCombinatorics} J.~Fei, \href{https://doi.org/10.1093/imrn/rnab365}{\emph{Combinatorics of $F$-polynomials}}, Int. Math. Res. Not. IMRN \textbf{2023} (2023), no.~9, 7578--7615. \href{https://arxiv.org/abs/1909.10151v3}{arXiv:1909.10151v3}.

\bibitem{FeiTropicalF} J.~Fei, \href{https://doi.org/10.1112/jlms.12734}{\emph{Tropical $F$-polynomials and general presentations}}, J. Lond. Math. Soc. (2) \textbf{107} (2023), 2079--2120.

\bibitem{FeiI} J.~Fei,
\href{https://arxiv.org/abs/2309.08326v4}{\emph{Crystal structure of upper cluster algebras}},
arXiv:2309.08326v4 (2026).

\bibitem{FeiSyzygy} J.~Fei, \href{https://arxiv.org/abs/2609.10090}{\emph{Syzygy transformations of cluster characters and geometric twists}}, arXiv:2609.10090 (2026).

\bibitem{TensorFiltered} J.~Fei, \href{https://hexagonmath.org/2612.01224v4}{\emph{Cluster realization of tensor products of crystals}}, Hexagon 2612.01224v4 (2026).

\bibitem{FeiTheta} J.~Fei, \href{https://hexagonmath.org/pdf/2611.00790v3}{\emph{Crystal structures on theta bases}}, Hexagon 2611.00790v3 (2026).

\bibitem{FeiProj} J.~Fei, \href{https://arxiv.org/abs/2510.01615v4}{\emph{On the orthogonal projections}}, Ann. Represent. Theory, to appear, arXiv:2510.01615v4 (2026).

\bibitem{GeomGrant} J.~Grant, \href{https://doi.org/10.1112/blms.12313}{\emph{The Nakayama automorphism of a self-injective preprojective algebra}}, Bull. Lond. Math. Soc. \textbf{52} (2020), 137--152.

\bibitem{HuaZhouRigidity} Z.~Hua and G.~Zhou, \href{https://arxiv.org/abs/2610.35466}{\emph{Finite determinacy and rigidity of quiver potentials}}, arXiv:2610.35466 (2026).

\bibitem{IyamaYoshino} O.~Iyama and Y.~Yoshino, \href{https://arxiv.org/abs/math/0607736}{\emph{Mutation in triangulated categories and rigid Cohen--Macaulay modules}}, Invent. Math. \textbf{172} (2008), 117--168.

\bibitem{KellerGreen} B.~Keller, with an appendix by L.~Demonet, \href{https://arxiv.org/abs/1904.09247v7}{\emph{A survey on maximal green sequences}}, in \emph{Representation Theory and Beyond}, Contemp. Math. \textbf{758}, Amer. Math. Soc., Providence, RI, 2020, 267--286.

\bibitem{KellerDG} B.~Keller, \href{https://doi.org/10.24033/asens.1689}{\emph{Deriving DG categories}}, Ann. Sci. \'Ec. Norm. Sup\'er. (4) \textbf{27} (1994), 63--102.

\bibitem{KellerYang} B.~Keller and D.~Yang, \href{https://arxiv.org/abs/0906.0761}{\emph{Derived equivalences from mutations of quivers with potential}}, Adv. Math. \textbf{226} (2011), 2118--2168.

\bibitem{LeeSchifflerR} K.~Lee and R.~Schiffler, \href{https://doi.org/10.4007/annals.2015.182.1.2}{\emph{Positivity for cluster algebras}}, Ann. of Math. (2) \textbf{182} (2015), 73--125.

\bibitem{PaluChar} Y.~Palu, \href{https://arxiv.org/abs/math/0703540}{\emph{Cluster characters for $2$-Calabi--Yau triangulated categories}}, Ann. Inst. Fourier (Grenoble) \textbf{58} (2008), 2221--2248.

\bibitem{PlamondonCC} P.-G.~Plamondon, \href{https://arxiv.org/abs/1004.0830}{\emph{Cluster algebras via cluster categories with infinite-dimensional morphism spaces}}, Compos. Math. \textbf{147} (2011), 1921--1954.

\bibitem{SchedlerHH0} T.~Schedler, \href{https://arxiv.org/abs/0704.3278}{\emph{Zeroth Hochschild homology of preprojective algebras over the integers}}, Adv. Math. \textbf{299} (2016), 451--542.

\end{thebibliography}
\end{document}